\documentclass[runningheads]{llncs}
\usepackage[T1]{fontenc}
\usepackage{graphicx}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage{stmaryrd}
\newcommand{\topic}[1]{\medskip\noindent\textsc{#1}~}
\newcommand{\ignore}[1]{}

\renewcommand{\vec}[1]{\mathbf{#1}}

\newtheorem{cons}{Construction}
\newcommand{\opn}[1]{\|#1\|_{\mathrm{op}}}
\newcommand{\Sim}{\texttt{Sim}}
\newcommand{\TProve}{\texttt{TProve}}

\begin{document}

\title{Tight QROM Security for Lattice-Based Threshold Ring Signatures from Interpolation: Upper and Lower Bounds on the Loss}
\titlerunning{Threshold Ring Signatures: Tight QROM Security and the Loss}
\author{Jianwei Li}
\authorrunning{J. Li}
\institute{\email{lijianweithu@gmail.com}}
\maketitle

\begin{abstract}
\emergencystretch=2em
In the polynomial paradigm of Bresson, Stern and Szydlo, a $(t, N)$-threshold ring signature is valid if the images of $N$ short vectors satisfy $t$ linear constraints, given by a public matrix $\Lambda$, with a random right-hand side. We show that this matrix decides how tight a security proof can be.

Suppose that any $t - 1$ positions of $\Lambda$ can be cancelled with coefficients of operator norm at most $\gamma$. Then the module-lattice scheme is unforgeable in the quantum random oracle model against adversarially chosen keys and static corruptions, under Module-SIS and, for computational keys, also Module-LWE. The reduction guesses nothing and loses only the factor $\gamma$ in the norm bound. Monomial nodes of $\mathbb{Z}[X]/(X^d+1)$ give $\gamma = 2^{t-1}$, and rescaling makes the loss subexponential in $t$ when the nodes lie in a subgroup of order $2D$ with $\log D = o(t)$.

For Vandermonde matrices and $q \ge 4P^2$, where $P$ bounds the cancelling polynomials at the nodes, no cancellation-based reduction loses less than a geometric mean over the complex embeddings. By Minkowski's theorem this bound is attained up to $\sqrt{2D/\pi}$, but only existentially. For consecutive integer nodes, the classical $\gamma = (N-1)!/(N-t)!$ is optimal up to a factor $1 - o(1)$ when $N \gg t^2\log t$ and $q \ge 4\gamma^2$ is prime, but not exactly: at $(N, t) = (8, 3)$ the optimum is $35$, not $42$. For $q$ an odd prime and $2 \le t \le N$, every constraint matrix over $\mathbb{Z}_q$ loses at least $\lceil(N-t+1)/3\rceil$. For adaptive corruptions, we extend the impossibility result of Bader et al.\ from $t = 1$ to every threshold: against an adversary that may corrupt $n^\star - 1$ users, every classical $r$-simple reduction in their sense loses about $n^\star/r$. This applies to our scheme for keys promised to have a unique gadget trapdoor, which honest keys have except with probability $2^{-nd}$.

A corrupted leader can forge after one session of the usual one-round protocol. Deriving the simulated positions from a seed restores the tight bound in the QROM, for registered keys or for adversarially chosen seeded keys whose seeded block is regular. At $128$-bit security, signatures take $15.3$ to $38.1$~KiB per ring member for $t \le 16$, or $7.1$ to $22.3$~KiB with approximate trapdoors; these are entropy estimates that exclude salt, framing and the cost of the key switch, which we report separately.

\keywords{Threshold ring signatures \and Quantum random oracle model \and Tight reductions \and Lower bounds \and Module-SIS \and Module-LWE \and Lattice trapdoors \and Cyclotomic fields.}
\end{abstract}
\section{Introduction}\label{sec:Introduction}

\begingroup\emergencystretch=2em
A $(t, N)$-threshold ring signature lets any $t$ members of an ad hoc ring of $N$ public keys sign a message on behalf of the ring, without revealing which $t$ signed; for $t = 1$ it is a ring signature. Bresson, Stern and Szydlo~\cite{BrStSz02} introduced the notion together with the {\em polynomial paradigm}: the $N - t$ non-signers' positions are simulated, a random oracle fixes the value of an interpolating polynomial at $t$ public points, and the $t$ signers complete the polynomial with their trapdoors. Haque and Scafuro~\cite{HaSc20} gave definitions against active adversaries and a generic post-quantum construction in the same paradigm, proven in the quantum random oracle model (QROM).

For lattice hash-and-sign keys the paradigm takes a simple form. Every user holds a matrix $\vec{A}_i$ with a trapdoor, a signature on $\textsf{msg}$ for the ring $R = (\vec{A}_1, \ldots, \vec{A}_N)$ is a salt and $N$ short vectors $\vec{x}_1, \ldots, \vec{x}_N$, and it is valid if
$$\Lambda\big(\vec{A}_1\vec{x}_1, \ldots, \vec{A}_N\vec{x}_N\big) = H(\textsf{msg}, R, \textsf{salt}),$$
where $\Lambda$ is a public $t \times N$ matrix whose $t \times t$ minors are invertible, classically the matrix of Lagrange coefficients. The non-signers' vectors are sampled forward, the $t$ remaining instances $\vec{A}_i\vec{x}_i$ are then forced by the constraint, and the signers sample short preimages of them. Signing takes one round, the signature is statistically independent of the signer set, and its size is linear in $N$.

We ask what a security proof of this scheme can achieve, and at what cost. A forgery gives short vectors whose images satisfy $t$ linear constraints with a random right-hand side. The natural reduction to the short integer solution problem cancels the at most $t - 1$ positions that the adversary controls with a vector $\vec{c}$, which leaves the coefficients $\mu_i = (\vec{c}^{\top}\Lambda)_i$ on the honest positions. For Lagrange coefficients these are essentially random modulo $q$, so the reduction must absorb them into the honest keys before the adversary chooses whom to corrupt. It then needs a fixed ring, the corrupted positions in advance, and a target embedded in one guessed random-oracle query, so it loses a factor $Q_H + 1$ and does not carry over to the QROM. Everything in this paper follows from asking what happens if the cancellation is instead {\em short}, and chosen {\em after} the forgery.

\topic{Our Results.}
\begin{itemize}
    \item {\em Tight QROM security from small cancellation} (Sects.~\ref{sec:Cancellable} and~\ref{sec:QROM}). We call $\Lambda$ {\em $\gamma$-cancellable} if any $t - 1$ positions can be cancelled with coefficients of operator norm at most $\gamma$. Vandermonde matrices give $\gamma = (N-1)!/(N-t)!$ on the integer nodes $1, \ldots, N$, and $\gamma = 2^{t-1}$ on monomial nodes of $\mathcal{R} = \mathbb{Z}[X]/(X^d+1)$ for $N \le 2d$, as differences of monomials divide $2$. With such a matrix, the scheme is unforgeable in the QROM against adversarially chosen keys and static corruptions (Theorem~\ref{thm:QROM}): under Module-SIS alone with statistical keys, and under Module-SIS and Module-LWE with computational ones. The reduction programs every random-oracle answer with known preimages, switches the whole oracle at once, together with the preimages that signing queries reveal (Lemma~\ref{lem:records}), guesses nothing, and outputs a solution of norm at most $2\gamma\beta\sqrt{N_{\max} - t + 1}$; the loss $\gamma$ is paid in the modulus, not in the advantage. Computational keys also need a switch to uniform keys, which a hybrid makes lose a factor $Q_Knk$. With the normal form of Applebaum {\em et al.}~\cite{ACPS09}, one Module-LWE instance with $2nQ_K$ samples switches all keys at once, and the leading factor $nk$ no longer depends on the number of users, although the instance does (Lemma~\ref{lem:key switch}); the extra samples help only linearization~\cite{AG11}, which forces trapdoor coefficients in $[-\tau, \tau]$ with $\tau \ge 3$ and costs $4\%$ to $14\%$ in size for $Q_K = 2^{32}$ and $t \le 16$, against $15\%$ to $31\%$ for the hybrid. The quantum switch needs per-sample errors of about $2^{-200}$ for $2^{64}$ queries, bounded as ratios of probabilities, which we prove for the trapdoor sampler (Lemma~\ref{lem:sampler ratio}); this costs $2\%$ to $5\%$ in size. For $t = 1$, Beckmann and Majenz~\cite{BM26} recently proved linear ring signatures such as Gandalf~\cite{GJK24} secure in the QROM, tightly for one signature per ring and message and for rings of honest keys; Theorem~\ref{thm:QROM} removes these restrictions for our scheme, and for $t \ge 2$ the small cancellation is what keeps it tight.
    \item {\em Smaller losses by rescaling} (Sect.~\ref{sec:Monomial}). Rescaling the cancellation by a product of differences of the cancelled nodes, which is invertible modulo $q$, makes the loss $2^{o(t)}$ on every position set when the nodes lie in a subgroup of order $2D$ with $\log D = o(t)$ (Theorem~\ref{thm:subexp}); an exact greedy version lowers the base from $2$ to $\sqrt{2+\sqrt{2}}$ at the price of a factor $\sqrt{D}$ (Proposition~\ref{prop:finite}), and reweighting the columns gives loss $1$ for $t \ge N - 1$ (Proposition~\ref{prop:weighted}). With any rescaling in the field, Minkowski's theorem gives loss at most $\sqrt{2D/\pi}\cdot 2^{(t-1)/2}e^{\sqrt{t-1}/2}$ on every position set (Corollary~\ref{cor:optimal monomial}), so a loss $2^{(1-\epsilon)(t-1)}$ exists whenever $\log_2 D$ is somewhat below $(1-2\epsilon)(t-1)$; finding it is a short-vector problem in dimension $D$. The rescaling is used only by the reduction and changes no key, signature or algorithm.
    \item {\em Lower bounds} (Sects.~\ref{sec:Reductions} and~\ref{sec:Monomial}, Appendix~\ref{sec:Scalar}). We define {\em cancellation-based} reductions, which include every rescaling, and, for Vandermonde matrices with unit node differences and $q \ge 4P^2$, bound their loss from below by a geometric mean of the cancelling polynomial over the complex embeddings (Theorem~\ref{thm:LB}). The bound is tight up to $\sqrt{2D/\pi}$, existentially (Theorem~\ref{thm:minkowski}), and for monomial nodes it is at most $2^{(t-1)/2 + O(\sqrt{t})}$ (Proposition~\ref{prop:ceiling}), so a lower bound near $2^{t-1}$, if there is one, needs another method. Without rescaling, the reduction loses at least $2^{(t-1)/2}$ on every set of at least $2t - 1$ monomial nodes (Proposition~\ref{prop:nu1}); for consecutive integer nodes and prime $q \ge 4\gamma_{t,N}^2$, no cancellation-based reduction beats $(1 - o(1))(N-1)!/(N-t)!$ (Corollary~\ref{cor:integer optimal}), and the factor $1 - o(1)$ is needed: at $(N, t) = (8, 3)$ the exact optimum is $35$, not $42$ (Appendix~\ref{sec:Scalar}); and for $d = 1$, odd prime $q$ and $2 \le t \le N$, every constraint matrix loses at least $\lceil(N-t+1)/3\rceil$ (Theorem~\ref{thm:scalar}), so an $N$-independent loss needs the ring dimension. For $t = 2$, a result of Balla et al.~\cite{BFKKS26} on curves on the torus pins the optimum down to an additive constant (Theorem~\ref{thm:t2}). For $d = 64$, lattice reduction finds rescalings within $2.3$ bits of the lower bound on every position set we tried, for instance $2^{12.8}$ instead of $2^{31}$ for $t = 32$ (Table~\ref{tab:rescaling}).
    \item {\em Malicious co-signers} (Sect.~\ref{sec:Active}). In the one-round protocol, a co-signer only checks that the leader's instances satisfy the constraint, so a corrupted leader can choose an honest co-signer's instance and forge with $t - 1$ corrupted keys, and repeated queries leak short kernel vectors of the honest key (Proposition~\ref{prop:steering}). In $\textsf{TRS}^+[\Lambda]$ (Construction~\ref{cons:TRSplus}), all signers derive the salt and the simulated positions from a seed, and co-signers derandomize their answers; signatures and verification are unchanged up to a longer salt, and a co-signer does about the work of one verification. $\textsf{TRS}^+$ has the tight bound of Theorem~\ref{thm:QROM} against malicious co-signers: in the ROM against adversarially chosen keys and in the QROM for registered keys (Theorem~\ref{thm:active}), and in the QROM for adversarially chosen seeded keys whose seeded block is regular (Theorem~\ref{thm:seeded keys}). By the regularity theorem of a companion paper~\cite{TRSreg}, this costs nothing in size for $t \le 8$ and $N \le 64$, and at most $4.6\%$ for $t \le 16$.
    \item {\em Adaptive corruptions} (Sect.~\ref{sec:Adaptive}). Hiding the instance in a random subset of users gives a loss that is polynomial when $N - t$ or the number of corruptions is bounded (Theorem~\ref{thm:hidden subset}), and a uniform subset is the best choice (Proposition~\ref{prop:optimal subset}). Conversely, we extend the impossibility result of Bader {\em et al.}~\cite{BJLS16} for simple reductions from $t = 1$ to every threshold (Theorem~\ref{thm:BJLS threshold}): with unique, checkable keys, every classical $r$-simple reduction from a non-interactive assumption loses about $n^\star/r$, where $n^\star = \min\{c + 1, M - N + t\}$ for $M$ users, $c$ corruptions and rings of size $N$. Gadget trapdoors of computational keys are unique unless the kernel lattice of the key has a short vector, which happens with probability at most $2^{-nd}$; for keys promised to avoid this, the bound applies to our scheme (Corollary~\ref{cor:scheme lower bound}) and matches the hidden-subset loss up to $r$.
    \item {\em Practice} (Sect.~\ref{sec:Parameters}, Appendices~\ref{sec:Compact keys} and~\ref{sec:Approx}). Keys with a public identity block, such as NTRU keys $[1 | h]$ as in Falcon, allow key-less forgeries by a closest-vector computation; for Falcon parameters this works already for $N = 2$ with Lagrange coefficients on random nodes. At $128$-bit security, signatures take $15.3$ to $38.1$~KiB per ring member for $t \le 16$, in entropy estimates that exclude salt, framing and the $4\%$ to $14\%$ of the key switch (Table~\ref{tab:keyswitch}); for $t \le 4$ the tight proof needs smaller parameters than the classical proof with $64$ bits added for its $Q_H$-loss, and for $t = 50$ the loss $2^{49}$ makes it impractical. Our Python implementation signs an $(8, 64)$-signature in $2.7$~s and verifies it in $2.0$~s. Approximate trapdoors~\cite{CGM19}, with errors of the same law at every position and a Euclidean residue check, keep the proofs tight (Theorems~\ref{thm:approx} and~\ref{thm:approx plus}) and shrink signatures to $7.1$ to $22.3$~KiB. They remain an order of magnitude larger than those of Raptor~\cite{LAZ19} and Gandalf~\cite{GJK24}, and larger than logarithmic-size schemes such as {\tt LoTRS}~\cite{JESSSL26} already for small rings.
\end{itemize}

\topic{Companion papers.} The regularity theorem that Sect.~\ref{sec:Active} needs is proven in~\cite{TRSreg}: for every odd modulus with no prime factor $\pm 1$ modulo $16$, every ideal above $q$ is a nearly rotated copy of a scaled $\mathbb{Z}^d$, and a uniform module matrix is regular at about the width an unstructured lattice would need, with an explicit failure probability for a {\em single} matrix, which is what our reduction needs; that paper also proves a version for every modulus. A second companion paper~\cite{TRScompanion} explains the paradigm through witness encryption, with a pairing instantiation that is perfectly anonymous and tightly unforgeable against adversarially chosen keys. This paper is self-contained and uses neither beyond the regularity statement, which we quote where we use it.
\endgroup

\begingroup\emergencystretch=2em
\topic{Technical Overview.} {\em Cancellation.} Suppose that a forgery $(\vec{x}^*_i)_i$ satisfies $\Lambda(\vec{A}_i\vec{x}^*_i)_i = \vec{z}^*$, and that the reduction knows short $\hat{\vec{x}}_i$ with $\Lambda(\vec{A}_i\hat{\vec{x}}_i)_i = \vec{z}^*$, because it programmed the random oracle that way at {\em every} point. Then $\Lambda(\vec{A}_i\vec{v}_i)_i = \vec{0}$ for $\vec{v}_i := \vec{x}^*_i - \hat{\vec{x}}_i$, and multiplying by a vector $\vec{c}$ that vanishes on the adversary's $t - 1$ columns gives $\sum_{i}\mu_i\vec{A}_i\vec{v}_i = \vec{0}$ over the honest keys, a Module-SIS solution $(\mu_i\vec{v}_i)_i$ if the $\mu_i$ are short. For a Vandermonde matrix $\Lambda_{k,i} = x_i^{k-1}$, the vector $\vec{c}$ holds the coefficients of $p(Y) = \prod_{j \in C'}(Y - x_j)$, so $\mu_i = \prod_{j \in C'}(x_i - x_j)$, a product of $t - 1$ differences of nodes. For monomial nodes, each difference has operator norm at most $2$. As the reduction needs neither $\vec{c}$ nor the corrupted positions before the forgery, it can program the random oracle in the history-free style of~\cite{BDFLSZ11} and works in the QROM, with adversarially chosen keys anywhere in the rings.

{\em Rescaling, and what it cannot do.} The same holds for $w\vec{c}$ for any product $w$ of differences of the cancelled nodes, which is invertible modulo $q$; a random such $w$ is small where $p$ is large, as clustering of the cancelled nodes in one embedding makes both $p$ large and their differences small there, which gives subexponential loss. Conversely, any cancelling vector for $t - 1$ positions is a multiple of the coefficient vector of $p$, also modulo $q$: if the $\mu_i$ are short, cross-multiplying $\mu_i p(x_{i'}) - \mu_{i'}p(x_i) \equiv 0$ and lifting shows that $\mu_i = \nu p(x_i)$ for one $\nu$ in the field of fractions. The product formula then bounds the operator norm of the $\mu_i$ from below by a geometric mean over the complex embeddings of $\max_i|\sigma_k(p(x_i))|$, divided by the norm of the ideal that the $p(x_i)$ generate. For integer nodes there is a single embedding, and an admissible tuple of positions makes the ideal trivial, which makes the classical constant optimal up to a factor $1 - o(1)$, though not exactly at small parameters. In a cyclotomic field the geometric mean is achievable up to $\sqrt{2D/\pi}$ by Minkowski's theorem, existentially, and for monomial nodes the AM--GM inequality and Parseval's identity over the embeddings cap it at about $2^{(t-1)/2}$.

\endgroup

\begingroup\emergencystretch=2em
\topic{Related Work.} {\em Threshold ring signatures.} Post-quantum threshold ring signatures exist from symmetric primitives, with AES and VOLE-in-the-Head~\cite{CDDEKS25}, and from lattices: the identification-based scheme of Cayrel {\em et al.}~\cite{CLRS10}, the rejection-free scheme of Wu {\em et al.}~\cite{WZZDL25}, which also uses Lagrange interpolation, GC-TRS and its logarithmic-size instantiation CTRS~\cite{LWWSL25}, LastRings~\cite{JAT25}, which aggregates Falcon signatures with a succinct argument, and {\tt LoTRS}~\cite{JESSSL26}, which combines a multisignature~\cite{Chen23} with a one-out-of-many proof. Haque and Scafuro~\cite{HaSc20} build threshold ring signatures in the polynomial paradigm from any post-quantum trapdoor commitment, with a QROM proof, $n$ parallel copies of the interpolation for a statistical parameter $n$, and definitions in which the adversary takes part in signing sessions. Our scheme is the lattice instantiation with one copy, $\textsf{TRS}^+$ is its version secure in such sessions, and Theorem~\ref{thm:QROM} proves it directly from Module-SIS. For $t = 1$, the scheme is a hash-and-sign ring signature like Raptor~\cite{LAZ19} and Gandalf~\cite{GJK24}, the latter with a single identity component for the whole ring. Beckmann and Majenz~\cite{BM26} prove such linear ring signatures secure in the QROM: tightly to collision resistance for one signature per ring and message, and for salted signatures by adaptive reprogramming~\cite{GHHM21}, at a loss quadratic in the number of queries, in both cases for forgeries on rings of honest keys without corruptions. For $t = 1$, Theorem~\ref{thm:QROM} is tight for salted signatures, any number of signatures per ring and message, adversarially chosen keys and static corruptions; for $t \ge 2$, the cancellation is new.

{\em Hash-and-sign signatures in the QROM and tightness.} \sloppy Boneh {\em et al.}~\cite{BDFLSZ11} proved GPV signatures secure in the QROM by programming every random-oracle answer with a known preimage, and Chailloux and Debris-Alazard\ \cite{CD20} gave tight QROM reductions for average trapdoor preimage-sampleable functions; our reduction follows the same history-free principle, with a cancellation chosen after the forgery. Coron~\cite{Cor00} and Bader {\em et al.}~\cite{BJLS16} showed that certain reductions cannot be tight; tight multi-user security with adaptive corruptions is achieved with two key pairs per user and OR proofs~\cite{BHJKL15,GJ18,DGJL21,FHJ20}, also from lattices~\cite{PW22}. Approximate trapdoors~\cite{CGM19} and compact gadgets~\cite{YJW23} shrink hash-and-sign signatures.

{\em Cyclotomic rings.} That differences of distinct monomials divide $2$ is used for challenge sets of lattice-based zero-knowledge proofs~\cite{BCKLN14}; short generators and the log-unit lattice of cyclotomic units, close to our search for a rescaling with prescribed embeddings, are studied in~\cite{CDPR16}; and short elements are invertible modulo primes $p \equiv 5 \pmod 8$~\cite{LS18}. Regularity lemmas go back to~\cite{SS11,LPR13}, and recent leftover hash lemmas over cyclotomic rings~\cite{JLWG25,BL26} reach comparable widths for prime moduli; arbitrary moduli are treated in~\cite{TRSreg}. For $t = 2$, our lower-bound question is equivalent to one on simple closed curves on the torus that pairwise intersect at most $\Gamma$ times, answered up to an additive constant by Balla {\em et al.}~\cite{BFKKS26}.
\endgroup

\topic{Roadmap.} Section~\ref{sec:Preliminaries} gives preliminaries and Section~\ref{sec:Scheme} the scheme with its completeness and anonymity. Section~\ref{sec:Cancellable} defines cancellable matrices and Section~\ref{sec:QROM} proves the tight QROM theorem. Sections~\ref{sec:Reductions} and~\ref{sec:Monomial} ask how small its loss can be, Section~\ref{sec:Active} treats malicious co-signers, Section~\ref{sec:Adaptive} adaptive corruptions, Section~\ref{sec:Parameters} parameters and the implementation, and Section~\ref{sec:Conclusion} open problems. The appendices give the proofs of Theorem~\ref{thm:QROM} and Lemma~\ref{lem:key switch} (Appendices~\ref{app:qrom} and~\ref{app:keyswitch}), the lower bound for scalar constraint matrices (Appendix~\ref{sec:Scalar}), the limits of simple reductions (Appendix~\ref{app:simple}), computations of optimal rescalings (Appendix~\ref{app:units}), the compact-key attack (Appendices~\ref{sec:Compact keys} and~\ref{app:Compact}), approximate trapdoors (Appendix~\ref{sec:Approx}), the size comparison (Appendix~\ref{app:comparison}), implementation and search details (Appendix~\ref{app:Implementation}), sufficient sampling conditions (Appendix~\ref{app:Sampling}), and the remaining proofs (Appendices~\ref{app:Proofs} and~\ref{app:subexp}).

\section{Preliminaries}\label{sec:Preliminaries}

\begingroup\emergencystretch=2em
\topic{Notation.} We write $\llbracket N \rrbracket = \{1, \ldots, N\}$. Let $d$ be a power of two, $\mathcal{R} = \mathbb{Z}[X]/(X^d+1)$, $K = \mathbb{Q}(\zeta)$ its field of fractions with $\zeta = e^{i\pi/d}$, and, for an odd modulus $q$, $\mathcal{R}_q = \mathcal{R}/q\mathcal{R}$; for $d = 1$, $\mathcal{R} = \mathbb{Z}$. Norms of $a \in \mathcal{R}$ ($\|a\|$, $\|a\|_\infty$, $\|a\|_1$) are norms of its coefficient vector, and for $\vec{v} \in \mathcal{R}^m$, $\|\vec{v}\|$ is the Euclidean norm of its coefficient vector in $\mathbb{Z}^{md}$. The complex embeddings of $K$ are $\sigma_k: X \mapsto \zeta^k$ for odd $k \in \mathbb{Z}_{2d}$, and the {\em operator norm} of $a \in \mathcal{R}$ is $\opn{a} := \max_k |\sigma_k(a)|$. Multiplication by $a$ acts on coefficient vectors as a normal matrix with eigenvalues $\sigma_k(a)$, so
$$\|a\vec{v}\| \le \opn{a}\|\vec{v}\|, \qquad \opn{ab} \le \opn{a}\opn{b}, \qquad \|a\|_\infty \le \|a\| \le \opn{a} \le \|a\|_1.$$
For $0 \ne a \in \mathcal{R}$, the norm $\textsf{N}(a) = \prod_k \sigma_k(a)$ is a nonzero integer, and for a nonzero ideal $\mathfrak{a} \subseteq \mathcal{R}$, $\textsf{N}(\mathfrak{a}) = |\mathcal{R}/\mathfrak{a}| \ge 1$; both are multiplicative, extend to fractional ideals, and $\textsf{N}(a\mathcal{R}) = |\textsf{N}(a)|$.

\topic{Lattice Problems.} $\textsf{MSIS}_{n, M, q, \beta'}$ asks, given a uniform $\vec{M} \in \mathcal{R}_q^{n \times M}$, for a nonzero $\vec{w} \in \mathcal{R}^M$ with $\vec{M}\vec{w} \equiv \vec{0} \pmod q$ and $\|\vec{w}\| \le \beta'$; it is as hard as worst-case problems on module lattices~\cite{LS15} and trivial if $\beta' \ge q$. $\textsf{MLWE}$ asks to distinguish $(\vec{B}, \vec{B}\vec{s} + \vec{e})$ from uniform for uniform $\vec{B}$ and short $\vec{s}, \vec{e}$~\cite{LS15}. For a lattice coset $\Lambda + \vec{c}$ and $s > 0$, $D_{\Lambda + \vec{c}, s}$ is the discrete Gaussian with density proportional to $\exp(-\pi\|\vec{x}\|^2/s^2)$; its entries have standard deviation about $\sigma = s/\sqrt{2\pi}$.

\topic{Trapdoors.} We use module trapdoors of Micciancio and Peikert~\cite{MP12} without identity block. Let $q = b^k$ for an odd $b$, $\vec{g} = (1, b, \ldots, b^{k-1})$, and $\vec{G} = \vec{I}_n \otimes \vec{g} \in \mathcal{R}_q^{n \times nk}$. Key generation samples $\hat{\vec{A}} \in \mathcal{R}_q^{n \times \bar{m}}$ uniformly and a short $\vec{T} \in \mathcal{R}^{\bar{m} \times nk}$, and outputs $\vec{A} = [\hat{\vec{A}} \,|\, \vec{G} - \hat{\vec{A}}\vec{T}] \in \mathcal{R}_q^{n \times m}$, $m = \bar{m} + nk$, with trapdoor $\vec{T}$; then $\vec{A}\binom{\vec{T}}{\vec{I}} = \vec{G}$. With {\em computational keys} ($\bar{m} = 2n$, $\vec{T}$ with uniform coefficients in $[-\tau, \tau]$), $\vec{A}$ is pseudorandom under $\textsf{MLWE}$. With {\em statistical keys} ($\bar{m}$ larger, $\vec{T}$ Gaussian), it is statistically close to uniform for a suitable width of $\vec{T}$: for every modulus by the regularity theorem of~\cite[Thm.~7.4]{LPR13}, and at a width smaller by a factor of about $2\sqrt{d}$ for the moduli of Theorem~\ref{thm:regularity}.

{\em Key switch.} Write $\epsilon_{\textsf{key}}(Q)$ for the largest advantage, over quantum distinguishers that run in the time of our reductions, in the following game: the distinguisher chooses a set of at most $Q$ users and keeps a state; it then receives, for these users, either honestly generated public keys or independent uniform matrices, and for all other users honestly generated key pairs, secret keys included. If every honest key is within statistical distance $\delta_{\textsf{key}}$ of uniform, as for statistical keys, then $\epsilon_{\textsf{key}}(Q) \le Q\delta_{\textsf{key}}$. For computational keys, write $\hat{\vec{A}} = [\vec{A}_0 | \vec{A}_1]$ and $\vec{T} = \binom{\vec{S}}{\vec{E}}$ with $\vec{A}_0, \vec{A}_1 \in \mathcal{R}_q^{n \times n}$; if $\vec{A}_1$ is invertible, then $\vec{A}_1^{-1}\hat{\vec{A}}\vec{T} = \vec{A}'\vec{S} + \vec{E}$ with $\vec{A}' := \vec{A}_1^{-1}\vec{A}_0$ uniform, so a key hides $nk$ $\textsf{MLWE}$ instances with $n$ samples each, and a hybrid over users and columns loses a factor $Qnk$. The normal form of Applebaum {\em et al.}~\cite{ACPS09} moves the factor $Q$ into the number of samples. Let $\textsf{Adv}^{\textsf{MLWE}}_{M}(\chi)$ be the largest advantage, over quantum algorithms that run in the time of our reductions plus $Q\,\textsf{poly}(n, d, \log q)$, against $\textsf{MLWE}$ with secret rank $n$, $M$ samples, errors uniform in $[-\tau, \tau]$ and secrets drawn from $\chi$; let $U_\tau$ be uniform on $[-\tau, \tau]^{nd}$, and $p_{\textsf{sing}}$ the probability that a uniform matrix in $\mathcal{R}_q^{n \times n}$ is singular.

\begin{lemma}[Key switch]\label{lem:key switch}
For computational keys without a cutoff on $s_1(\vec{T})$, every $Q$ with $Qp_{\textsf{sing}} < 1$ and every distribution $\chi$,
\begin{align*}
\epsilon_{\textsf{key}}(Q) &\le \frac{nk}{1 - Qp_{\textsf{sing}}}\,\textsf{Adv}^{\textsf{MLWE}}_{2nQ}(\chi) + 2Qp_{\textsf{sing}}, \quad\text{and} \\
\epsilon_{\textsf{key}}(Q) &\le Qnk\,\textsf{Adv}^{\textsf{MLWE}}_{n}(U_\tau) + 2Qp_{\textsf{sing}}.
\end{align*}
\end{lemma}

In the proof (Appendix~\ref{app:keyswitch}), every block of $2n$ samples of one instance gives an independent instance in normal form, as the common secret cancels. If $X^d + 1$ has $g_p$ irreducible factors of degree $f_p$ modulo a prime $p$, then $p_{\textsf{sing}} \le \sum_{p \mid b} g_p/(p^{f_p} - 1)$, at most $2^{-177}$ for our parameters, and a cutoff on $s_1(\vec{T})$ adds $Q$ times its failure probability. In the first bound only the leading factor $nk$ is free of the number of users: the terms in $Qp_{\textsf{sing}}$ are not, and its instance has $2nQd$ integer samples, and with errors in a set of $2\tau + 1$ values, about $\binom{nd + 2\tau + 1}{2\tau + 1}$ samples let linearization solve $\textsf{MLWE}$~\cite{AG11}; Sect.~\ref{sec:Parameters} compares the two bounds. A public identity block, as in $[\vec{I} \,|\, \vec{A}']$, is outside this switch (Sect.~\ref{sec:Compact keys}).

{\em Sampling.} Let $s_1(\vec{T})$ be the largest singular value of $\vec{T}$, $\eta := \eta_{\epsilon_s}(\mathbb{Z}^{md})$ the smoothing parameter, $s_{\vec{G}} = \sqrt{b^2+1}\,\eta$, and $s \ge \sqrt{1 + b^{-2}}\,s_{\vec{G}}\sqrt{s_1(\vec{T})^2 + 1}$. Then $\texttt{SamplePre}(\vec{T}, u, s)$, which adds a perturbation with covariance $s^2\vec{I} - s_{\vec{G}}^2\binom{\vec{T}}{\vec{I}}\binom{\vec{T}}{\vec{I}}^{*}$ to $\binom{\vec{T}}{\vec{I}}\vec{z}$ for a gadget preimage $\vec{z}$~\cite{MP12,Pei10,GM18}, outputs $\vec{x}$ with $\vec{A}\vec{x} = u$ whose probabilities are within a factor $1 \pm \epsilon_{\textsf{pre}}$ of those of $D_{\Lambda^\perp_u(\vec{A}), s}$, with $\epsilon_{\textsf{pre}} := ((1 + \epsilon_s)/(1 - \epsilon_s))^3 - 1 \approx 6\epsilon_s$, hence within statistical distance $\epsilon_{\textsf{pre}}$ of it (Lemma~\ref{lem:sampler ratio}). Let $\beta := \kappa\sigma\sqrt{md}$, where $\kappa > 1$ makes the tail bound $\Pr[\|\vec{x}\| > \beta] \le (\kappa^2e^{1-\kappa^2})^{md/2}$~\cite{Ban93} at most the target error of Sect.~\ref{sec:Parameters} ($\kappa \approx 1.1$ for our parameters). We use two algorithms:
\begin{itemize}
    \item $\TProve(\vec{T}, u)$: repeat $\vec{x} \leftarrow \texttt{SamplePre}(\vec{T}, u, s)$ until $\|\vec{x}\| \le \beta$; output $\vec{x}$;
    \item $\Sim(\vec{A})$: repeat $\vec{x} \leftarrow D_{\mathbb{Z}^{md}, s}$ until $\|\vec{x}\| \le \beta$; output $(\vec{A}\vec{x}, \vec{x})$.
\end{itemize}
{\em Good keys.} We call a key pair {\em good}~\cite{GPV08,MP12,LPR13} if (i)~$\TProve$ terminates almost surely; (ii)~the image $\vec{A}\vec{x}$ of $(\vec{A}\vec{x}, \vec{x}) \leftarrow \Sim(\vec{A})$ is within $\epsilon_{\textsf{reg}}$ of uniform on $\mathcal{R}_q^n$; (iii)~the pair $(u, \TProve(\vec{T}, u))$ with uniform $u$ is within some $\epsilon_i \le \epsilon := \epsilon_{\textsf{pre}} + \epsilon_{\textsf{reg}} + 2^{-\Omega(md)}$ of $\Sim(\vec{A})$ ({\em simulatability}), and its probabilities are within a factor $1 \pm \delta$ of those of $\Sim(\vec{A})$, as is the image of $\Sim(\vec{A})$ for the uniform law ({\em ratio simulatability}); and (iv)~given $\vec{A}\vec{x}$, the vector of $\Sim(\vec{A})$ has min-entropy at least $md - 2$~\cite[Lemma~5.2]{GPV08}. All but a negligible fraction of honest keys are good; let $\delta_{\textsf{setup}}$ bound the probability that some honest key is not good or two honest keys coincide. For a set $J$ of good keys, let $e(J) := 1 - \prod_{i \in J}(1 - \epsilon_i) \le |J|\epsilon$, and let $e_j := 1 - (1 - \epsilon)^j \le j\epsilon$, so that $e(J) \le e_{|J|}$. $\Sim$ needs no trapdoor and is defined for every matrix, also for keys chosen by an adversary. Appendix~\ref{app:Sampling} gives explicit sufficient conditions for simulatability and min-entropy.

\topic{Threshold Ring Signatures.} A $(t, N)$-threshold ring signature consists of $\textsf{KeyGen}(1^\lambda) \rightarrow (\textsf{pk}, \textsf{sk})$, an interactive $\textsf{Sign}(\textsf{msg}, R, \{\textsf{sk}_i\}_{i \in S})$ for a ring $R$ of $N$ public keys and signers $S$ with $|S| \ge t$, and $\textsf{Verify}(\textsf{msg}, R, \sigma) \in \{0,1\}$~\cite{BrStSz02,HaSc20}. {\em Completeness} asks that honest signatures verify. {\em $t$-Anonymity} asks that an adversary, even given all secret keys, cannot distinguish signatures by two signer sets $S_0, S_1$ of the same size of its choice; we prove it statistically. Unforgeability is defined in Sect.~\ref{sec:QROM} (Definition~\ref{def:UF-AK}) for static corruptions and in Sect.~\ref{sec:Active} against malicious co-signers; adaptive corruptions are treated in.

\topic{Quantum Random Oracles.} The adversary may query $H$ in superposition. We switch random oracles together with the hidden data behind their answers by Lemma~\ref{lem:records} in Sect.~\ref{sec:QROM}.
\endgroup

\section{The Scheme}\label{sec:Scheme}

\begingroup\emergencystretch=2em
\topic{Constraint Matrices.} A matrix $\Lambda \in \mathcal{R}_q^{t \times N}$ is a {\em constraint matrix} if every $t \times t$ minor is a unit of $\mathcal{R}_q$. It acts on $\vec{u} = (u_1, \ldots, u_N) \in (\mathcal{R}_q^n)^N$ coordinate-wise. For $T \subseteq \llbracket N \rrbracket$ we write $\Lambda_T$ for the columns in $T$ and $\overline{T}$ for the complement.

\begin{lemma}[Unique completion]\label{lem:Unique completion}
Let $\Lambda$ be a constraint matrix and $T \subseteq \llbracket N \rrbracket$ with $|T| = t$. For every $\vec{z} \in (\mathcal{R}_q^n)^t$ and every $u_{\overline{T}}$, there is exactly one $u_T$ with $\Lambda\vec{u} = \vec{z}$, namely $u_T = \Lambda_T^{-1}(\vec{z} - \Lambda_{\overline{T}}u_{\overline{T}})$. In particular, $\Lambda: (\mathcal{R}_q^n)^N \rightarrow (\mathcal{R}_q^n)^t$ is surjective and all its fibres have the same size.
\end{lemma}

The Lagrange matrix $\Lambda_{k,i} = L_i(\alpha_k)$ of distinct nodes $x_i$ and anchors $\alpha_k$ is a constraint matrix over a field~\cite{BrStSz02}. We use {\em Vandermonde matrices} $\Lambda_{k,i} := x_i^{k-1}$ on nodes $x_1, \ldots, x_N \in \mathcal{R}$ whose differences are units of $\mathcal{R}_q$; the minor on columns $i_1 < \cdots < i_t$ is $\prod_{a < b}(x_{i_b} - x_{i_a})$, a unit. The constraint $\Lambda\vec{u} = \vec{z}$ prescribes the power sums $\sum_i x_i^{k-1}u_i = z_k$.

\begin{cons}[{Threshold ring signature $\textsf{TRS}[\Lambda]$}]\label{cons:TRS}
Let the parameters $d$, $n$, $q = b^k$, $m$, $s$ and $\beta$ be as in Sect.~\ref{sec:Preliminaries}, let $\Lambda = \Lambda^{(N)}$ be a constraint matrix for every ring size $t \le N \le N_{\max}$, and let $H$ be a random oracle with values in $(\mathcal{R}_q^n)^t$.
\begin{itemize}
    \item $\textsf{KeyGen}$: output $\textsf{pk} = \vec{A}$ and $\textsf{sk} = \vec{T}$ as in Sect.~\ref{sec:Preliminaries}.
    \item $\textsf{Sign}(\textsf{msg}, R, \{\vec{T}_i\}_{i \in S})$ for $R = (\vec{A}_1, \ldots, \vec{A}_N)$: the signers fix $T \subseteq S$ with $|T| = t$. A leader in $T$ samples $\textsf{salt} \leftarrow \{0,1\}^{2\lambda}$, computes $\vec{z} = H(\textsf{msg}, R, \textsf{salt})$, samples $(u_j, \vec{x}_j) \leftarrow \Sim(\vec{A}_j)$ for $j \notin T$, computes the forced instances $u_T = \Lambda_T^{-1}(\vec{z} - \Lambda_{\overline{T}}u_{\overline{T}})$, and sends $(\textsf{salt}, \vec{u})$ to the signers. Signer $i \in T$ checks $\Lambda\vec{u} = H(\textsf{msg}, R, \textsf{salt})$ and returns $\vec{x}_i \leftarrow \TProve(\vec{T}_i, u_i)$. The leader checks $\vec{A}_i\vec{x}_i = u_i$ and outputs $\sigma = (\textsf{salt}, \vec{x}_1, \ldots, \vec{x}_N)$.
    \item $\textsf{Verify}(\textsf{msg}, R, \sigma)$: accept iff the keys of $R$ are pairwise distinct, $\|\vec{x}_i\| \le \beta$ for all $i$, and $\Lambda(\vec{A}_1\vec{x}_1, \ldots, \vec{A}_N\vec{x}_N) = H(\textsf{msg}, R, \textsf{salt})$.
\end{itemize}
\end{cons}

The instances are recovered as $u_i = \vec{A}_i\vec{x}_i$ and need not be sent; the signature has about $2\lambda + Nmd\log_2(\sigma\sqrt{2\pi e})$ bits after entropy coding, with $\sqrt{2\pi e} \approx 4.13$, neglecting discretization, truncation and framing. For Vandermonde matrices on monomial nodes $x_i = X^{a_i}$, computing $\Lambda\vec{u}$ needs only signed rotations of coefficients, and signers compute $u_T$ with Lagrange's formula and explicit inverses of the node differences (Appendix~\ref{app:Implementation}). Every position is checked against its own key, and the hash input contains no signer-dependent data.

\begin{theorem}[Completeness]\label{thm:completeness}
$\textsf{TRS}[\Lambda]$ is complete with probability $1$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:Unique completion}, $\Lambda\vec{u} = \vec{z}$ for the leader's $\vec{u}$, so the signers' check passes. $\TProve$ and $\Sim$ output $\vec{x}_i$ with $\vec{A}_i\vec{x}_i = u_i$ and $\|\vec{x}_i\| \le \beta$, and the verifier recomputes the same $\vec{z}$.
\end{proof}

For a ring $R$ with secret keys $(\vec{T}_i)_i$ and $\vec{z}$, let $\textsf{Ideal}(\vec{z})$ be the distribution of $(\vec{x}_i)_{i \in \llbracket N \rrbracket}$ in which $\vec{u}$ is uniform on $\{\vec{u}: \Lambda\vec{u} = \vec{z}\}$ and $\vec{x}_i \leftarrow \TProve(\vec{T}_i, u_i)$ independently. It does not depend on any signer set.

\begin{lemma}[Signatures are close to ideal]\label{lem:close to ideal}
For fixed $R$ with good keys, $\textsf{msg}$, $S$, $\textsf{salt}$ and $\vec{z} = H(\textsf{msg}, R, \textsf{salt})$, the vectors of an honest signature with this salt are within statistical distance $e_{N-t} \le (N - t)\epsilon$ of $\textsf{Ideal}(\vec{z})$.
\end{lemma}

\begin{proof}
Replace the $N - t$ simulated pairs by pairs $(u_j, \TProve(\vec{T}_j, u_j))$ with uniform $u_j$; by simulatability and independent maximal couplings this costs at most $e(\overline{T}) \le e_{N-t}$. Then $u_{\overline{T}}$ is uniform and, by Lemma~\ref{lem:Unique completion}, $\vec{u}$ is uniform on the fibre of $\vec{z}$, and every $\vec{x}_i$ is an independent output of $\TProve$.
\end{proof}

\begin{theorem}[$t$-Anonymity]\label{thm:anonymity}
Fix the ring, $\textsf{msg}$, the salt and $\vec{z}$, and let $T_0, T_1$ be quorums whose keys are good; the keys outside $T_0 \cup T_1$ may be arbitrary, even chosen by the adversary. Even given all secret keys, signatures by $T_0$ and by $T_1$ are within statistical distance
$$\min\{1,\ e(T_0 \setminus T_1) + e(T_1 \setminus T_0)\} \le 2r\epsilon, \qquad r := |T_0 \setminus T_1| \le \min(t, N - t).$$
Hence every adversary, even unbounded and given all secret keys, has advantage at most $\min(t, N - t)\,\epsilon$ in the $t$-anonymity game when the keys of the two quorums are good.
\end{theorem}

\begin{proof}
Let $I := T_0 \cup T_1$ and fix the simulated pairs outside $I$. In the signature by $T_b$, replace the $r$ simulated pairs on $I \setminus T_b = T_{1-b} \setminus T_b$ by pairs $(u_j, \TProve(\vec{T}_j, u_j))$ with uniform $u_j$; with independent maximal couplings, this costs at most $e(T_{1-b} \setminus T_b)$. Then, by Lemma~\ref{lem:Unique completion}, $u_I$ is uniform on the fibre of $\vec{z}$ given $u_{\overline{I}}$ in both cases, followed by independent outputs of $\TProve$ on $I$, so the two modified distributions coincide. Averaging over the pairs outside $I$ and the triangle inequality give the bound, and $r \le \min(t, N - t)$ as $T_0 \setminus T_1$ lies in $T_0$ and outside $T_1$. The salt is uniform in both cases, so the advantage, half the distance, is at most $r\epsilon$.
\end{proof}

The bound holds pointwise in the hash value and in the keys outside $T_0 \cup T_1$; Theorem~\ref{thm:QROM} uses it in this form, with adversarially chosen keys. By mixing, it also covers quorums chosen at random before fresh signing coins. For several challenges the distances add up, and if honest keys fail to be good with probability $\delta_{\textsf{setup}}$, the unconditional distance grows by at most $\delta_{\textsf{setup}}$. Anonymity concerns the released signature, not the messages between the signers. Co-signers trust the leader's instances; Sect.~\ref{sec:Active} shows that a malicious leader can exploit this, and gives a variant that avoids it.
\endgroup

\section{Cancellable Constraint Matrices}\label{sec:Cancellable}

\begingroup\emergencystretch=2em
\begin{definition}[Cancellations]\label{def:cancellable}
Let $\Lambda \in \mathcal{R}_q^{t \times N}$ be a constraint matrix and $B \subseteq \llbracket N \rrbracket$ with $|B| \le t - 1$. A {\em $B$-cancellation} is a nonzero $\vec{\mu} \in \mathcal{R}^N$ with $\mu_i = 0$ for $i \in B$ and $\vec{\mu} \equiv \vec{c}^{\top}\Lambda \pmod q$ for some $\vec{c} \in \mathcal{R}_q^t$. Its norm is $\opn{\vec{\mu}} := \max_i \opn{\mu_i}$. Let $\gamma_b(\Lambda) := \max_{|B| = b}\min_{\vec{\mu}}\opn{\vec{\mu}}$, the minimum over $B$-cancellations. We call $\Lambda$ {\em $\gamma$-cancellable} if $\gamma_{t-1}(\Lambda) \le \gamma$.
\end{definition}

Since $\Lambda_B$ has fewer than $t$ columns, nonzero vectors $\vec{c}$ with $\vec{c}^{\top}\Lambda_B \equiv \vec{0}$ exist; the point of the definition is that the cancellation has {\em short} representatives. A short cancellation is nonzero at every position outside $B$: if $|B| = t - 1$ and $\opn{\vec{\mu}} < q$, then $\vec{\mu} \not\equiv \vec{0} \pmod q$, as a nonzero multiple of $q$ has operator norm at least $q$, so $\vec{c} \not\equiv \vec{0}$, and as the minor of $\Lambda$ on the $t$ positions $B \cup \{i\}$ is a unit, $\mu_i \not\equiv 0 \pmod q$ for every $i \notin B$. Every $C'$-cancellation with $C' \supseteq B$ is a $B$-cancellation, so $\gamma_b \le \gamma_{t-1}$. Our reductions compute a cancellation after the forgery, so we also need one of norm at most $\gamma$ to be computable in polynomial time; this holds for all cancellations in this paper.

\begin{lemma}[Two cancellable families]\label{lem:cancellable}
Let $\Lambda$ be the Vandermonde matrix on nodes $x_1, \ldots, x_N$, let $B$ with $|B| = b \le t - 1$, and let $\vec{c}$ hold the coefficients of $p_B(Y) := \prod_{j \in B}(Y - x_j)$, padded with zeros. Then $\vec{\mu} = \vec{c}^{\top}\Lambda$, computed over $\mathcal{R}$, satisfies $\mu_i = p_B(x_i) = \prod_{j \in B}(x_i - x_j)$.
\begin{enumerate}
    \item {\em Integer nodes} ($d = 1$, $x_i = i$, $q$ prime, $q > N - 1$): $\Lambda$ is a constraint matrix and $\gamma_b(\Lambda) \le (N-1)!/(N-1-b)!$; in particular it is $\gamma_{t,N}$-cancellable with $\gamma_{t,N} := (N-1)!/(N-t)!$.
    \item {\em Monomial nodes} ($x_i = X^{a_i}$ for distinct $a_i \in \mathbb{Z}_{2d}$, $N \le 2d$, any odd $q$): $\Lambda$ is a constraint matrix and $\gamma_b(\Lambda) \le 2^b$; in particular it is $2^{t-1}$-cancellable.
\end{enumerate}
\end{lemma}

\begin{proof}
$(\vec{c}^{\top}\Lambda)_i = \sum_k c_k x_i^{k-1} = p_B(x_i)$, which vanishes on $B$ and is nonzero elsewhere. (1)~For $i \notin B$, $|p_B(i)|$ is a product of $b$ positive integers whose $k$-th largest is at most $N - k$, as at most $k - 1$ points of $\llbracket N \rrbracket$ lie at distance at least $N - k + 1$ from $i$; the minors are products of nonzero differences of absolute value below $q$, hence units. The $\mu_i$ are used as integers, without reduction modulo $q$. (2)~For $a \ne a'$, $X^a - X^{a'} = X^{a'}(X^\delta - 1)$ with $0 < \delta < 2d$, and $2/(X^\delta - 1) \in \mathcal{R}$~\cite{BCKLN14}, so differences of nodes divide $2$ and are units modulo odd $q$; and $|\sigma_k(X^a - X^{a'})| = |\zeta^{ka} - \zeta^{ka'}| \le 2$, so $\opn{p_B(x_i)} \le 2^b$.
\end{proof}

For $t = 1$ both families are the all-ones row, with $\gamma = 1$. The bound $2^{t-1}$ does not depend on $N$, whereas $\gamma_{t,N}$ grows like $N^{t-1}$; Table~\ref{tab:gamma} compares them. Lagrange coefficients on random nodes are essentially uniform modulo $q$ and have no useful $\gamma$; on the nodes $1, \ldots, N$ with anchors $N + 1, \ldots, N + t$ they are integers of binomial size, e.g.\ $L_i(N+1) = (-1)^{N-i}\binom{N}{i-1}$. Section~\ref{sec:Monomial} shows that rescaling lowers $2^{t-1}$ to $2^{o(t)}$ when the nodes lie in a subgroup of order $2D$ with $\log D = o(t)$, and Corollary~\ref{cor:integer optimal} that, under its growth and modulus conditions, $\gamma_{t,N}$ is optimal for integer nodes up to a factor $1 - o(1)$ among reductions of the kind used below, though not exactly (Appendix~\ref{sec:Scalar}).

\begin{table}[t]
\centering
\caption{The norm loss $\log_2\gamma$ of Theorem~\ref{thm:QROM} for integer nodes ($\gamma_{t,N}$) and monomial nodes ($2^{t-1}$, for $N \le 2d$). Each bit of $\log_2\gamma$ adds one bit to the $\textsf{MSIS}$ norm bound.}\label{tab:gamma}
\begin{tabular}{lcccccc}
\toprule
$(t, N)$ & $(2, 16)$ & $(4, 64)$ & $(8, 64)$ & $(8, 256)$ & $(16, 256)$ & $(32, 512)$ \\
\midrule
Integer nodes & $3.9$ & $17.9$ & $41.3$ & $55.8$ & $119.3$ & $277.6$ \\
Monomial nodes & $1$ & $3$ & $7$ & $7$ & $15$ & $31$ \\
\bottomrule
\end{tabular}
\end{table}
\endgroup

\section{Tight Security in the Quantum Random Oracle Model}\label{sec:QROM}

\begingroup\emergencystretch=2em
\begin{definition}[Unforgeability with adversarially chosen keys]\label{def:UF-AK}
In the game $t$-$\textsf{UF}$-$\textsf{AK}$, the adversary $\mathcal{A}$ announces a number $Q_K$ of honest users and a set $C \subseteq \llbracket Q_K \rrbracket$ of corrupted ones. The challenger generates $(\textsf{pk}_j, \textsf{sk}_j) \leftarrow \textsf{KeyGen}$ for $j \in \llbracket Q_K \rrbracket$ and gives all $\textsf{pk}_j$, and $\textsf{sk}_j$ for $j \in C$, to $\mathcal{A}$. $\mathcal{A}$ has (quantum) access to $H$ and classical access to a signing oracle that, on $(\textsf{msg}, R, S)$, where $R$ is any ring of size at most $N_{\max}$, possibly with keys chosen by $\mathcal{A}$, and $S$ is a set of $t$ positions of $R$ holding keys $\textsf{pk}_j$ with $j \notin C$, returns an honest signature. $\mathcal{A}$ outputs $(\textsf{msg}^*, R^*, \sigma^*)$ with $t \le |R^*| \le N_{\max}$ and wins if $\textsf{Verify}$ accepts, no signing query was made on $(\textsf{msg}^*, R^*)$, and at most $t - 1$ positions of $R^*$ hold keys other than $\textsf{pk}_j$ with $j \notin C$.
\end{definition}

Keys chosen by $\mathcal{A}$ may appear at arbitrary positions, in signing queries and in the forgery; corruptions are static.

\topic{Switching random-oracle records.} A signing query can depend on earlier quantum queries to $H$, so the response at its input cannot be replaced by comparing distributions at one fixed input. We therefore switch the whole random oracle, together with the hidden data behind every answer, at once. The first bound of the following lemma is an instance of the polynomial method for quantum oracles~\cite{Zha12}. The second has the form of the bound $8q\,d_H$ of Beckmann and Majenz~\cite[Thm.~3]{BM26} for $q$ quantum queries to an oracle whose outputs are drawn from one of two laws at Hellinger distance $d_H$, which they show to be asymptotically tight; we need it for laws that depend on the input and for classical queries that reveal whole records, and get the constant $2\sqrt{2}$. As $\eta/\sqrt{2} \le d_H \le \sqrt{\eta}$ at statistical distance $\eta$, the first bound is the smaller one when $d_H$ is near $\sqrt{\eta}$, and the second when $d_H = O(\eta)$, as for laws whose ratio is close to $1$. See also~\cite{BH26} for indistinguishability lifting.

\begin{lemma}[Switching records]\label{lem:records}
Let $\mathcal{X}$ be finite, and for $X \in \mathcal{X}$ let $P_X$ and $P'_X$ be distributions on a finite set with statistical distance at most $\eta$. Let $\mathcal{T}$ (resp.\ $\mathcal{T}'$) be a table of independent {\em records} $\mathcal{T}(X) \leftarrow P_X$ (resp.\ $\mathcal{T}'(X) \leftarrow P'_X$). Consider a quantum experiment that uses the table only through $Q_H$ quantum queries to $X \mapsto f(\mathcal{T}(X))$, $Q_S$ classical queries returning $g(\mathcal{T}(X))$ at classical inputs, and one final classical query returning a whole record, for fixed functions $f, g$. Let $D_0 := 2Q_H + Q_S + 1$. Its acceptance probabilities with $\mathcal{T}$ and $\mathcal{T}'$ differ by at most
$$\Xi(\eta) := \min\big\{1,\ 2D_0^2\eta,\ 2(Q_H + Q_S + 1)\sqrt{2\eta}\big\},$$
and also by at most $2\sqrt{2}(Q_H + Q_S + 1)\max_X d_H(P_X, P'_X)$, where $d_H(P, P') := (1 - \sum_a\sqrt{P(a)P'(a)})^{1/2} \le \sqrt{\eta}$ is the Hellinger distance. If the probabilities of $P'_X$ are within a factor $1 \pm \delta$ of those of $P_X$, with $\delta \le 1/2$, then $d_H(P_X, P'_X) \le \delta/\sqrt{2}$; for laws of $j$ independent components with this property, $d_H \le \sqrt{j/2}\,\delta$. With either table, the acceptance probability does not change if the records are only $D_0$-wise independent.
\end{lemma}

\begin{proof}
Fix a table and let $I_{X,a}$ indicate $\mathcal{T}(X) = a$. A quantum query is the unitary $\sum_{X,a}I_{X,a}\,|X\rangle\langle X| \otimes V_{f(a)}$, linear in the indicators, so applying it to a density matrix raises the degree in the indicators by at most $2$; a classical query branches on one indicator, and so does the final query. Hence the acceptance probability is a polynomial of degree at most $D_0$ in the indicators; products of indicators at the same $X$ collapse, so it involves the table at no more than $D_0$ distinct inputs, which proves the last claim. For the bound $2D_0^2\eta$, write $P_X = (1 - \eta)O_X + \eta E_X$ and $P'_X = (1 - \eta)O_X + \eta E'_X$, with $O_X$ the normalized pointwise minimum of $P_X$ and $P'_X$ scaled to mass $1 - \eta$. For $u \in [0, 1]$, let $f(u)$ be the acceptance probability with independent records drawn from $(1 - u)O_X + uE_X$. By the above, $f$ is a polynomial of degree at most $D_0$ with values in $[0,1]$ on $[0,1]$, so $|f'| \le D_0^2$ there by Markov's inequality, applied to $2f((y+1)/2) - 1$ on $[-1, 1]$; hence $|f(\eta) - f(0)| \le D_0^2\eta$. The same holds for $E'_X$, and both polynomials agree at $u = 0$. For the second bound, purify each record as $|\psi_X\rangle = \sum_a\sqrt{P_X(a)}\,|a\rangle$ in its own register, implement all queries as unitaries controlled on the record registers in the computational basis (classical answers are copied to fresh registers), and trace the record registers out at the end, which gives the classical mixture. Let $W_X$ be the rotation in the plane of $|\psi_X\rangle$ and $|\psi'_X\rangle$ that maps one to the other; then $\|W_X - I\| = \||\psi_X\rangle - |\psi'_X\rangle\| = \sqrt{2}\,d_H(P_X, P'_X)$, which is at most $\sqrt{2\eta}$, as $1 - \sum_a\sqrt{P_X(a)P'_X(a)}$ is at most the statistical distance. The experiment with $\mathcal{T}'$ is the experiment with $\mathcal{T}$ in which every query $U$ is replaced by $W^{*}UW$ for $W = \bigotimes_X W_X$; for a query, all rotations but $W_X$ on the queried input cancel, so $\|W^{*}UW - U\| \le 2\sqrt{2}\max_X d_H(P_X, P'_X)$, and the other steps commute with $W$. Summing over the $Q_H + Q_S + 1$ queries bounds the distance of the final states, and hence the difference of the acceptance probabilities. For the ratio bound, write $r(a) := P'_X(a)/P_X(a) \in [1 - \delta, 1 + \delta]$; as $\sqrt{r} \ge 1 + (r - 1)/2 - (r - 1)^2/2$ for $r \ge 1/2$ and $\sum_aP_X(a)(r(a) - 1) = 0$, we get $d_H^2 = \sum_aP_X(a)(1 - \sqrt{r(a)}) \le \delta^2/2$; for product laws, $1 - \prod_iB_i \le \sum_i(1 - B_i)$ for the Bhattacharyya coefficients $B_i \in [0, 1]$ of the components, and a function of a record, such as $\vec{z}$, has no larger Hellinger distance.
\end{proof}

\begin{theorem}[Tight QROM security from MSIS]\label{thm:QROM}
Let $\Lambda^{(N)}$ be $\gamma_N$-cancellable for all $t \le N \le N_{\max}$, with cancellations computable in polynomial time, and let $r_0 := \min(t, N_{\max} - t)$. For every quantum adversary $\mathcal{A}$ in the $t$-$\textsf{UF}$-$\textsf{AK}$ game that makes $Q_H$ quantum queries to $H$ and $Q_S$ signing queries, there is an adversary $\mathcal{B}$ against $\textsf{MSIS}_{n, Q_K m, q, \beta'}$ with $\beta' := 2\beta\max_N\gamma_N\sqrt{N - t + 1}$, which runs $\mathcal{A}$ once and, on top of its running time, makes $O(Q_H + Q_S)$ evaluations of a bounded circuit that computes random-oracle records with accuracy $\eta_{\textsf{rec}}$ (see the proof), such that, with $\Xi$ as in Lemma~\ref{lem:records},
\begin{align*}\textsf{Adv}^{t\textsf{-UF-AK}}(\mathcal{A}) \le\ & \textsf{Adv}^{\textsf{MSIS}}(\mathcal{B}) + \epsilon_{\textsf{key}}(Q_K) + \delta_{\textsf{setup}} + 2Q_Se_{r_0} \\ & + \binom{Q_S}{2}2^{-2\lambda} + 2^{-md+2} + \Xi_t + \Xi(\eta_{\textsf{rec}}),\end{align*}where $\Xi_t := \min\{\Xi(e_t),\ 2(Q_H + Q_S + 1)\sqrt{t}\,\delta\}$, with $\delta$ the error of ratio simulatability.
The reduction guesses neither a random-oracle query nor a position.
\end{theorem}

The proof is in Appendix~\ref{app:qrom}. In outline, the reduction keeps two tables of {\em records}, one holding the vectors that an honest signer would produce and one holding outputs of $\Sim$ at every position, and answers $H$ at every input with $\Lambda$ applied to the images of the record there. Four games take the real signing oracle to a reduction that uses no secret key of an uncorrupted user: the quorum of a signing query is replaced by a canonical one, which statistical anonymity allows; repeated signing points are excluded by the salt; the whole table is switched at once by Lemma~\ref{lem:records}, together with the preimages that signing queries reveal; and the records are then computed by circuits of bounded independence~\cite{Zha12}. On a forgery, the reduction computes a cancellation for the at most $t - 1$ positions outside its control, which it may choose {\em after} seeing the forgery, and outputs $(\mu_i(\vec{x}^*_i - \hat{\vec{x}}_i))_i$; the min-entropy of the hidden vectors makes it nonzero except with probability $2^{-md+2}$.

In $\Xi_t$, the bound $2D_0^2e_t \le 2D_0^2t\epsilon$ is quadratic in the number of queries, and $2(Q_H+Q_S+1)\sqrt{t}\,\delta$, which needs errors bounded as ratios, is linear in it; this is the bound that our parameters use (Sect.~\ref{sec:Parameters}). Both are negligible for $\epsilon, \delta = 2^{-\Omega(md)}$, as is $\Xi(\eta_{\textsf{rec}})$ for negligible $\eta_{\textsf{rec}}$ (Appendix~\ref{app:Sampling}). As $e_j \le j\epsilon$, the bound is at most the one with $2Q_Sr_0\epsilon$ and $\Xi(t\epsilon)$, and if all $\gamma_N \le \gamma$, then $\beta' \le 2\gamma\beta\sqrt{N_{\max} - t + 1}$. Theorems~\ref{thm:active}(2), \ref{thm:seeded keys}, \ref{thm:approx} and~\ref{thm:approx plus} use $\Xi(e_t)$ through the same switch, and it may be replaced there in the same way by $2Q'\sqrt{t}\,\delta$, with $Q'$ the number of queries that read the table, plus one; switches that condition records on an event, such as regularity in Theorem~\ref{thm:seeded keys} or small residues in Theorem~\ref{thm:approx}, keep their $\Xi$.

\topic{Stronger freshness.} Theorem~\ref{thm:QROM} also holds if the condition that $(\textsf{msg}^*, R^*)$ was never signed is replaced by the following: either $X^*$ was never a signing point, or the vectors of $\sigma^*$ at the finally uncorrupted honest positions differ from those of the signature returned at $X^*$. As $\textsf{G}_2$ aborts on repeated signing points, there is only one such signature, and the record at $X^*$ holds its vectors. Choose $C'$ to avoid one position where they differ, which is possible as $N^* \ge t$; then that $\vec{v}_i$ is nonzero, and no entropy is needed. For rings whose positions all hold uncorrupted honest keys, this is strong unforgeability, provided that signatures have a canonical encoding.

\begin{corollary}[Monomial nodes]\label{cor:QROM monomial}
With Vandermonde matrices on monomial nodes and $N_{\max} \le 2d$, $\textsf{TRS}[\Lambda]$ is $t$-$\textsf{UF}$-$\textsf{AK}$ secure in the QROM under $\textsf{MSIS}_{n, Q_K m, q, 2^t\beta\sqrt{N_{\max} - t + 1}}$, with a tight reduction. If the forged ring, of size $N^*$, has at most $b$ positions that do not hold uncorrupted honest keys, the same reduction outputs a solution of norm at most $2^{b+1}\beta\sqrt{N^* - b}$, and the entropy term becomes $2^{-(md-2)(N^*-b)}$.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:cancellable} and Theorem~\ref{thm:QROM}; for the refinement, take $C' := B$, the set of the non-honest positions padded canonically to size $b$, at a reused signing point avoiding a changed position, and the $B$-cancellation $\mu_i = p_B(x_i)$, of norm at most $2^b$, which is nonzero at all $N^* - b$ other positions.
\end{proof}

\begin{remark}[Scope]\label{remark: QROM scope}
(i)~The classical-ROM reduction, which absorbs Lagrange coefficients into the keys, has no norm loss but needs a fixed ring and corruptions announced before key generation, and loses $Q_H + 1$; for $t \le 8$, the norm loss $2^{t-1}$ costs at most about as much (Sect.~\ref{sec:Parameters}). (ii)~For computational keys, Lemma~\ref{lem:key switch} makes the whole bound tight in $Q_K$ under $\textsf{MSIS}$ and $\textsf{MLWE}$ with $2nQ_K$ samples; statistical keys make it tight under $\textsf{MSIS}$ alone, with about four times larger signatures. (iii)~Keys must have no identity block: for $[\vec{I}_n | \vec{A}']$ keys, $\textsf{MSIS}$ on the concatenation is trivial, which Sect.~\ref{sec:Compact keys} turns into forgeries. (iv)~The proof uses only simulatability, the min-entropy of $\Sim$ and the key switch; Appendix~\ref{app:Sampling} gives sufficient conditions for the first two. (v)~Tightness means that $\textsf{Adv}^{\textsf{MSIS}}$ has coefficient one; a smaller cancellation bound only shrinks $\beta'$, without changing the signatures. With $D_0$-wise independent tapes, $\mathcal{B}$ spends time quadratic in the number of queries on evaluating the oracle, as is usual when simulating a quantum random oracle~\cite{Zha12}; a quantum-secure pseudorandom function makes this linear, at the price of its advantage. (vi)~Signing sessions are honest and corruptions static; Sects.~\ref{sec:Active} and~\ref{sec:Adaptive} lift both restrictions.
\end{remark}
\endgroup

\section{Cancellation-Based Reductions}\label{sec:Reductions}

\begingroup\emergencystretch=2em
Theorem~\ref{thm:QROM} pays for tightness with the norm $\gamma$ of a cancellation, which the parameters pay for in the modulus: for $t = 16$ they are about $44\%$ larger than those for the classical proof with $64$ bits added for its $Q_H$-loss, and for $t = 50$ the loss $2^{49}$ makes the tight proof impractical (Sect.~\ref{sec:Parameters}). This section and the next ask how small that loss can be; Sect.~\ref{sec:Adaptive} asks what adaptive corruptions cost.

\begingroup\emergencystretch=2em
The reduction of Theorem~\ref{thm:QROM} may use any cancellation; we ask what reductions of this type can achieve, from above and from below.

\begin{definition}[Cancellation-based reductions]\label{def:cancellation reduction}
A reduction is {\em cancellation-based} for a constraint matrix $\Lambda$ if, for a forgery whose non-honest positions lie in $C'$ with $|C'| = t - 1$, it outputs $\vec{w}$ with blocks $\mu_i(\vec{x}^*_i - \hat{\vec{x}}_i)$ for a $C'$-cancellation $\vec{\mu}$ (Definition~\ref{def:cancellable}), where $\hat{\vec{x}}_i$ are its own preimages. Its {\em loss} on $C'$ is $\opn{\vec{\mu}}$.
\end{definition}

The reduction of Theorem~\ref{thm:QROM} is cancellation-based, and so is every variant that rescales $\vec{c}$, also modulo $q$. Since the adversary controls $\vec{x}^*_i$ and may concentrate it on the embedding where $|\sigma_k(\mu_i)|$ is largest, $2\opn{\vec{\mu}}\beta\sqrt{N}$ is the norm bound that such a reduction can guarantee. Below, $\Lambda$ is the Vandermonde matrix on nodes $x_1, \ldots, x_N \in \mathcal{R}$ with unit differences modulo $q$, and for $|C'| = t - 1$ we let $p_{C'}(Y) = \prod_{j \in C'}(Y - x_j)$,
$$G_k(C') := \max_{i \notin C'}|\sigma_k(p_{C'}(x_i))|, \qquad P := \max_{C'}\max_k G_k(C'),$$
and $\mathfrak{g}_{C'} \subseteq \mathcal{R}$ the ideal generated by the $p_{C'}(x_i)$, $i \notin C'$.

\begin{lemma}[Lifting]\label{lem:lifting}
If $\vec{\mu}$ is a $C'$-cancellation with $\opn{\vec{\mu}} < q/(4P)$, then there is $\nu \in K^\times$ with $\mu_i = \nu\,p_{C'}(x_i)$ for all $i \notin C'$.
\end{lemma}

\begin{proof}
Let $\vec{\mu} \equiv \vec{c}^{\top}\Lambda$ with $\vec{c}^{\top}\Lambda_{C'} \equiv \vec{0}$, and let $\vec{c}_0$ be the coefficient vector of $p_{C'}$, whose last entry is $1$. Then $\vec{c} - c_t\vec{c}_0$ vanishes on $\Lambda_{C'}$ and has last entry $0$, so its first $t - 1$ entries vanish on the $(t-1) \times (t-1)$ Vandermonde matrix of the nodes in $C'$, which is invertible modulo $q$; hence $\vec{c} \equiv c_t\vec{c}_0$ and $\mu_i \equiv c_t\,p_{C'}(x_i)$. For $i, i' \notin C'$, $e := \mu_i p_{C'}(x_{i'}) - \mu_{i'}p_{C'}(x_i) \equiv 0 \pmod q$ and $\|e\|_\infty \le \opn{e} \le 2\opn{\vec{\mu}}P < q/2$, so $e = 0$. Fix $i_1 \notin C'$ with $\mu_{i_1} \ne 0$ and put $\nu := \mu_{i_1}/p_{C'}(x_{i_1})$; then $\mu_i = \nu p_{C'}(x_i)$ for all $i \notin C'$, as $p_{C'}(x_i) \ne 0$.
\end{proof}

\begin{theorem}[A lower bound for cancellation-based reductions]\label{thm:LB}
If $q \ge 4P^2$, then every $C'$-cancellation satisfies
$$\opn{\vec{\mu}} \ \ge\ \Gamma_{\textsf{LB}}(C') := \Big(\frac{\prod_{k} G_k(C')}{\textsf{N}(\mathfrak{g}_{C'})}\Big)^{1/d},$$
where $k$ runs over the $d$ embeddings. Consequently, every cancellation-based reduction loses at least $\max_{C'}\Gamma_{\textsf{LB}}(C')$ on some position set.
\end{theorem}

\begin{proof}
As $\Gamma_{\textsf{LB}}(C') \le \max_k G_k(C') \le P \le q/(4P)$, we may assume $\opn{\vec{\mu}} < q/(4P)$, so $\mu_i = \nu p_{C'}(x_i)$ by Lemma~\ref{lem:lifting}. Since $\nu p_{C'}(x_i) \in \mathcal{R}$ for all $i \notin C'$, $\nu\mathfrak{g}_{C'}$ is a nonzero integral ideal and $|\textsf{N}(\nu)|\,\textsf{N}(\mathfrak{g}_{C'}) \ge 1$. Hence
$$\opn{\vec{\mu}} = \max_k |\sigma_k(\nu)|\,G_k(C') \ge \Big(\prod_k |\sigma_k(\nu)|\,G_k(C')\Big)^{1/d} \ge \Gamma_{\textsf{LB}}(C').$$
\end{proof}

For monomial nodes, every $x_i - x_j = X^{a_j}(X^\delta - 1)$ generates the ideal $(1 - \zeta)^{2^{v}}$ with $v = v_2(\delta)$, since $2$ is totally ramified in $K$ and $\textsf{N}(1 - \zeta^\delta) = 2^{2^v}$; so $\mathfrak{g}_{C'} = (1 - \zeta)^{e}$ with $e = \min_{i \notin C'}\sum_{j \in C'}2^{v_2(a_i - a_j)}$ and $\textsf{N}(\mathfrak{g}_{C'}) = 2^e$. For $d = 1$, $\Gamma_{\textsf{LB}}(C') = \max_i|p_{C'}(i)|/\gcd_i p_{C'}(i)$, which is attained by $\nu = 1/\gcd$, so the bound is exact.

For $d \ge 2$ the bound is tight up to a factor that depends only on the field. Here $\mathcal{R} = \mathbb{Z}[\zeta]$ with $\zeta$ a primitive $2d$-th root of unity, whose discriminant has absolute value $d^d$.

\begin{theorem}[Theorem~\ref{thm:LB} is tight up to $\sqrt{2d/\pi}$]\label{thm:minkowski}
For every $C'$ with $|C'| = t - 1$, there is a $C'$-cancellation $\mu_i = \nu\,p_{C'}(x_i)$ with $\nu \in \mathfrak{g}_{C'}^{-1}$ and $\opn{\vec{\mu}} \le \sqrt{2d/\pi}\,\Gamma_{\textsf{LB}}(C')$. Hence, if $q \ge 4P^2$, the smallest norm of a $C'$-cancellation lies between $\Gamma_{\textsf{LB}}(C')$ and $\sqrt{2d/\pi}\,\Gamma_{\textsf{LB}}(C')$, and
$$\max_{C'}\Gamma_{\textsf{LB}}(C') \ \le\ \gamma_{t-1}(\Lambda) \ \le\ \sqrt{2d/\pi}\,\max_{C'}\Gamma_{\textsf{LB}}(C').$$
\end{theorem}

\begin{proof}
Identify $\mathbb{C}^{d/2}$, one coordinate for each pair of conjugate embeddings, with $\mathbb{R}^d$. Then $\sigma(\mathcal{R})$ has covolume $2^{-d/2}d^{d/2}$, and $\sigma(\mathfrak{g}_{C'}^{-1})$ has covolume $2^{-d/2}d^{d/2}/\textsf{N}(\mathfrak{g}_{C'})$. The convex symmetric body of all $y$ with $|y_k| \le \lambda/G_k(C')$ for every pair $k$ has volume $\pi^{d/2}\lambda^d/\prod_kG_k(C')$, where the product runs over all $d$ embeddings. For $\lambda = \sqrt{2d/\pi}\,\Gamma_{\textsf{LB}}(C')$ this volume is $2^d$ times the covolume, so by Minkowski's theorem the body contains $\sigma(\nu)$ for some nonzero $\nu \in \mathfrak{g}_{C'}^{-1}$. Then $\mu_i := \nu\,p_{C'}(x_i) \in \mathcal{R}$, and $|\sigma_k(\mu_i)| \le |\sigma_k(\nu)|G_k(C') \le \lambda$ for all $i \notin C'$ and all $k$. As $\mathfrak{g}_{C'}$ is generated by products of node differences, which are units modulo $q$, $\nu$ reduces to an element $\bar{\nu}$ of $\mathcal{R}_q$, and $\vec{c} := \bar{\nu}\vec{c}_0$, with $\vec{c}_0$ as in Lemma~\ref{lem:lifting}, gives $\vec{\mu} \equiv \vec{c}^{\top}\Lambda$, so $\vec{\mu}$ is a $C'$-cancellation. The rest follows from Theorem~\ref{thm:LB}.
\end{proof}

So the cancellability constant is $\max_{C'}\Gamma_{\textsf{LB}}(C')$ up to $\sqrt{2d/\pi}$, and a near-optimal cancellation is a shortest vector, in a weighted $\ell_\infty$ norm, of the ideal lattice $\mathfrak{g}_{C'}^{-1}$ of dimension $d$. The theorem is existential: it does not give the polynomial-time cancellations that Theorem~\ref{thm:QROM} needs.
\endgroup

\section{Monomial Nodes}\label{sec:Monomial}

\begingroup\emergencystretch=2em
\topic{The unscaled cancellation.} Without rescaling, $\mu_i = p_{C'}(x_i)$, and its loss is essentially $2^{t-1}$.

\begin{proposition}[Loss of the unscaled cancellation]\label{prop:nu1}
Let $x_i = X^{a_i}$ be monomial nodes.
\begin{enumerate}
    \item If $N \ge 2t - 1$, there are $C'$ and $i \notin C'$ with $\opn{p_{C'}(x_i)} \ge 2^{(t-1)/2}$.
    \item If the exponents contain $a, a+1, \ldots, a+t-2$ and $a + \lfloor (t-2)/2\rfloor + d$, then for $C' = \{a, \ldots, a+t-2\}$ some $i$ has $\opn{p_{C'}(x_i)} \ge (2\cos\frac{\pi t}{4d})^{t-1} \ge 2^{t-1}(1 - \frac{\pi^2t^3}{32d^2})$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~Fix a node $i_0$. For $j \ne i_0$ with $\delta = a_{i_0} - a_j$ and $2^v \,\|\, \delta$, as $k$ runs over the odd residues, $k\delta$ runs uniformly over the odd multiples of $2^v$ modulo $2d$, which are equally spaced, so at least half of them lie in $[d/2, 3d/2]$, where $|1 - \zeta^{k\delta}| \ge \sqrt{2}$. Averaging over $k$, some embedding has at least $(N-1)/2 \ge t - 1$ such $j$; take them as $C'$, so $|\sigma_k(p_{C'}(x_{i_0}))| \ge 2^{(t-1)/2}$. (2)~In the embedding $k = 1$, with $h = \lfloor (t-2)/2\rfloor$ and $c = a + h + d$, $|\zeta^c - \zeta^{a+j}| = |1 + \zeta^{h-j}| = 2|\cos\frac{\pi(h-j)}{2d}|$, and $|h - j| \le t/2$ for $0 \le j \le t - 2$.
\end{proof}

The full set of $2d$ monomial nodes satisfies (2). Over $300$ random node and position sets with $d = 64$ and $N \in \{16, 32, 64, 128\}$, the largest $\opn{p_{C'}(x_i)}$ was within $1\%$ of $2^{t-1}$ for $t \le 4$, and about $0.74 \cdot 2^{t-1}$ for $t = 8$. Choosing the nodes does not help much: for $d = 64$, a local search over node sets of size $2t - 1$ that minimizes the worst case over $C'$ still left $3.6$ for $t = 3$, $28.2$ for $t = 6$ and $100.8 \approx 0.79 \cdot 2^{7}$ for $t = 8$, and for node sets of size $4t$ the worst case stayed within $4\%$ of $2^{t-1}$.

Conversely, in every embedding the $t - 1$ distances from a surviving node to the nodes of $C'$ are distinct chords of the regular $2d$-gon, so $\opn{p_{C'}(x_i)} \le \prod_{j=1}^{t-1}2\cos\frac{\pi\lfloor j/2\rfloor}{2d}$, which nearly matches Proposition~\ref{prop:nu1}(2); for $d = 32$ and $t = 16$, it is $2^{14.51}$ instead of $2^{15}$.

\topic{Rescaling by products of differences.} Theorem~\ref{thm:LB} allows any $\nu \in K^\times$, and units are only a small part of these. Differences of monomial nodes are not units of $\mathcal{R}$, but they are units modulo $q$. So, for every product $w$ of differences $x_j - x_l$ with $j \ne l \in B$, repetitions allowed, $\mu_i := w\,p_B(x_i)$ is again a $B$-cancellation, nonzero off $B$. Where the nodes of $B$ cluster in some embedding, $p_B$ is large there, but then the differences within $B$ are small there; one product $w$ must balance all embeddings and all surviving positions at once. For $D \mid d$, let $Z := X^{d/D}$, a primitive $2D$-th root of unity, and call $x_i = Z^{a_i}$ with distinct $a_i \in \mathbb{Z}_{2D}$ {\em nodes of level $D$}; they are monomial nodes, $N \le 2D$, and $D = d$ gives all monomial nodes. Proposition~\ref{prop:nu1} and the chord bound above hold for nodes of level $D$ with $d$ replaced by $D$. Let $\ell := \lceil\log_2(2D)\rceil$.

\begin{theorem}[Subexponential cancellation]\label{thm:subexp}
Let $x_1, \ldots, x_N$ be nodes of level $D$ and $B \subseteq \llbracket N \rrbracket$ with $|B| = b \ge 2$. There is a $B$-cancellation $\mu_i = w\,p_B(x_i)$, with $w$ a product of differences of nodes in $B$ and $\mu_i \ne 0$ for $i \notin B$, computable deterministically in time polynomial in $d$, $N$ and $\log q$, with
$$\log\opn{\vec{\mu}} \ \le\ \min\Big\{b\log 2,\ O\big((b^2\ell\log(2 + b/\ell))^{1/3}\big),\ O\big(\sqrt{b}\log b + \sqrt{D\log D}\big)\Big\},$$
with absolute constants. In particular, for $2D = 2^{\lceil\log_2 N\rceil}$, $\Lambda$ is $2^{o(t)}$-cancellable if $\log N = o(t)$, $\exp(O(t^{2/3}(\log t)^{2/3}))$-cancellable if $N = t^{O(1)}$, and $\exp(O(\sqrt{t}\log t))$-cancellable if $N = O(t\log t)$.
\end{theorem}

Taking $D = d$ keeps all monomial nodes, e.g.\ consecutive exponents, and then the second bound is $2^{o(t)}$ if $\log d = o(t)$. The subgroup is public, and the rescaling is used only by the reduction: it changes no key, signature, signing or verification step. The proof is in Appendix~\ref{app:subexp}. It chooses $w$ at random, as a product of independent random differences or with rounded multiplicities of each exponent gap, and bounds a fractional moment of the operator norm, summed over the embeddings, by Fourier moments of the nodes of $B$ on the unit circle; conditional expectations with certified rational approximations of the chord lengths make the choice deterministic. Theorem~\ref{thm:subexp} is asymptotic; the following elementary version gives explicit constants and an exact, deterministic algorithm.

\begin{proposition}[An explicit rescaling]\label{prop:finite}
In the setting of Theorem~\ref{thm:subexp}, for an integer $h \ge 1$ let $r := b/(b + 2h)$, $A(u) := 2 + r + u/r$, $J(u) := \frac{2b}{b-1}(1 - u)$ and $F(u) := A(u)^bJ(u)^h$. For every rational $0 < v < r^2$, a product $w$ of $h$ differences of nodes in $B$ with
$$\opn{\vec{\mu}}^2 \ \le\ \frac{D}{2}\min\Big\{F(r^2),\ F(v) + \frac{F(r^2)}{bv}\Big\}$$
can be computed deterministically in time polynomial in $D$, $b$, $h$ and the bit length of $v$.
\end{proposition}

\begin{proof}
On $\mathbb{Z}[Z]$, the embeddings send $Z$ to $\omega^k$, $\omega := e^{i\pi/D}$, for odd $k \in \mathbb{Z}_{2D}$; let $\mathcal{K}$ hold one $k$ of each pair $\pm k$, so $|\mathcal{K}| = D/2$. Fix $k$, write $z_j := \omega^{ka_j}$ and $u_k := |b^{-1}\sum_{j \in B}z_j|^2$. For $|z| = 1$, by the AM--GM inequality,
$$\prod_{j \in B}|z - z_j|^2 \le \Big(\frac{1}{b}\sum_{j \in B}|z - z_j|^2\Big)^b \le (2 + 2\sqrt{u_k})^b \le A(u_k)^b,$$
using $2\sqrt{u} \le r + u/r$, and expanding the sum over pairs gives $\mathbb{E}_{j \ne l}|z_j - z_l|^2 = J(u_k)$ for a uniform ordered pair of distinct $j, l \in B$. Start with $w_0 = 1$ and, for $j < h$, let $w_{j+1} := w_j(x_{j'} - x_{l'})$ for the pair that minimizes $\Phi_{j+1}$, where $\Phi_j := \sum_{k \in \mathcal{K}}A(u_k)^b\,|\sigma_k(w_j)|^2\,J(u_k)^{h-j}$. A uniform pair keeps $\Phi$ in expectation, so $\opn{\vec{\mu}}^2 \le \max_k A(u_k)^b|\sigma_k(w_h)|^2 \le \Phi_h \le \Phi_0 = \sum_{k}F(u_k)$. Each $\Phi_j$ is half the trace of an element of $\mathbb{Q}(Z)$, a polynomial in $m\bar{m}$ for $m := b^{-1}\sum_{j \in B}x_j$ times $w_j\bar{w}_j$, so all comparisons are exact rational computations. The logarithmic derivative of $F$ is $(b + h)(r^2 - u)/(rA(u)(1 - u))$, so $F$ increases up to its maximum at $u = r^2$, and $\sum_k F(u_k) \le \frac{D}{2}F(r^2)$. Moreover, the average of $\omega^{kg}$ over odd $k$ is $1$, $-1$ or $0$ for $g \equiv 0$, $g \equiv D$ or otherwise, so the average of $u_k$ is $(b - 2P)/b^2 \le 1/b$, where $P$ counts antipodal pairs in $B$; at most a fraction $1/(bv)$ of the $k$ have $u_k > v$, and splitting the sum at $v$ gives the second bound.
\end{proof}

Taking $h$ close to $(\sqrt{2} - 1)b/2$ makes $r \approx 1/\sqrt{2}$, $A(r^2) = 2 + \sqrt{2}$ and $J(r^2)^h = O(1)$, so $\opn{\vec{\mu}} = O(\sqrt{D}\,(2 + \sqrt{2})^{b/2})$: the base drops from $2$ to $\sqrt{2 + \sqrt{2}} \approx 1.848$, at the price of the factor $\sqrt{D}$. For $N = 2D$ and $b = t - 1$, the second bound gives $\log_2\opn{\vec{\mu}} \le 29.42$, $58.04$, $114.45$ and $227.08$ for $(t, N) = (32, 128)$, $(64, 512)$, $(128, 1024)$ and $(256, 1024)$, against $31$, $63$, $127$ and $255$ unscaled; for $t \le 16$ it gives no improvement over $2^{t-1}$. We also tried a greedy rescaling on the clustered sets of Proposition~\ref{prop:nu1}(2), for $d = 64$ and $N = 128$, multiplying by up to $40$ differences and choosing at each step the one that minimizes the operator norm: it lowered the loss from $1981$ to $71$ for $t = 12$ (best rescaling: $43$, Table~\ref{tab:rescaling}) and from $30109$ to $116$ for $t = 16$.

\topic{The best rescaling.} By Theorem~\ref{thm:minkowski}, which is existential, the optimal loss of a cancellation-based reduction is $\max_{C'}\Gamma_{\textsf{LB}}(C')$ up to $\sqrt{2d/\pi}$. For monomial nodes, $\Gamma_{\textsf{LB}}$ is at most about $2^{(t-1)/2}$ on every position set.

\begin{proposition}[A ceiling for Theorem~\ref{thm:LB}]\label{prop:ceiling}
For monomial nodes and every $B$ with $|B| = b \ge 1$,
$$\Gamma_{\textsf{LB}}(B) \ \le\ 2^{b/2}\big(1 + b^{-1/2}\big)^{b/2} \ \le\ 2^{b/2}e^{\sqrt{b}/2}.$$
\end{proposition}

\begin{proof}
Fix an embedding $\sigma_k$, write $z_j := \sigma_k(x_j)$ and $m_k := b^{-1}\sum_{j \in B}z_j$. For $|z| = 1$, by the AM--GM inequality,
$$\prod_{j \in B}|z - z_j|^2 \le \Big(\frac{1}{b}\sum_{j \in B}|z - z_j|^2\Big)^b = \big(2 - 2\,\mathrm{Re}(\bar{z}m_k)\big)^b \le \big(2 + 2|m_k|\big)^b,$$
so $\log G_k(B) \le \frac{b}{2}\log 2 + \frac{b}{2}\log(1 + |m_k|)$. Average over the $d$ embeddings. As $\log(1 + x)$ and $\sqrt{x}$ are concave, the average of $\log(1 + |m_k|)$ is at most $\log(1 + \sqrt{u})$, where $u$ is the average of $|m_k|^2$, which is at most $1/b$ by the computation in the proof of Proposition~\ref{prop:finite}. Finally, $\textsf{N}(\mathfrak{g}_B) \ge 1$, so $\log\Gamma_{\textsf{LB}}(B)$ is at most the average of $\log G_k(B)$, and $\frac{b}{2}\log(1 + b^{-1/2}) \le \sqrt{b}/2$.
\end{proof}

For nodes of level $D$, Theorem~\ref{thm:minkowski} holds in $\mathbb{Q}(Z)$, of degree $D$ and with ring of integers $\mathbb{Z}[Z]$, with the same $\Gamma_{\textsf{LB}}$ and the factor $\sqrt{2D/\pi}$; a cancellation with $\nu \in \mathbb{Q}(Z)$ is one in $\mathcal{R}$.

\begin{corollary}[Optimal cancellations for monomial nodes]\label{cor:optimal monomial}
For nodes of level $D$, $\gamma_{t-1}(\Lambda) \le \sqrt{2D/\pi}\cdot 2^{(t-1)/2}e^{\sqrt{t-1}/2}$. In particular, for every $\epsilon > 0$, $\Lambda$ is $2^{(1-\epsilon)(t-1)}$-cancellable whenever $\log_2(2D/\pi) \le (1 - 2\epsilon)(t - 1) - 1.45\sqrt{t - 1}$, and no position set gives Theorem~\ref{thm:LB} a lower bound above $2^{(t-1)/2}e^{\sqrt{t-1}/2}$. As in Theorem~\ref{thm:minkowski}, this is an existence statement.
\end{corollary}

\begin{proof}
Combine Theorem~\ref{thm:minkowski} in $\mathbb{Q}(Z)$ with Proposition~\ref{prop:ceiling}, and note $\frac{1}{2}\log_2 e < 0.73$.
\end{proof}

With Theorem~\ref{thm:subexp}, this settles the existence of cancellations with loss $2^{(1-\epsilon)(t-1)}$ when the nodes lie in a subgroup of order $2D$ with $\log_2 D \le (1-2\epsilon)(t-1) - O(\sqrt{t})$, which includes part of the regime $\log N = \Omega(t)$; what remains open there is to find them in polynomial time, and the regime $D \ge 2^{t-1}$, where $\sqrt{2D/\pi}$ is too large. It also shows that a matching lower bound of order $2^{(1-o(1))(t-1)}$, if there is one, needs $D \ge 2^{(1-o(1))(t-1)}$ and a method other than Theorem~\ref{thm:LB}.

\topic{High thresholds.} For $t$ close to $N$, reweighting the columns gives small cancellations for every node set.

\begin{proposition}[Weighted Vandermonde matrices]\label{prop:weighted}
Let $x_1, \ldots, x_N$ be monomial nodes, $\delta_i := \prod_{j \ne i}(x_i - x_j)$, and let $\Lambda^{\textsf{w}}$ be the Vandermonde matrix with column $i$ multiplied by $\delta_i^{-1} \bmod q$. Then $\Lambda^{\textsf{w}}$ is a constraint matrix and $\gamma_{t-1}(\Lambda^{\textsf{w}}) \le (N - t)^{(N-t)/2}$; in particular, it is $1$-cancellable for $t \ge N - 1$ and $2$-cancellable for $t = N - 2$. If the nodes are all $2D$ nodes of level $D$, the same holds for the unweighted Vandermonde matrix.
\end{proposition}

\begin{proof}
The minors of $\Lambda^{\textsf{w}}$ are Vandermonde minors divided by units. For $|B| = t - 1$, let $S := \llbracket N \rrbracket \setminus B$ and $V_S := \prod_{j < l \in S}(x_l - x_j)$, and let $\vec{c}$ hold the coefficients of $V_Sp_B$. Then $(\vec{c}^{\top}\Lambda^{\textsf{w}})_i = 0$ for $i \in B$ and, for $i \in S$, as $\delta_i = p_B(x_i)\prod_{j \in S\setminus\{i\}}(x_i - x_j)$,
$$(\vec{c}^{\top}\Lambda^{\textsf{w}})_i \equiv \frac{V_S}{\prod_{j \in S \setminus\{i\}}(x_i - x_j)} = \pm V_{S\setminus\{i\}} \pmod q.$$
Take $\mu_i := \pm V_{S \setminus\{i\}} \in \mathcal{R}$. Each $\sigma_k(V_{S\setminus\{i\}})$ is a Vandermonde determinant of $N - t$ points on the unit circle, so Hadamard's inequality gives $|\sigma_k(\mu_i)| \le (N - t)^{(N-t)/2}$. For all $2D$ nodes of level $D$, $\delta_i$ is the derivative of $Y^{2D} - 1$ at $x_i$, i.e., $2Dx_i^{-1}$, so $\Lambda^{\textsf{w}} = \Lambda\,\mathrm{diag}(x_i/2D)$, and $(\vec{c}/2D)^{\top}\Lambda$ has entries $\mu_ix_i^{-1}$ off $B$, of the same operator norm.
\end{proof}

So for monomial nodes the loss is small at both ends, $2^{t-1}$ for small $t$ and $(N-t)^{(N-t)/2}$ for small $N - t$, and subexponential in $t$ in between when the ring is not too large compared with $t$.

\topic{Hash-dependent nodes.} Another option lets the random oracle also return a uniform injection of the $N$ positions into the $2D$ nodes of level $D$, used by signing and verification. With static corruptions and the unscaled cancellation, the proof of Theorem~\ref{thm:QROM} then needs a height bound $\Gamma_N$ only at the forgery's input. In each embedding, the $b = t - 1$ distances from a surviving node to the cancelled ones form a uniform $b$-subset of the $2D - 1$ chord lengths, so by Maclaurin's inequality the expected product of their $u$-th powers is at most $A_u^b$, with $A_u := \frac{1}{2D-1}\sum_{g=1}^{2D-1}|1 - \omega^g|^u$ and $\omega = e^{i\pi/D}$. By Markov's inequality and a union bound, the height exceeds $\Gamma_N$ with probability at most $p_N := \min\{1, D(N - b)A_u^b/\Gamma_N^u\}$, and by Lemma~\ref{lem:records} this adds $\Xi(\max_Np_N)$ to the bound of Theorem~\ref{thm:QROM}; the reduction only checks the norm of its output. The gain is small: for $D = N = 256$ and $p_N \le 2^{-260}$, optimizing $u$ gives $\log_2\Gamma_N \approx 18.8$, $64.1$, $124.3$ and $228.4$ for $t = 16$, $64$, $128$ and $256$, against $t - 1$ unscaled, whereas Theorem~\ref{thm:subexp} needs no change of the scheme.

\topic{Computations.} Appendix~\ref{app:units} computes near-optimal rescalings over the whole ideal $\mathfrak{g}_{C'}^{-1}$ for $d = 64$ and all $128$ monomial nodes, by lattice reduction (Table~\ref{tab:rescaling}). On every position set we tried, the best $\nu$ found is within $2.3$ bits of $\Gamma_{\textsf{LB}}(C')$; the clustered sets, which make the unscaled loss nearly $2^{t-1}$, drop to $2^{7.0}$ for $t = 32$; and the hardest sets we found lose $2^{8.9}$ for $t = 16$ and $2^{12.8}$ for $t = 32$, against $2^{15}$ and $2^{31}$ unscaled. For integer nodes, Corollary~\ref{cor:integer optimal} shows that rescaling cannot help, and for arbitrary matrices over $\mathbb{Z}_q$, Theorem~\ref{thm:scalar} gives a linear lower bound.

\endgroup

\section{Malicious Co-signers}\label{sec:Active}

\begingroup\emergencystretch=2em
In $t$-$\textsf{UF}$-$\textsf{AK}$ the adversary obtains signatures but never takes part in signing. Threshold ring signatures serve ad hoc groups, in which a user co-signs with whoever proposes a message, so a corrupted user may act as the leader, as in the model of Haque and Scafuro~\cite{HaSc20}. In Construction~\ref{cons:TRS}, a co-signer only checks that the leader's instances satisfy the constraint. We show that this is fatal, and give a one-round variant that is secure, with the same norm loss.

\begin{definition}[Unforgeability against malicious co-signers]\label{def:UF-MC}
The game $t$-$\textsf{UF}$-$\textsf{MC}$ is $t$-$\textsf{UF}$-$\textsf{AK}$ with the signing oracle replaced by a {\em co-signing oracle}: on $(j, \textsf{msg}, R, \rho)$ with $j \notin C$, user $j$ runs its part of $\textsf{Sign}$ as a co-signer for $(\textsf{msg}, R)$ on the leader's message $\rho$, and the oracle returns its answer, or $\bot$ if it rejects. Let $\mathcal{Q}(\textsf{msg}, R)$ be the set of users that answered some query on $(\textsf{msg}, R)$ with something other than $\bot$. $\mathcal{A}$ wins with $(\textsf{msg}^*, R^*, \sigma^*)$ if $\textsf{Verify}$ accepts and at most $t - 1$ positions of $R^*$ hold keys that are chosen by $\mathcal{A}$, corrupted, or of users in $\mathcal{Q}(\textsf{msg}^*, R^*)$. In the {\em registered-key} variant, users answer only for rings of keys $\textsf{pk}_j$, and $R^*$ must be such a ring.
\end{definition}

A co-signer's answer counts as its signature, so a winning forgery is one that the adversary could not complete from its own keys and the answers it obtained. In Construction~\ref{cons:TRS} and in the variant below, an honest leader computes its own vector like a co-signer, so the adversary can run an honest session by sending an honest leader's message to all $t$ signers, which puts them into $\mathcal{Q}(\textsf{msg}, R)$; hence $t$-$\textsf{UF}$-$\textsf{MC}$ implies $t$-$\textsf{UF}$-$\textsf{AK}$.

\begin{proposition}[A malicious leader forges]\label{prop:steering}
Let $t \ge 2$. Against Construction~\ref{cons:TRS}, an adversary that corrupts $t - 1$ users and makes one co-signing query, to an honest user $h$ on a message $\textsf{msg}$, wins $t$-$\textsf{UF}$-$\textsf{MC}$ with probability $1$, also in the registered-key variant: it forges on any message $\textsf{msg}^* \ne \textsf{msg}$ for any ring $R$ of at least $t + 1$ keys that holds $h$, the corrupted users and otherwise uncorrupted honest keys. Asking the same query twice gives two vectors whose difference lies in $\Lambda^\perp(\vec{A}_h)$, has norm at most $2\beta$, and is nonzero except with probability at most $2^{-md+2} + 3\epsilon$.
\end{proposition}

Our implementation confirms both claims for $(t, N) = (2, 4)$, $(3, 6)$ and $(4, 8)$ with the parameters of Table~\ref{tab:bench}: every forgery verifies, and every difference is a nonzero kernel vector of norm between $1.26\beta$ and $1.28\beta$. The pairing instantiation of the companion paper~\cite{TRScompanion} has the same protocol, and its co-signers return $u_i^{s_i}$ for the leader's $u_i$, a Diffie--Hellman oracle on chosen elements. The fix below applies there too. As those answers are unique, that paper proves it secure with a loss of about $e(Q_S + 1)$ by partitioning~\cite{Cor00}, the expected price for unique answers~\cite{Cor02,KK12}; the lattice answers are not unique and allow the tight reduction below.

\topic{A one-round fix.} The attack works because the co-signer's instance is the leader's choice. In the following variant, the leader chooses only the signer set and a seed, and every signer derives the rest by hashing. The salt is a hash of the seed, so that the signature still hides the signer set, and co-signers answer a repeated query identically, so that their answers can be simulated.

\begin{cons}[{$\textsf{TRS}^+[\Lambda]$}]\label{cons:TRSplus}
Let the parameters and $\Lambda$ be as in Construction~\ref{cons:TRS}, let $\ell := \lceil 2\log_2\binom{N_{\max}}{t} + 9\lambda\rceil$, and let $H_0$, $H_1$ and $H_2$ be random oracles: $H_0$ with values in $\{0,1\}^\ell$, $H_1$ with values distributed as $D^\beta$, the law of the vector of $\Sim$, i.e., $D_{\mathbb{Z}^{md}, s}$ conditioned on norm at most $\beta$, and $H_2$ with values in random tapes for $\TProve$.
\begin{itemize}
    \item $\textsf{KeyGen}$: as in Construction~\ref{cons:TRS}, and $\textsf{sk}$ also holds a key $\textsf{ck} \leftarrow \{0,1\}^{4\lambda}$.
    \item $\textsf{Sign}(\textsf{msg}, R, \{\textsf{sk}_i\}_{i \in S})$ for $R = (\vec{A}_1, \ldots, \vec{A}_N)$: the signers fix $T \subseteq S$ with $|T| = t$, and a leader in $T$ samples $\textsf{seed} \leftarrow \{0,1\}^{4\lambda}$ and sends $(T, \textsf{seed})$ to the signers. Every signer computes $\textsf{salt} := H_0(T, \textsf{seed})$, $\vec{z} := H(\textsf{msg}, R, \textsf{salt})$, $\vec{x}_j := H_1(\textsf{msg}, R, T, \textsf{seed}, j)$ and $u_j := \vec{A}_j\vec{x}_j$ for $j \notin T$, and the forced instances $u_T := \Lambda_T^{-1}(\vec{z} - \Lambda_{\overline{T}}u_{\overline{T}})$. Signer $i$ checks that the keys of $R$ are distinct, that $|T| = t$ and that its own key is at a position $i \in T$, and returns $\vec{x}_i \leftarrow \TProve(\vec{T}_i, u_i)$, run on the tape $H_2(\textsf{ck}_i, \textsf{msg}, R, T, \textsf{seed})$. The leader checks that $\vec{A}_i\vec{x}_i = u_i$ and $\|\vec{x}_i\| \le \beta$ for $i \in T$, and outputs $\sigma = (\textsf{salt}, \vec{x}_1, \ldots, \vec{x}_N)$.
    \item $\textsf{Verify}$: as in Construction~\ref{cons:TRS}.
\end{itemize}
In the registered-key variant, signers also check that all keys of $R$ are registered.
\end{cons}

Signatures are those of Construction~\ref{cons:TRS} with an $\ell$-bit salt, and verification is unchanged. For the rows of Table~\ref{tab:params}, with $N_{\max} = N$ and $\lambda = 128$, the salt has $1160$ to $1345$ bits, against at least $15.3$~KiB per ring member. The leader's message shrinks from $N$ instances to $(T, \textsf{seed})$: for the parameters of our implementation and $(t, N) = (8, 64)$, from $384$~KiB, at $32$ bits per coefficient, to $70$ bytes. In exchange, each co-signer recomputes the $N - t$ simulated positions, about the work of a verification: in one run of our implementation, a co-signer of $\textsf{TRS}^+$ took $2.13$~s against $1.92$~s for verification at $(8, 64)$, and $0.75$~s against $0.48$~s at $(2, 16)$, where a co-signer of Construction~\ref{cons:TRS} took $0.12$ and $0.10$~s. All test signatures verified, repeated queries got identical answers, and malformed queries were rejected. As in Construction~\ref{cons:TRS}, co-signers learn $T$.

\begin{theorem}[Completeness and anonymity of $\textsf{TRS}^+$]\label{thm:plus anonymity}
$\textsf{TRS}^+[\Lambda]$ is complete with probability $1$. In the $t$-anonymity game, with signatures produced by an honest leader with a fresh seed and quorums whose keys are good, an adversary that is given all secret keys and makes $Q$ queries to $H_0$, $H_1$ and $H_2$ in total has advantage at most $\min(t, N - t)\epsilon + Q2^{-4\lambda}$ with classical queries, and $\min(t, N - t)\epsilon + 4(Q + 1)2^{-2\lambda}$ with quantum queries.
\end{theorem}

\topic{Security.} The reduction of Theorem~\ref{thm:QROM} answers every hash query from a record with known preimages. A co-signer's answer must now come from such a record although the leader chose the seed, and the simulated positions that the signers derive must agree with the record. We therefore answer $H_1$ from the records: at $(\textsf{msg}, R, T, \textsf{seed}, j)$ with $j \notin T$, it returns position $j$ of the record at $(\textsf{msg}, R, H_0(T, \textsf{seed}))$. This is a perfect simulation while $H_0$ is injective on the pairs $(T, \textsf{seed})$, which the length of the salt makes overwhelmingly likely. The signer set of a record then matters only at positions with keys chosen by the adversary, which must receive uniform instances; a classical reduction finds the signer set of a salt in its list of $H_0$-queries, a quantum one cannot, and the quantum part of the theorem therefore assumes registered keys.

\begin{theorem}[Security against malicious co-signers]\label{thm:active}
Let $\Lambda^{(N)}$, $\gamma_N$ and $\beta'$ be as in Theorem~\ref{thm:QROM}, let $\mathcal{D}_0$ be the set of pairs $(T, \textsf{seed})$ with $T$ a $t$-subset of $\llbracket N_{\max} \rrbracket$, of size $|\mathcal{D}_0| = \binom{N_{\max}}{t}2^{4\lambda}$, so that $|\mathcal{D}_0|^22^{-\ell} \le 2^{-\lambda}$, and let $\mathcal{A}$ be an adversary in $t$-$\textsf{UF}$-$\textsf{MC}$ against $\textsf{TRS}^+[\Lambda]$ that makes $Q_0$, $Q_1$, $Q_2$ and $Q_H$ queries to $H_0$, $H_1$, $H_2$ and $H$, and $Q_S$ co-signing queries. There is an adversary $\mathcal{B}$ against $\textsf{MSIS}_{n, Q_Km, q, \beta'}$ with about the same running time such that:
\begin{enumerate}
    \item with classical queries, and with $Q_{\textsf{rec}} := Q_1 + Q_H + Q_S + 1$ and $Q_{\textsf{tot}} := Q_0 + Q_{\textsf{rec}}$,
    \begin{align*}\textsf{Adv}(\mathcal{A}) \le\ & \textsf{Adv}^{\textsf{MSIS}}(\mathcal{B}) + \epsilon_{\textsf{key}}(Q_K) + \delta_{\textsf{setup}} + Q_KQ_22^{-4\lambda} \\ & + Q_{\textsf{tot}}^22^{-\ell} + Q_{\textsf{rec}}(e_t + \eta_{\textsf{rec}}) + 2^{-md+2};\end{align*}
    \item with quantum queries, in the registered-key variant, with $\Xi$ as in Lemma~\ref{lem:records} for $Q_H + Q_1$ quantum and $Q_S$ classical queries,
    \begin{align*}\textsf{Adv}(\mathcal{A}) \le\ & \textsf{Adv}^{\textsf{MSIS}}(\mathcal{B}) + \epsilon_{\textsf{key}}(Q_K) + \delta_{\textsf{setup}} + 4(Q_2 + 1)\sqrt{Q_K}\,2^{-2\lambda} \\ & + |\mathcal{D}_0|^22^{-\ell} + \Xi(e_t) + \Xi(\eta_{\textsf{rec}}) + 2^{-md+2}.\end{align*}
\end{enumerate}
Neither reduction guesses a query or a position.
\end{theorem}

The proof is in Appendix~\ref{app:Proofs}.

\begin{remark}[Scope of Theorem~\ref{thm:active}]\label{remark: active scope}
(i)~The norm bound $\beta'$ is that of Theorem~\ref{thm:QROM}, so Corollary~\ref{cor:QROM monomial}, the parameters of Table~\ref{tab:params} and the rescaled cancellations of Sect.~\ref{sec:Monomial} apply to $\textsf{TRS}^+$ unchanged. (ii)~Part~2 needs registered keys only because a record must give uniform instances to the adversary's keys in its signer set: with outputs of $\Sim$ there, a leader that puts the key $\vec{A} = \vec{0}$ into $T$ would see the instance $\vec{0}$ forced at that position. To give each position its law, a quantum reduction would have to find the signer set behind a salt, that is, invert $H_0$ inside a superposition query. (iii)~Corruptions are static; a corruption would reveal $\textsf{ck}_i$, from which the adversary could recompute earlier answers. Theorem~\ref{thm:seeded keys} below removes restriction (ii) under a condition on the keys, and co-signers that store their answers instead of using $\textsf{ck}_i$ allow adaptive corruptions (Sect.~\ref{sec:Adaptive}). (iv)~With $\epsilon = 2^{-\Omega(md)}$ and our choice of $\ell$, all terms besides $\textsf{Adv}^{\textsf{MSIS}}$ and $\epsilon_{\textsf{key}}$ are negligible, and the reductions are tight in the sense of Remark~\ref{remark: QROM scope}(v).
\end{remark}

\topic{Adversarial keys in the QROM: seeded regular keys.} The records of part~2 need the signer set only because an adversarial key in it may map $D^\beta$ far from uniform. If every key, also an adversarial one, maps $D^\beta$ close to uniform, records with outputs of $\Sim$ at all positions are close to the real ones at adversarial positions too, and the signer set is not needed. The adversary chooses its keys, but it cannot choose a block that is derived from a seed by a random oracle. Let a public key be $(\textsf{sd}, \vec{B})$, standing for $\vec{A} = [\hat{\vec{A}} \,|\, \vec{B}]$ with $\hat{\vec{A}} := H_K(\textsf{sd}) \in \mathcal{R}_q^{n \times \bar{m}}$ for a random oracle $H_K$, as in our implementation; honest keys sample $\textsf{sd}$ uniformly and set $\vec{B} := \vec{G} - \hat{\vec{A}}\vec{T}$. Call $\hat{\vec{A}}$ {\em regular} if $\hat{\vec{A}}\vec{x}_1$ is within statistical distance $\epsilon_{\textsf{reg}}$ of uniform for $\vec{x}_1 \leftarrow D_{\mathbb{Z}^{\bar{m}d}, s}$, and let $p_{\textsf{reg}}$ be the probability that a uniform $\hat{\vec{A}}$ is not regular.

\begin{theorem}[Malicious co-signers and adversarial keys in the QROM]\label{thm:seeded keys}
With seeded keys, part~2 of Theorem~\ref{thm:active} holds without the registered-key restriction, for adversaries that also make $Q_K'$ quantum queries to $H_K$, if $\epsilon$ is replaced by $\epsilon' := \max(\epsilon, \epsilon_{\textsf{reg}} + 2^{-\Omega(md)})$ in $e_t$ and the term $2\,\Xi_K(p_{\textsf{reg}})$ is added, where $\Xi_K$ is $\Xi$ of Lemma~\ref{lem:records} for $Q_K' + N_{\max}Q_H$ quantum and $Q_K + N_{\max}(Q_S + 1)$ classical queries.
\end{theorem}

The proof is in Appendix~\ref{app:Proofs}.

The proof switches $H_K$ to regular blocks and later back to uniform ones, at a cost of $\Xi_K(p_{\textsf{reg}})$ each time, as the reduction cannot sample regular blocks itself: regularity is not efficiently testable.

So part~2 of Theorem~\ref{thm:active} is a QROM statement for the {\em registered-key} variant of Definition~\ref{def:UF-MC}, in which users answer only for rings of the game's keys $\textsf{pk}_j$ and the forgery must be for such a ring; Theorem~\ref{thm:seeded keys} removes that restriction for {\em seeded} keys, at the price of the two switches of $H_K$, the regularity hypothesis on the seeded block, and $\epsilon'$ in place of $\epsilon$. In the QROM, neither theorem covers adversarial keys that are not seeded.

\topic{Regular computational keys.} Theorem~\ref{thm:seeded keys} needs the seeded block alone to be regular at width $s$. This needs $s$ to exceed $\det(\Lambda^\perp(\hat{\vec{A}}))^{1/(\bar{m}d)} = q^{n/\bar{m}}$, which is $\sqrt{q}$ for $\bar{m} = 2n$, by some margin; it is the trapdoor block that makes honest computational keys regular for every $s$, and an adversary need not include one. By Theorem~\ref{thm:regularity} below, the block of width $2n$ is already regular for most of our parameters, and a slightly wider one suffices for the others.

\begin{corollary}[Regular computational keys]\label{cor:regular keys}
Let computational keys be seeded with $\bar{m} \ge 2n$, and let a uniform $\hat{\vec{A}} \in \mathcal{R}_q^{n \times \bar{m}}$ fail to be regular at width $s$ with probability at most $p_{\textsf{reg}}$. Then Theorem~\ref{thm:seeded keys} applies to $\textsf{TRS}^+$ with these keys. Lemma~\ref{lem:key switch} holds for these keys with the same proof, as the reduction samples the first $\bar{m} - 2n$ columns of $\hat{\vec{A}}$ and their rows of $\vec{T}$ itself, and if $q \ge 2(4\tau + 1)^{\bar{m}/n}$, Lemma~\ref{lem:unique trapdoor} below holds for them with the same proof.
\end{corollary}

\begin{proof}
Only the claims on the keys need proof. Write $\hat{\vec{A}} = [\vec{A}_0 \,|\, \vec{A}_1]$ with $\vec{A}_1 \in \mathcal{R}_q^{n \times n}$, invertible except with negligible probability, and $\vec{T} = \binom{\vec{S}}{\vec{E}}$ with $\vec{E} \in \mathcal{R}^{n \times nk}$; then $\vec{A}_1^{-1}\hat{\vec{A}}\vec{T} = \vec{A}'\vec{S} + \vec{E}$ with $\vec{A}' := \vec{A}_1^{-1}\vec{A}_0 \in \mathcal{R}_q^{n \times (\bar{m} - n)}$ uniform. An $\textsf{MLWE}$ sample $(\vec{A}'', \vec{A}''\vec{s} + \vec{e})$ with $\vec{A}'' \in \mathcal{R}_q^{n \times n}$ becomes one of this form by appending $\bar{m} - 2n$ uniform columns to $\vec{A}''$ and adding their product with a short secret of one's own, which maps uniform samples to uniform ones; so each column of $\vec{A}'\vec{S} + \vec{E}$ is pseudorandom under $\textsf{MLWE}$ with secret rank $n$. In the proof of Lemma~\ref{lem:unique trapdoor} below, the counting bound $((4\tau+1)^{\bar{m}}/q^n)^d$ is at most $2^{-nd}$ if $q \ge 2(4\tau+1)^{\bar{m}/n}$, and nothing else depends on $\bar{m}$.
\end{proof}

\topic{When is a seeded block regular?} By the smoothing bound of~\cite{Pei08}, also used in~\cite[Lemma~5.3]{GPV08}, a surjective $\hat{\vec{A}}$ is regular at width $s$ with $\epsilon_{\textsf{reg}} = 2\epsilon$ if the lattice $\Lambda_q(\hat{\vec{A}}^*) := \hat{\vec{A}}^*\mathcal{R}_q^n + q\mathbb{Z}^{\bar{m}d}$, which is $q$ times the dual of $\Lambda^\perp(\hat{\vec{A}})$, has no nonzero vector of $\infty$-norm below $B := q\,\eta_\epsilon(\mathbb{Z}^{\bar{m}d})/s$. For $\vec{r} \in \mathcal{R}_q^n$ whose entries generate the unit ideal, the $\bar{m}$ entries of $\hat{\vec{A}}^*\vec{r}$ are independent and uniform, so these $\vec{r}$ contribute at most $q^{nd}(2B/q)^{\bar{m}d}$ expected short vectors; the difficulty lies with the other $\vec{r}$, as $\mathcal{R}_q$ has zero divisors. Under the heuristic that they contribute no more, a uniform $\hat{\vec{A}}$ fails to be regular with probability $p_{\textsf{reg}} \le 2^{-\lambda_{\textsf{reg}}} + p_{\textsf{surj}}$ whenever
$$s \ge 2^{1 + \lambda_{\textsf{reg}}/(\bar{m}d)}\,\eta_\epsilon(\mathbb{Z}^{\bar{m}d})\,q^{n/\bar{m}},$$
where $p_{\textsf{surj}}$ bounds the probability that $\hat{\vec{A}}$ is not surjective. We require $p_{\textsf{reg}} \le 2^{-279}$, which keeps $2\,\Xi_K(p_{\textsf{reg}})$ below $2^{-129}$ for $N_{\max} \le 256$ and $2^{64}$ queries of each kind, and take $\lambda_{\textsf{reg}} = 280$.

Gadget trapdoors force a composite modulus $q = b^k$, which is exactly the case that the general regularity theorem of Lyubashevsky, Peikert and Regev~\cite[Thm.~7.4]{LPR13} covers only at a larger width and that the recent leftover hash lemmas over cyclotomic rings~\cite{JLWG25,BL26} leave open: both state their concrete results for prime moduli, and both bound an average over $\hat{\vec{A}}$, whereas Theorem~\ref{thm:seeded keys} needs the probability that a {\em single} seeded block fails. The companion paper~\cite{TRSreg} proves what is needed.

\begin{theorem}[Regularity for moduli without prime factors $\pm 1$ modulo $16$~{\cite[Thm.~2]{TRSreg}}]\label{thm:regularity}
Let $d \ge 8$, let $q$ be odd with no prime factor $\pm 1$ modulo $16$, let $c := 1$ if every prime factor of $q$ is $3$ or $5$ modulo $8$ and $c := \sqrt{1 + \sqrt{2}}$ otherwise, and let $\ell_J := \textsf{N}(J)^{1/d}$. Let $\hat{\vec{A}}$ be uniform in $\mathcal{R}_q^{n \times \bar{m}}$, or $\hat{\vec{A}} = [\vec{I}_n \,|\, \bar{\vec{A}}]$ with $\bar{\vec{A}}$ uniform. Then $\mathbb{E}[\rho_{q/s}(\Lambda_q(\hat{\vec{A}}^*) \setminus \{\vec{0}\})] \le E_q(s)$, where
$$E_q(s) := \sum_{J:\ q\mathcal{R} \subsetneq J \subseteq \mathcal{R}}\Big(\frac{q}{\ell_J}\Big)^{nd}\Big(\frac{\ell_J\,\rho_{cq/(s\ell_J)}(\mathbb{Z})}{q}\Big)^{\bar{m}d} + \rho_{1/s}(\mathbb{Z})^{\bar{m}d} - 1,$$
and $\hat{\vec{A}}$ fails to be regular at width $s$ with $\epsilon_{\textsf{reg}} = 2\epsilon$ with probability at most $p_{\textsf{surj}} + E_q(s)/\epsilon$, with $p_{\textsf{surj}} \le \sum_{p \mid q}2g_p\,p^{-(\bar{m}-n+1)d/g_p}$ over the $g_p \in \{2,4\}$ primes above each $p \mid q$, and $p_{\textsf{surj}} = 0$ for $[\vec{I}_n \,|\, \bar{\vec{A}}]$.
\end{theorem}

The term $J = \mathcal{R}$ of $E_q(s)$ is at most $(q^{n/\bar{m}}(c/s + 1/q))^{\bar{m}d}$, the bound that a lattice with no algebraic structure would give, so these moduli cost nothing in the width, and the condition becomes $s \approx c\,q^{n/\bar{m}}(2^{\lambda_{\textsf{reg}}}/\epsilon)^{1/(\bar{m}d)}$: a factor $13$ below the heuristic condition above for two-prime moduli and $8.4$ below it for the others, and $18$ to $42$ below~\cite[Thm.~7.4]{LPR13} once its width is converted from the canonical to the coefficient embedding~\cite{TRSreg}. The same lemmas give $\lambda_1(J) \ge \ell_J$ for every ideal above such a $q$, hence that every nonzero $y \in \mathcal{R}$ with $\|y\| < \sqrt{p}$ for all $p \mid q$ is a unit of $\mathcal{R}_q$, which Lemma~\ref{lem:unique trapdoor} below uses. These moduli also make surjectivity free: the maximal ideals have norm $p^{d/2}$ or $p^{d/4}$, against $p$ for a modulus that splits completely, where $\bar{m} = 2n+1$ and $b = 127$, $d = 256$ would give only $p_{\textsf{surj}} \approx 2^{-189}$.

\topic{Cost.} With Theorem~\ref{thm:regularity}, regularity costs nothing for $t \le 8$ and $N \le 64$: the computational keys of the QROM rows of Table~\ref{tab:params}, with $\bar{m} = 2n$, are already regular, with $E_q(s)/\epsilon$ between $2^{-2902}$ and $2^{-690}$ for $\epsilon = 2^{-206}$. At $(t, N) = (8, 256)$ and $(16, 256)$, the best regular keys cost $1.4\%$ and $4.6\%$ more signature size (rows QROM$^+$), and at $(50, 100)$ the seeded block would need $\bar{m} = 64$ instead of $30$, at $20.1\%$ more. For statistical keys the heuristic condition holds with a margin of at least $72409$ in $s$, so regularity never binds there. So $\textsf{TRS}^+$ with regular computational keys over moduli without prime factors $\pm 1$ modulo $16$ is tightly secure against malicious co-signers and adversarially chosen keys in the QROM under $\textsf{MSIS}$ and $\textsf{MLWE}$, at $15.3$ to $39.9$~KiB per ring member for $t \le 16$, at most $4.6\%$ more than $\textsf{TRS}$ without this protection.

\topic{Unique trapdoors.} A gadget key fixes its trapdoor: although $\hat{\vec{A}}$ is wide, two short solutions of $\hat{\vec{A}}\vec{T} = \vec{G} - \vec{A}_2$ differ by a short kernel vector, and random $\hat{\vec{A}}$ has none. This matters for adaptive corruptions, where unique and efficiently checkable secret keys rule out tight simple reductions (Sect.~\ref{sec:Adaptive} and~\cite{BJLS16}). Let $\textsf{SKCheck}(\vec{A}, \vec{T})$ accept iff $\vec{A}\binom{\vec{T}}{\vec{I}} = \vec{G}$, $\|\vec{T}\|_\infty \le \tau$ and $s_1(\vec{T}) \le s_1^{\max}$, the bound used by key generation.

\begin{lemma}[Unique trapdoors~{\cite[Lemma~4]{TRSreg}}]\label{lem:unique trapdoor}
Two accepted trapdoors for the same key differ by a nonzero $\vec{V}$ with $\hat{\vec{A}}\vec{V} = \vec{0}$ and $\|\vec{V}\|_\infty \le 2\tau$. Hence a key has at most one accepted trapdoor unless $\Lambda^\perp(\hat{\vec{A}})$ has a nonzero vector of $\infty$-norm at most $2\tau$. If every nonzero $y \in \mathcal{R}$ with $\|y\| \le 2\tau\sqrt{d}$ is invertible in $\mathcal{R}_q$, then for uniform $\hat{\vec{A}} \in \mathcal{R}_q^{n \times \bar{m}}$ this happens with probability at most $\big((4\tau+1)^{\bar{m}}/q^n\big)^d$, which for computational keys $(\bar{m} = 2n)$ and $q \ge 2(4\tau+1)^2$ is at most $2^{-nd}$. The hypothesis holds whenever every prime factor of $b$ is $3$ or $5$ modulo $8$ and exceeds $4\tau^2d$, which includes the primes $b \equiv 5 \pmod 8$ of~\cite[Cor.~1.2]{LS18}.
\end{lemma}
\endgroup

\section{Adaptive Corruptions}\label{sec:Adaptive}

\begingroup\emergencystretch=2em
In the game $t$-$\textsf{UF}$-$\textsf{AK}$-$\textsf{Corr}$, the adversary may corrupt honest users at any time, and $C$ is the final set of corrupted users. In the {\em fixed-ring} variant, the ring consists of $N$ honest keys~\cite{HaSc20}, and corrupting $t$ or more users makes winning impossible.

\topic{Guessing.} The reduction of Theorem~\ref{thm:QROM} embeds the $\textsf{MSIS}$ instance in every uncorrupted key, so it cannot answer corruptions of those keys. With a fixed ring, guessing the corrupted set is affordable for small $t$.

\begin{proposition}[Guessing with a fixed ring]\label{prop:guessing}
In the fixed-ring variant of $t$-$\textsf{UF}$-$\textsf{AK}$-$\textsf{Corr}$ with $N$ honest keys and a $\gamma$-cancellable $\Lambda$, for every quantum adversary $\mathcal{A}$ there is $\mathcal{B}$ against $\textsf{MSIS}_{n, Nm, q, 2\gamma\beta\sqrt{N}}$ with about the same running time such that $\textsf{Adv}(\mathcal{A}) \le K_{t,N}\,(\textsf{Adv}^{\textsf{MSIS}}(\mathcal{B}) + \delta)$, where $K_{t,N} := \sum_{k=0}^{t-1}\binom{N}{k}$ and $\delta$ is the sum of the other terms of Theorem~\ref{thm:QROM} with $Q_K = N$.
\end{proposition}

\begin{proof}
$\mathcal{B}$ samples $\widetilde{C}$ uniformly among the $K_{t,N}$ subsets of $\llbracket N \rrbracket$ of size at most $t - 1$, generates key pairs for $\widetilde{C}$, embeds the blocks of the $\textsf{MSIS}$ instance in the other keys, and runs $\textsf{G}_4$ of Appendix~\ref{app:qrom} on the ring; it answers corruptions in $\widetilde{C}$ and aborts on any other. As honest keys are close to uniform, $\mathcal{A}$'s view is independent of $\widetilde{C}$ up to $\epsilon_{\textsf{key}}(N)$ until an abort, and a winning $\mathcal{A}$ ends with $|C| \le t - 1$, so $C = \widetilde{C}$ with probability $1/K_{t,N}$. Then the extraction of Appendix~\ref{app:qrom} with $C' \supseteq \widetilde{C}$ applies.
\end{proof}

\topic{Arbitrary rings: a hidden subset.} In the multi-key game, $\mathcal{A}$ may also corrupt users outside the forged ring, and the forged ring is chosen at the end. The reduction of Theorem~\ref{thm:QROM} needs secret keys only to answer corruptions, as $\textsf{G}_3$ and $\textsf{G}_4$ use none, and it needs the instance only at the $N^* - t + 1$ positions outside $C'$. So it suffices to hide the instance in a random subset of users that is likely to contain those positions and no corrupted user.

\begin{theorem}[Adaptive corruptions with a hidden subset]\label{thm:hidden subset}
Consider $t$-$\textsf{UF}$-$\textsf{AK}$-$\textsf{Corr}$ with $Q_K$ honest users and arbitrary rings, under the conditions of Theorem~\ref{thm:QROM}, and let $c^*$ bound the number of corrupted users in a winning run. Let $s_- \le s_+$ be the smallest and largest value of $N - t + 1$ over the allowed ring sizes. Let $J \subseteq \llbracket Q_K \rrbracket$ be sampled efficiently and independently of everything else, with
$\Pr_J[S \subseteq J,\ J \cap C = \emptyset] \ge p^*$ for all disjoint $S, C \subseteq \llbracket Q_K \rrbracket$ with $s_- \le |S| \le s_+$ and $|C| \le c^*$. Then there is $\mathcal{B}$ against $\textsf{MSIS}_{n, Q_K m, q, \beta'}$ with about the same running time and
$$\textsf{Adv}(\mathcal{A}) \le \frac{\textsf{Adv}^{\textsf{MSIS}}(\mathcal{B}) + \epsilon_{\textsf{key}}(Q_K)}{p^*} + \delta,$$
where $\delta$ is the sum of the terms of Theorem~\ref{thm:QROM} other than $\textsf{Adv}^{\textsf{MSIS}}$ and $\epsilon_{\textsf{key}}$.
\end{theorem}

\begin{proof}
The game hops $\textsf{G}_0$ to $\textsf{G}_4$ of Theorem~\ref{thm:QROM} hold with adaptive corruptions answered with the real secret keys: the quorum switch is pointwise in the hash value and uses all secret keys, $T_0(R)$ does not depend on corruptions, corruptions do not touch the table and reveal no sampler coins, and the entropy argument conditions on all keys before the interaction. In $\textsf{G}_4$ with real keys, let $W$ be the event of Appendix~\ref{app:qrom}, so $\Pr[\textrm{win}] \le \delta + \Pr[W]$. On $W$, let $S$ be the set of users at the positions of $R^*$ outside the canonical $C'$, and $C$ the final set of corrupted users; neither depends on $J$, and $S \cap C = \emptyset$. Hence $\Pr[W \wedge S \subseteq J \wedge J \cap C = \emptyset] \ge p^*\Pr[W]$. $\mathcal{B}$ samples $J$ first, uses the blocks $\vec{M}_j$ of its instance as the keys of $j \in J$, generates the other key pairs, runs $\textsf{G}_4$, and aborts if $\mathcal{A}$ corrupts a user in $J$; with real keys, this does not change the probability of the joint event. Switching the keys in $J$ to the instance costs at most $\epsilon_{\textsf{key}}(Q_K)$, as $J$ is chosen before the keys, which the definition of $\epsilon_{\textsf{key}}$ allows, the joint event can be tested from public keys, the other secret keys and the table, and on the joint event the extracted $\vec{w}$ is supported on blocks in $J$.
\end{proof}

Two choices of $J$ are useful. Including each user independently with probability $\theta := s_+/(s_+ + c^*)$ gives $p^* \ge \theta^{s_+}(1 - \theta)^{c^*}$, whose inverse is at most $2^{s_+ + c^*}$ and at most $(e(s_+ + c^*)/a)^a$ for $a := \min(s_+, c^*)$; the loss is polynomial if $N - t$ or $c^*$ is bounded, or if $s_+ + c^* = O(\log\lambda)$. For a fixed ring size $N$, a uniform subset of size $N - t + 1$ gives $p^* = 1/\binom{Q_K}{N - t + 1}$, even with unrestricted corruptions outside the ring; on a fixed ring of $N$ users, this is $1/\binom{N}{t-1}$, which improves on $K_{t,N}$ in Proposition~\ref{prop:guessing}. Neither choice gives a polynomial loss in all regimes, and for $t = N$ the loss is about $Q_K$, the order of the lower bound of Theorem~\ref{thm:BJLS threshold} below for schemes with unique, checkable keys.

Theorem~\ref{thm:hidden subset} also holds with the stronger freshness condition of Sect.~\ref{sec:QROM}, under which a forgery may reuse a signing point if it changes the vector at some finally uncorrupted honest position; the proof chooses $C'$ to avoid that position.

\topic{The best hidden subset.} The probability $p^*$ is the only loss of Theorem~\ref{thm:hidden subset}, and it can be optimized exactly.

\begin{proposition}[Optimal hidden subsets]\label{prop:optimal subset}
Let $s, c \ge 0$ with $s + c \le Q_K$. Over all distributions of $J \subseteq \llbracket Q_K \rrbracket$, the largest value of $\min_{S, C}\Pr[S \subseteq J,\ J \cap C = \emptyset]$, over disjoint $S, C$ with $|S| = s$ and $|C| = c$, is
$$\max_{s \le j \le Q_K - c}\binom{Q_K - s - c}{j - s}\Big/\binom{Q_K}{j},$$
attained by a uniform subset of a maximizing size $j$. The same value is optimal under the promises $|S| \le s$ and $|C| \le c$.
\end{proposition}

\begin{proof}
For a fixed pair, a uniform $j$-subset succeeds in $\binom{Q_K - s - c}{j - s}$ of the $\binom{Q_K}{j}$ cases. Conversely, for a uniform disjoint pair of the given sizes, a fixed $j$-subset succeeds with the same probability, by symmetry, so the minimum over pairs of any distribution on $J$ is at most this average, which is at most the maximum over $j$. Under the promises, extend $S$ and $C$ disjointly to the full sizes; success for the extended pair implies success for the original.
\end{proof}

For $s + c = Q_K$ the value is $1/\binom{Q_K}{s}$, so on a fixed ring of $N$ users the loss $\binom{N}{t-1}$ is optimal for this method when every partition is possible. Our numerical check by linear programming over all distributions on $J$ confirmed the formula for all $Q_K \le 7$. The formulas assume exact sampling of $J$. An implemented law within statistical distance $\nu$ of it still gives $p^* - \nu$; and if $J$ is computed from $a_0$ uniform integers, each drawn by rejection with success probability at least $1/2$ per trial and at most $L_0$ trials, with any fallback after a failure, then the accepted draws keep the exact law, which gives $(1 - 2^{-L_0})^{a_0}p^*$.

\topic{Limits of simple reductions.} Conversely, the impossibility result of Bader {\em et al.}~\cite{BJLS16} for simple reductions, stated there for rings of size one, extends to every threshold: if secret keys are unique or re-randomizable and efficiently checkable, and any $t$ of them sign in bounded time, then every classical $r$-simple reduction from a non-interactive assumption loses a factor of about $n^\star/r$, with $n^\star = \min\{c+1, M - N + t\}$ for $M$ users, $c$ corruptions and rings of size $N$ (Theorem~\ref{thm:BJLS threshold}). The adversary in the proof makes no signing query, so the meta-reduction never simulates signatures. By Lemma~\ref{lem:unique trapdoor}, a gadget trapdoor is the unique short solution of a wide linear system unless the kernel lattice of the key has a short vector, so the bound applies to $\textsf{TRS}[\Lambda]$ with computational keys promised to avoid this (Corollary~\ref{cor:scheme lower bound}); with statistical keys a key has many trapdoors and it does not apply. Appendix~\ref{app:simple} states the hypotheses and gives the proofs.

\topic{Where the two bounds meet.} Proposition~\ref{prop:optimal subset} and Theorem~\ref{thm:BJLS threshold} now bound the same quantity from both sides, and they agree exactly in one regime. For rings of size $t$ among $M$ users with $c = M - 1$ corruptions, the best hidden subset has $p^* = 1/M$ and the lower bound is $n^\star = M$: the method is optimal up to the factor $r$, and no classical $r$-simple reduction does better than $M/r$. For $N = t$ with fewer corruptions the two are within a small factor, e.g.\ $19.7$ against $8$ for $M = 64$ and $c = 7$. Elsewhere they are far apart, and it is the upper bound that looks weak: on a fixed ring of $N = 64$ honest keys with $t = 8$, the optimal hidden subset loses $2^{29.2}$ while the theorem excludes only $t/r = 8/r$, since corrupting $t - 1$ users caps $n^\star$ at $t$; with $M = 256$ users, rings of $64$ and $10$ corruptions, the figures are $2^{40.5}$ against $2^{3.5}$. So the loss of hiding the instance is settled only when the ring is as small as the threshold, and for larger rings neither a better reduction nor a stronger impossibility is ruled out.

The regimes differ here. With statistical keys, $\bar{m}$ is large, $\vec{T}$ is Gaussian, and the accepted set has diameter about $80$ times $\lambda_1(\Lambda^\perp(\hat{\vec{A}}))$ at the parameters of Sect.~\ref{sec:Parameters}, so a key has many accepted trapdoors and neither Lemma~\ref{lem:unique trapdoor} nor Theorem~\ref{thm:BJLS threshold} applies, while re-randomizing a trapdoor would need a short kernel vector of $\hat{\vec{A}}$. So the tight proof of Theorem~\ref{thm:QROM} covers both key types, but the lower bound provably covers only the computational one; whether statistical keys admit a tight reduction with adaptive corruptions is open.

\topic{Malicious co-signers.} In the variant $\textsf{TRS}^+$ of Sect.~\ref{sec:Active}, which is secure against malicious co-signers in the game $t$-$\textsf{UF}$-$\textsf{MC}$, the leader sends only the signer set and a seed, from which all signers derive the salt and the simulated positions by hashing, and a co-signer derandomizes its answer with a key $\textsf{ck}$ through a random oracle $H_2$, so that a repeated query gets the same answer. Its security proofs, Theorems~\ref{thm:active} and~\ref{thm:seeded keys}, need static corruptions because a corruption would reveal $\textsf{ck}_i$, from which the adversary could recompute earlier answers; the records are not the issue. A co-signer that stores its answers and returns the stored answer to a repeated query has no such key, and a corruption reveals its trapdoor and the list of its answers, which the adversary has already seen.

\begin{corollary}[Adaptive corruptions with stateful co-signers]\label{cor:active adaptive}
Let $\textsf{TRS}^+_{\textsf{st}}$ be $\textsf{TRS}^+$ in which co-signers keep a list of the queries they answered instead of $\textsf{ck}$. In $t$-$\textsf{UF}$-$\textsf{MC}$ with adaptive corruptions, in which a corruption returns the trapdoor and the list, Theorem~\ref{thm:hidden subset} holds for $\textsf{TRS}^+_{\textsf{st}}$, with $\delta$ the sum of the terms of Theorem~\ref{thm:active}, part~1 or~2, or of Theorem~\ref{thm:seeded keys}, other than $\textsf{Adv}^{\textsf{MSIS}}$ and $\epsilon_{\textsf{key}}$, and without the terms for $H_2$.
\end{corollary}

\begin{proof}
The co-signers' answers are fresh samples for distinct queries and equal for repeated ones, as after the first game hop of the proof of Theorem~\ref{thm:active}, so that hop disappears. The other hops hold with corruptions answered with the real trapdoors and lists: the records are within the same statistical distance whatever the keys, corruptions do not read the table, and the lists hold record vectors that the adversary has already received. The extraction keeps all finally corrupted positions in $C'$, and the vectors of the records at the positions outside $C'$ hold uncorrupted honest keys, so the hidden-subset argument of Theorem~\ref{thm:hidden subset} applies verbatim.
\end{proof}

The losses are those of Theorem~\ref{thm:hidden subset}, and by Corollary~\ref{cor:scheme lower bound}, with computational keys they cannot be avoided by classical simple reductions; the lower bound does not see the co-signing oracle. Stateless co-signers would need the reduction to explain a record vector as an output of $\TProve$ on the tape $H_2(\textsf{ck}_i, \cdot)$ after the corruption, i.e., to sample the tape conditioned on the output; we leave this aside.

\topic{What would be needed.} Tight multi-user security with adaptive corruptions is known for signatures in which each user has two key pairs and keeps one, and a signature is an OR proof from which the reduction learns, through the order of random-oracle queries, which key was used~\cite{BHJKL15,GJ18}, \cite{DGJL21,PW22}, using sequential OR proofs~\cite{FHJ20}. Hash-and-sign interpolation is the opposite: by the anonymity argument of Theorem~\ref{thm:anonymity}, a signature is statistically close to a distribution that does not depend on which keys and trapdoors produced it, which is exactly what gives statistical anonymity, and what meta-reductions exploit. A threshold ring signature with tight adaptive security would have to combine the threshold mechanism with such OR proofs; we leave this open. Statistical keys block the meta-reduction for a weaker reason, that their many trapdoors admit no known re-randomization, which keeps the question open rather than answering it.
\endgroup

\section{Parameters and Implementation}\label{sec:Parameters}

\begingroup\emergencystretch=2em
\topic{Parameter Selection.} We select parameters for $128$-bit security in the core-SVP model~\cite{ADPS16}: BKZ with block size $b'$ reaches root-Hermite factor $\delta_{b'}$ and costs $2^{0.292b'}$. $\textsf{MSIS}$ with $n$ rows and norm bound $B$ is attacked in the best sublattice dimension, which needs $2\sqrt{nd\log_2 q\,\log_2\delta_{b'}} \le \log_2 B$, and is trivial for $B \ge q$; $\textsf{MLWE}$ is attacked with the primal embedding~\cite{ADPS16}. For the tight proof, we use $\textsf{MSIS}$ with $B = 2^t\beta\sqrt{N}$, which is conservative: Corollary~\ref{cor:QROM monomial} needs only $2^t\beta\sqrt{N - t + 1}$, which lowers $\log_2B$ by at most $0.49$ for the rows of Table~\ref{tab:params}. Computational keys also need $\textsf{MLWE}$ with secret dimension $nd$, secrets and errors uniform in $[-\tau, \tau]$, and $nd$ samples. For comparison, we also select parameters for the classical-ROM proof with a fixed ring, which needs $B = \beta\sqrt{N}$ but loses $Q_H + 1$; we add $64$ bits for it ($192$-bit core-SVP).

{\em Trapdoor parameters and search.} The trapdoor parameters are $q = b^k$ with odd $b$, $\bar{m} = 2n$ unless stated otherwise, $s_{\vec{G}} = \sqrt{b^2+1}\,\eta$ with $\eta := \eta_{\epsilon_s}(\mathbb{Z}^{md})$, $s_1(\vec{T}) \le 1.1\,\sigma_{\vec{T}}(\sqrt{\bar{m}d} + \sqrt{nkd})$ (enforced in key generation), $s = 1.01\sqrt{s_{\vec{G}}^2(s_1(\vec{T})^2+1) + \eta^2}$, which meets the condition of Lemma~\ref{lem:sampler ratio} for $b \ge 9$, and $\beta = \kappa\sigma\sqrt{md}$. We search $d \in \{256, 512\}$, $n \le 14$ ($n \le 16$ for $t = 50$), $b$ in a fixed list of $33$ odd bases between $3$ and $2^{16} - 1$ and $31$ two-prime bases near them, $k$ and $\tau \in \{1, 2, 3\}$, and minimize the signature size.

{\em The statistical error.} The terms of Theorem~\ref{thm:QROM} other than $\textsf{Adv}^{\textsf{MSIS}}$ and $\epsilon_{\textsf{key}}$ must be at most $2^{-130}$ for $2^{64}$ queries of each kind. With errors bounded in statistical distance, $\Xi(e_t)$ is quadratic in the number of queries and would need $\epsilon \le 2^{-267}$ for $t \le 50$; the Hellinger bound of $\Xi_t$ is linear and needs only $\delta \le 2^{-199}$, and the signing term $2Q_Se_{r_0}$ needs $\epsilon \le 2^{-201}$. We take the smoothing error $\epsilon_s$ and the tail of the cutoff at $2^{-206}$ each. Then Lemma~\ref{lem:sampler ratio} gives $\epsilon_{\textsf{pre}} \le 2^{-203.4}$, Proposition~\ref{prop:sampling} gives $\delta \le 2^{-202.0}$ and $\epsilon \le 2^{-203.0}$, and $\eta \in [6.97, 7.01]$ and $\kappa \in [1.056, 1.139]$. For comparison, $\epsilon = 2^{-130}$, enough for one query, would leave a signing term of about $2^{-50}$. Salts have $2\lambda$ bits in Construction~\ref{cons:TRS}, as $\binom{Q_S}{2}2^{-\lambda}$ would be about $1/2$. The classical-ROM rows need $(Q_H + Q_S)N\epsilon \le 2^{-129}$, and we use $2^{-208}$. Compared with $\epsilon = 2^{-130}$ and $\kappa = 1.1$, these choices make the QROM rows $1.7\%$ to $5.2\%$ larger, and the quadratic bound at $2^{-272}$ would make them $3\%$ to $15\%$ larger, mostly because $\eta$ grows from $5.6$ to $7.0$.

{\em Regular keys.} For the rows QROM$^+$, with $t \le 16$, we search the same bases without prime factors $\pm 1$ modulo $16$ for the smallest signature whose seeded block Theorem~\ref{thm:regularity} proves regular: $E_q(s)/\epsilon$, with $\epsilon = 2^{-206}$, and $p_{\textsf{surj}}$ must be at most $2^{-280}$ each, with $\bar{m} \ge 2n$ and the costs recomputed for each width. For $t \le 8$ and $N \le 64$, the QROM rows already qualify. Statistical keys use $\vec{T}$ of parameter $2^{1 + 280/(\bar{m}d)}\eta_{2^{-170}}(\mathbb{Z}^{\bar{m}d})q^{n/\bar{m}}$, which makes the bound of Sect.~\ref{sec:Active} at most $2^{-280}$ (raised by the corresponding factor of Theorem~\ref{thm:regularity}). Table~\ref{tab:params} shows the results.

\begin{table}[t]
\centering
\caption{Parameters for $128$-bit security (core-SVP), with the statistical errors of Sect.~\ref{sec:Parameters}. ``QROM'' meets Corollary~\ref{cor:QROM monomial} with computational keys; ``QROM$^+$'' is $\textsf{TRS}^+$ with regular computational keys over moduli without prime factors $\pm 1$ modulo $16$ (Corollary~\ref{cor:regular keys} and Theorem~\ref{thm:regularity}), provably secure against malicious co-signers and adversarially chosen keys in the QROM; ``ROM'' is the classical fixed-ring proof with $64$ bits added for its $Q_H$-loss. The column $\bar{m}/m$ gives the widths of the seeded block and of a key. Sizes are entropy estimates in KiB ($1024$ bytes), without salt and framing: per ring member, for the whole signature, and for a public key.}\label{tab:params}
\setlength{\tabcolsep}{2.6pt}\small
\begin{tabular}{llccccccccc}
\toprule
$(t, N)$ & proof & $d$ & $n$ & $q$ & $\bar{m}/m$ & $\sigma$ & bits & member & sig. & pk \\
\midrule
$(1, 16)$ & QROM & $256$ & $5$ & $63^4$ & $10/30$ & $19402$ & $157/144$ & $15.3$ & $244$ & $75$ \\
 & QROM$^+$ & $256$ & $5$ & $63^4$ & $10/30$ & $19402$ & $157/144$ & $15.3$ & $244$ & $75$ \\
 & ROM & $512$ & $3$ & $29^5$ & $6/21$ & $18227$ & $203/194$ & $21.3$ & $340$ & $68$ \\
$(2, 16)$ & QROM & $256$ & $5$ & $29^5$ & $10/35$ & $9558$ & $159/142$ & $16.7$ & $267$ & $95$ \\
 & QROM$^+$ & $256$ & $5$ & $29^5$ & $10/35$ & $9558$ & $159/142$ & $16.7$ & $267$ & $95$ \\
$(4, 64)$ & QROM & $256$ & $5$ & $25^6$ & $10/40$ & $15115$ & $128/128$ & $19.9$ & $1274$ & $131$ \\
 & QROM$^+$ & $256$ & $5$ & $25^6$ & $10/40$ & $15115$ & $128/128$ & $19.9$ & $1274$ & $131$ \\
 & ROM & $512$ & $3$ & $17^6$ & $6/24$ & $11327$ & $197/192$ & $23.3$ & $1489$ & $83$ \\
$(8, 64)$ & QROM & $256$ & $7$ & $509^4$ & $14/42$ & $185655$ & $148/135$ & $25.7$ & $1642$ & $220$ \\
 & QROM$^+$ & $256$ & $7$ & $509^4$ & $14/42$ & $185655$ & $148/135$ & $25.7$ & $1642$ & $220$ \\
 & ROM & $512$ & $3$ & $17^6$ & $6/24$ & $11327$ & $197/192$ & $23.3$ & $1489$ & $83$ \\
$(8, 256)$ & QROM & $256$ & $7$ & $125^5$ & $14/49$ & $48771$ & $152/140$ & $27.0$ & $6907$ & $267$ \\
 & QROM$^+$ & $256$ & $7$ & $725^4$ & $14/42$ & $458013$ & $134/132$ & $27.4$ & $7007$ & $233$ \\
 & ROM & $512$ & $4$ & $125^4$ & $8/24$ & $48984$ & $249/220$ & $26.4$ & $6769$ & $112$ \\
$(16, 256)$ & QROM & $512$ & $4$ & $65^7$ & $8/36$ & $30195$ & $137/131$ & $38.1$ & $9751$ & $295$ \\
 & QROM$^+$ & $256$ & $9$ & $4093^4$ & $20/56$ & $1732326$ & $136/129$ & $39.9$ & $10202$ & $486$ \\
$(50, 100)$ & QROM & $256$ & $15$ & $251^{10}$ & $30/180$ & $180490$ & $140/132$ & $109.7$ & $10974$ & $5605$ \\
\bottomrule
\end{tabular}
\end{table}

The $\textsf{MLWE}$ condition binds in most rows, as the large modulus that the trapdoor and the norm loss need weakens $\textsf{MLWE}$ with short secrets. Regular computational keys cost nothing for $t \le 8$ and $N \le 64$, $1.4\%$ and $4.6\%$ at $(8, 256)$ and $(16, 256)$, and $20.1\%$ at $(50, 100)$, where the seeded block needs $\bar{m} = 64$ instead of $30$. Statistical keys, which make the bound of Theorem~\ref{thm:QROM} tight under $\textsf{MSIS}$ alone, need $\bar{m} \approx 2nk$ and give $63$, $67$, $80$ and $101$~KiB per member for $(t, N) = (1, 16), (2, 16), (4, 64), (8, 64)$, $3.9$ to $4.2$ times as much. The tight QROM parameters are smaller than the classical-ROM ones for $t \le 4$, $10\%$ and $2\%$ larger for $t = 8$, and $44\%$ larger for $t = 16$; for $t = 50$, the loss $2^{49}$ forces $\log_2 q \approx 80$, so large thresholds need the classical proof or a better cancellation.

\topic{The key switch.} Table~\ref{tab:params} asks for $128$ bits of $\textsf{MLWE}$ and does not charge it the loss of the key switch. Charged for $Q_K = 2^{32}$ honest users (Table~\ref{tab:keyswitch} in Appendix~\ref{app:Implementation}), the hybrid bound of Lemma~\ref{lem:key switch} costs $15\%$ to $31\%$ in size for $t \le 16$, and the tight bound $4\%$ to $14\%$. The tight bound needs $\textsf{MLWE}$ with $2nQ_Kd$ samples. This does not help the primal attack, whose block size for every parameter set of Table~\ref{tab:keyswitch} is the same with $nd$ and with $16nd$ samples; but against linearization~\cite{AG11} we require $\binom{nd + 2\tau + 1}{2\tau + 1} \ge 2^{16} \cdot 2nQ_Kd$, a heuristic margin of ours, which forces $\tau \ge 3$. The factor $nk$ alone would cost at most $9\%$, so most of the price of the tight bound is the wider trapdoor; at $(50, 100)$, where $\tau = 3$ costs more than $32$ bits of $\textsf{MLWE}$, the tight bound costs $22\%$ and the hybrid $21\%$.

\topic{Unique trapdoors.} Forcing the hypothesis of Lemma~\ref{lem:unique trapdoor}, with primes $b \equiv 5 \pmod 8$ and $b > 4\tau^2d$, raises the per-member signature of the QROM rows of Table~\ref{tab:params} with $t \le 16$ by at most $25\%$, and heuristically our parameters leave no room for a second trapdoor anyway; with statistical keys, a key has many accepted trapdoors (Appendix~\ref{app:Implementation}).

\topic{Implementation.} Appendix~\ref{app:Implementation} describes our reference implementation in Python and Table~\ref{tab:bench} its measurements; all its tests passed.

\topic{Comparison.} Per ring member, our signatures are $12$ to $26$ times larger than the NTRU-based ring signatures Raptor~\cite{LAZ19} and Gandalf~\cite{GJK24}, and $6$ to $12$ times with the approximate trapdoors of Appendix~\ref{sec:Approx}; against logarithmic-size schemes such as {\tt LoTRS}~\cite{JESSSL26} and LastRings~\cite{JAT25}, linear signatures lose already for small rings. Appendix~\ref{app:comparison} gives the figures and the three reasons. What the scheme offers is the proof: a tight QROM reduction to Module-SIS against adversarially chosen keys, statistical anonymity, one-round signing for every $t$, security against malicious co-signers in the form $\textsf{TRS}^+$, and verification by $N$ matrix--vector products.

\endgroup

\section{Conclusion and Open Problems}\label{sec:Conclusion}

\begingroup\emergencystretch=2em
The constraint matrix of an interpolation-based threshold ring signature decides how good its security proof can be. Small cancellation gives a tight QROM reduction against adversarially chosen keys, from Module-SIS with statistical keys and from Module-SIS and Module-LWE with computational ones, with norm loss at most $2^{t-1}$ for monomial nodes and subexponential in $t$ after rescaling when the ring is not too large. For computational keys, the switch to uniform keys keeps only its leading factor $nk$ free of the number of users, as the Module-LWE instance grows with that number; it costs $4\%$ to $14\%$ in size for $t \le 16$ and $2^{32}$ users.

The lower bounds concern cancellation-based reductions for Vandermonde matrices with unit node differences. For consecutive integer nodes and prime $q \ge 4\gamma_{t,N}^2$, $(N-1)!/(N-t)!$ is optimal up to a factor $1 - o(1)$ as $N/(t^2\log t) \to \infty$, but not exactly: at $(N, t) = (8, 3)$ the optimum is $35$, not $42$. For monomial nodes and $q \ge 4P^2$, the optimum lies within $\sqrt{2D/\pi}$ of a geometric mean that is at most $2^{(t-1)/2 + O(\sqrt{t})}$, though Minkowski's theorem places it there only existentially. For $d = 1$, odd prime $q$ and $2 \le t \le N$, every constraint matrix loses at least $\lceil(N-t+1)/3\rceil$. Adaptive corruptions cost a hidden-subset loss, and on rings of size $t$ with $M - 1$ corruptions available, no classical $r$-simple reduction in the sense of Bader {\em et al.} loses less than about $M/r$ for unique, checkable keys; our computational keys are unique on the promise that their kernel lattice has no short vector, and on that promise the hidden subset attains the bound up to the factor $r$.

Seeded simulated positions stop malicious leaders with the same tight bound: in the QROM for registered keys, and for adversarially chosen keys when the keys are seeded and the seeded block is regular, which we verify with the regularity theorem of~\cite{TRSreg}. Approximate trapdoors make signatures $42\%$ to $54\%$ smaller for $t \le 16$. All sizes here and in Sect.~\ref{sec:Parameters} are entropy estimates without salt and framing, with the key switch accounted separately. The tight proof is cheap for small thresholds, but linear signatures with gadget trapdoors remain large. We see the following open problems.
\begin{enumerate}
    \item {\em The norm loss for monomial nodes.} Corollary~\ref{cor:optimal monomial} gives cancellations with loss $\sqrt{2D/\pi}\cdot 2^{(t-1)/2 + O(\sqrt{t})}$, but only as short vectors of a lattice of dimension $D$. Can one with loss $2^{(1-\epsilon)(t-1)}$ be found in polynomial time when $\log N = \Omega(t)$? For $D \ge 2^{t-1}$, is the optimal loss $2^{(1-o(1))(t-1)}$? Proposition~\ref{prop:ceiling} shows that Theorem~\ref{thm:LB} cannot prove this. For scalar constraint matrices and large $q$, the optimal loss is $N - \Theta(1)$ for $t = 2$ (Theorem~\ref{thm:t2}), but only linear lower bounds are known for $t \ge 3$ (Theorem~\ref{thm:scalar}); is it $N^{\Theta(t)}$ for fixed $t$?
    \item {\em Adaptive corruptions.} Is there a reduction with polynomial loss for unrestricted corruptions and supports? Theorem~\ref{thm:BJLS threshold} excludes classical simple reductions, which leaves quantum reductions, rewinding, and statistical keys, whose trapdoors are not unique; can these trapdoors reveal, through the random oracle, which key signed?
    \item {\em Regularity.} Theorem~\ref{thm:regularity} excludes moduli with prime factors $\pm 1$ modulo $16$, exactly the NTT-friendly ones; for them regularity is proven only at the larger width of~\cite[Thm.~7.4]{LPR13}.
    \item {\em The key switch.} Lemma~\ref{lem:key switch} trades users for samples, which forces wider trapdoors. Is there a switch without a factor in the number of users from $\textsf{MLWE}$ with few samples per user, and without the factor $nk$?
    \item {\em Compact keys.} Below the thresholds of Table~\ref{tab:attack} our attack fails, but identity-block keys have no security proof either.
    \item {\em Approximate trapdoors.} Can more of the key than its identity block join the error, and do the compact gadgets of~\cite{YJW23}, with uniform errors, work in the interpolation paradigm?
    \item {\em Size.} NTT-friendly moduli and, above all, a succinct proof of the verification relation would make the scheme competitive; \cite{TRScompanion} formulates the latter as succinct simulatable witness encryption.
    \item {\em Stateless co-signers.} Can stateless co-signers be handled under adaptive corruptions (Corollary~\ref{cor:active adaptive}) by explaining record vectors as outputs of $\TProve$ after a corruption?
\end{enumerate}
\endgroup

\section*{Disclosure of AI Use}
The author used Claude (Anthropic) as an assistant while preparing this paper: to draft and edit text, to check proofs and cross-references, to write and run the code for the parameter searches, the lattice computations and the reference implementation, and to look up and verify references. The author chose the research questions, directed the work, and reviewed the results, and takes full responsibility for the content of the paper.

\appendix

\section{Proof of Theorem~\ref{thm:QROM}}\label{app:qrom}

\begingroup\emergencystretch=2em
\begin{proof}[of Theorem~\ref{thm:QROM}]
Call a ring {\em supported} if at least $t$ of its positions hold honest keys $\textsf{pk}_j$ (corrupted or not); signing queries are only allowed on supported rings. For a supported ring $R$, let $T_0(R)$ be its first $t$ positions with honest keys; it does not depend on $C$. We assume that all honest keys are good and distinct, which fails with probability at most $\delta_{\textsf{setup}}$, and that $\beta' < q$, as otherwise $\mathcal{B}$ outputs $q$ times a unit vector, a solution.

{\em Two tables.} Call $X = (\textsf{msg}, R, \textsf{salt})$ {\em valid} if $R = (\vec{A}_1, \ldots, \vec{A}_N)$ has $t \le N \le N_{\max}$; keys may repeat, as signing queries may use such rings, although no signature on them verifies. Invalid inputs get a uniform $\vec{z}$ in both tables. For valid $X$:
\begin{itemize}
    \item if $R$ is supported, a record of $\mathcal{T}$ is $(\vec{z}, \vec{x}_1, \ldots, \vec{x}_N)$ with uniform $\vec{z}$ and the vectors of an honest signature for the quorum $T_0(R)$ at $\vec{z}$, and a record of $\mathcal{T}'$ is $(\Lambda(\vec{A}_i\vec{x}_i)_i, \vec{x}_1, \ldots, \vec{x}_N)$ with $(\vec{A}_i\vec{x}_i, \vec{x}_i) \leftarrow \Sim(\vec{A}_i)$ for all $i$;
    \item if $R$ is unsupported, a record of $\mathcal{T}$ is a uniform $\vec{z}$, and a record of $\mathcal{T}'$ is $\vec{z} = \Lambda\hat{\vec{u}}$, where $\hat{u}_i = \vec{A}_i\hat{\vec{x}}_i$ with $(\hat{u}_i, \hat{\vec{x}}_i) \leftarrow \Sim(\vec{A}_i)$ at positions with honest keys and $\hat{u}_i$ is uniform elsewhere. Such a record exposes only $\vec{z}$, which is all that queries and the winning condition read there, so we compare only $\vec{z}$ and sample the hidden $\hat{\vec{x}}_i$ conditionally on $\vec{z}$ after the switch.
\end{itemize}
Records of the two tables are within $e_t$, whatever the keys at the other positions, and, by ratio simulatability, they differ in at most $t$ independent components whose probabilities are within a factor $1 \pm \delta$, so their Hellinger distance is at most $\sqrt{t/2}\,\delta$. For supported $R$, the record of $\mathcal{T}$ can be sampled by drawing uniform $u_i$ with $\vec{x}_i \leftarrow \TProve(\vec{T}_i, u_i)$ for $i \in T_0(R)$, $\Sim$ outputs elsewhere, and $\vec{z} := \Lambda\vec{u}$, because given $u_{\overline{T_0}}$, the map $u_{T_0} \mapsto \vec{z}$ is a bijection (Lemma~\ref{lem:Unique completion}); replacing the $t$ pairs on $T_0(R)$ by $\Sim$ outputs costs at most $e(T_0(R)) \le e_t$ by simulatability. For unsupported $R$, fewer than $t$ images come from $\Sim$; replacing them by uniform ones costs at most $e_t$, as the image of $\Sim$ on a good key is within $\epsilon_i$ of uniform, and makes $\vec{z}$ uniform, as $\Lambda$ is surjective with fibres of equal size.

{\em Games.} $\textsf{G}_0$ is the game. In $\textsf{G}_1$, every signing query on $(\textsf{msg}, R, S)$ is answered with the quorum $T_0(R)$ instead of $S$; for a fixed hash table, by Theorem~\ref{thm:anonymity}, which allows arbitrary keys outside $S \cup T_0(R)$, this changes each response by at most $e(S \setminus T_0(R)) + e(T_0(R) \setminus S) \le 2e_{r_0}$. In $\textsf{G}_2$, the game aborts if two signing queries use the same input $X$, which costs at most $\binom{Q_S}{2}2^{-2\lambda}$ by the fresh salts. $\textsf{G}_2$ is exactly the experiment with table $\mathcal{T}$ in which $H(X)$ is the $\vec{z}$ of the record at $X$ and the signing oracle, after choosing a fresh salt, returns the salt and the vectors of the record at $X$. $\textsf{G}_3$ uses $\mathcal{T}'$ instead. Hash queries see $f(\textsf{record}) = \vec{z}$, signing queries see the vectors, and deciding whether $\mathcal{A}$ wins reads the record at $X^*$, so by Lemma~\ref{lem:records} with $\eta = e_t$ and $d_H \le \sqrt{t/2}\,\delta$ the winning probabilities of $\textsf{G}_2$ and $\textsf{G}_3$ differ by at most $\Xi_t$. $\textsf{G}_3$ can be run from public keys only, also at positions with keys chosen by $\mathcal{A}$.

{\em Extraction.} Let $(\textsf{msg}^*, R^*, \sigma^*)$ win in $\textsf{G}_3$, with $\sigma^* = (\textsf{salt}^*, \vec{x}^*_1, \ldots, \vec{x}^*_{N^*})$ and $X^* = (\textsf{msg}^*, R^*, \textsf{salt}^*)$, and let $\hat{\vec{x}}_i$ be the vectors of the record at $X^*$ at positions with honest keys. Let $C'$ be a set of $t - 1$ positions containing all positions that do not hold uncorrupted honest keys, chosen canonically. Every $i \notin C'$ holds an uncorrupted honest key $\textsf{pk}_{j(i)}$; as $\sigma^*$ verifies, distinct positions hold distinct keys and $\Lambda(\vec{A}_i\vec{x}^*_i - \hat{u}_i)_i = \vec{0}$, with $\hat{u}_i = \vec{A}_i\hat{\vec{x}}_i$ for $i \notin C'$. For a $C'$-cancellation $\vec{\mu} \equiv \vec{c}^{\top}\Lambda$ with $\opn{\vec{\mu}} \le \gamma_{N^*}$ and $\vec{v}_i := \vec{x}^*_i - \hat{\vec{x}}_i$,
$$\sum_{i \notin C'} \mu_i\,\vec{A}_i\vec{v}_i \equiv \vec{c}^{\top}\Lambda(\vec{A}_i\vec{x}^*_i - \hat{u}_i)_i \equiv \vec{0} \pmod q.$$
Let $\vec{w}$ have blocks $\mu_i\vec{v}_i$ at $j(i)$ and $\vec{0}$ elsewhere; then $\|\vec{w}\|^2 = \sum_{i \notin C'}\|\mu_i\vec{v}_i\|^2 \le \gamma_{N^*}^2(N^* - t + 1)(2\beta)^2 \le \beta'^2$, as only the $N^* - t + 1$ positions outside $C'$ contribute. Let $W$ be the event that $\mathcal{A}$ wins and $0 < \|\vec{w}\| \le \beta'$, the norm being checked explicitly; it can be tested from the public keys, the corrupted secret keys, the transcript and the record at $X^*$.

{\em Nontriviality.} In $\textsf{G}_3$ with real keys, condition on all images in the table and on the vectors of all records at signing points. $\mathcal{A}$'s view and output are then independent of the hidden vectors at every other input, in particular at $X^*$, which was never a signing point; given their images, the $\hat{\vec{x}}_i$ with $i \notin C'$ are independent and each has min-entropy at least $md - 2$. Hence all $\vec{v}_i$ with $i \notin C'$ vanish with probability at most $2^{-(md-2)(N^* - t + 1)} \le 2^{-md+2}$, and otherwise some $\mu_i\vec{v}_i \ne \vec{0}$, as $\mathcal{R}$ is an integral domain and, by Sect.~\ref{sec:Cancellable}, $\mu_i \ne 0$ for every $i \notin C'$, since $\opn{\vec{\mu}} \le \gamma_{N^*} \le \beta' < q$. So $\Pr[\mathcal{A} \textrm{ wins in } \textsf{G}_3] \le \Pr[W] + 2^{-md+2}$, in $\textsf{G}_3$ with real keys and fully independent records.

{\em Efficient records.} In $\textsf{G}_4$, every record of $\mathcal{T}'$, hidden vectors, failure flags and uniform draws included, is computed by a bounded circuit from a random tape. For every input and every collision-free registry, its output is within statistical distance $\eta_{\textsf{rec}}$ of the record's law, and it runs in bounded time also on adversarial or uniform matrices; verification and the computation of cancellations are bounded circuits as well. As $W$ reads one final record, Lemma~\ref{lem:records} changes $\Pr[W]$ by at most $\Xi(\eta_{\textsf{rec}})$, with real keys, and by its last claim, $\Pr[W]$ does not change if the tapes, one per input, are only $D_0$-wise independent. Such tapes are obtained by evaluating a random polynomial of degree less than $D_0$ over $\mathbb{F}_{2^\ell}$, with $\ell$ at least the input and tape lengths, at the encoded input. The field can be built as a tower of quadratic extensions $Y^2 + Y + c$ with $c$ of absolute trace one, which are irreducible as $y^2 + y$ always has trace zero. Quantum queries evaluate the circuit reversibly, add the public answer and uncompute the workspace, and classical queries reuse the tape of their input. The entropy argument above was made with fully independent records, so nothing is claimed about hidden vectors given a table of bounded independence.

{\em The reduction.} $\mathcal{B}$ receives $\vec{M} = [\vec{M}_1 | \cdots | \vec{M}_{Q_K}]$, sets $\textsf{pk}_j := \vec{M}_j$ for $j \notin C$, generates the other key pairs, runs $\textsf{G}_4$ and outputs $\vec{w}$. As $W$ is an efficient test given the secret keys of $C$, which was fixed before the keys, replacing the keys outside $C$ by the blocks of $\vec{M}$ changes $\Pr[W]$ by at most $\epsilon_{\textsf{key}}(Q_K)$; on $W$, $\vec{w}$ is a nonzero solution of norm at most $\beta'$ supported on these blocks. Hence $\textsf{Adv}^{\textsf{MSIS}}(\mathcal{B}) \ge \Pr_{\textsf{G}_4}[W] - \epsilon_{\textsf{key}}(Q_K)$, with $\Pr_{\textsf{G}_4}[W]$ taken with real keys, and collecting the terms proves the theorem.
\end{proof}
\endgroup

\section{Proof of Lemma~\ref{lem:key switch}}\label{app:keyswitch}

\begingroup\emergencystretch=2em
\begin{proof}[of Lemma~\ref{lem:key switch}]
Fix a distinguisher $\mathcal{D}$ and its set of at most $Q$ users, say exactly $Q$. For each of them write $\hat{\vec{A}}_j = [\vec{A}_{j,0} | \vec{A}_{j,1}]$ and $\vec{T}_j = \binom{\vec{S}_j}{\vec{E}_j}$, so that $\hat{\vec{A}}_j\vec{T}_j = \vec{A}_{j,0}\vec{S}_j + \vec{A}_{j,1}\vec{E}_j$, where $\vec{S}_j, \vec{E}_j \in \mathcal{R}^{n \times nk}$ have independent coefficients uniform in $[-\tau, \tau]$. Let $\textsf{G}_0$ and $\textsf{G}_1$ be the game with honest and with uniform keys for these users, and $\textsf{G}'_0$ and $\textsf{G}'_1$ the same games with every $\vec{A}_{j,1}$ conditioned to be invertible. As $\vec{A}_{j,1}$ is uniform in both games, each conditioning changes the output distribution of $\mathcal{D}$ by at most $Qp_{\textsf{sing}}$. In both conditioned games, $\vec{A}'_j := \vec{A}_{j,1}^{-1}\vec{A}_{j,0}$ is uniform and independent of $\vec{A}_{j,1}$, and the key of user $j$ is $[\vec{A}_{j,1}\vec{A}'_j \,|\, \vec{A}_{j,1} \,|\, \vec{G} - \vec{A}_{j,1}\vec{Y}_j]$, with $\vec{Y}_j = \vec{A}'_j\vec{S}_j + \vec{E}_j$ in $\textsf{G}'_0$ and, as $\vec{A}_{j,1}$ is invertible, a uniform $\vec{Y}_j$ in $\textsf{G}'_1$. For $0 \le \ell \le nk$, let $\textsf{H}_\ell$ be $\textsf{G}'_0$ with the first $\ell$ columns of every $\vec{Y}_j$ replaced by independent uniform vectors; then $\textsf{H}_0 = \textsf{G}'_0$ and $\textsf{H}_{nk} = \textsf{G}'_1$.

For the step from $\textsf{H}_{\ell-1}$ to $\textsf{H}_\ell$, an algorithm $\mathcal{B}$ receives $\vec{B} \in \mathcal{R}_q^{2nQ \times n}$ and $\vec{b} \in \mathcal{R}_q^{2nQ}$, where $\vec{b} = \vec{B}\vec{z} + \vec{e}$ with $\vec{z} \leftarrow \chi$, or $\vec{b}$ is uniform. It splits the rows into blocks $\vec{B}_{j,1}, \vec{B}_{j,2}$ and $\vec{b}_{j,1}, \vec{b}_{j,2}$ of $n$ rows each, for $j \le Q$. If some $\vec{B}_{j,1}$ is singular, $\mathcal{B}$ outputs $0$. Otherwise it sets $\vec{A}'_j := -\vec{B}_{j,2}\vec{B}_{j,1}^{-1}$ and $\vec{c}_j := \vec{b}_{j,2} - \vec{B}_{j,2}\vec{B}_{j,1}^{-1}\vec{b}_{j,1}$. In the first case $\vec{c}_j = \vec{A}'_j\vec{e}_{j,1} + \vec{e}_{j,2}$, as $\vec{z}$ cancels, where $\vec{e}_{j,1}$ and $\vec{e}_{j,2}$ have the law of a column of $\vec{S}_j$ and of $\vec{E}_j$; in the second case $\vec{c}_j$ is uniform given everything else, as $\vec{b}_{j,2}$ is. In both cases, given that every $\vec{B}_{j,1}$ is invertible, the $\vec{A}'_j$ are uniform, because the $\vec{B}_{j,2}$ are, and the pairs $(\vec{A}'_j, \vec{c}_j)$ are independent for distinct $j$. $\mathcal{B}$ uses $\vec{c}_j$ as column $\ell$ of $\vec{Y}_j$, samples the columns before $\ell$ uniformly and those after $\ell$ honestly, as $\vec{A}'_j\vec{s} + \vec{e}$ with fresh $\vec{s}$ and $\vec{e}$, samples a uniform invertible $\vec{A}_{j,1}$, builds the keys as above and the key pairs of all other users honestly, runs $\mathcal{D}$ and outputs its guess. So $\mathcal{B}$ simulates $\textsf{H}_{\ell-1}$ or $\textsf{H}_\ell$ exactly when every $\vec{B}_{j,1}$ is invertible, an event of the same probability, at least $1 - Qp_{\textsf{sing}}$, in both cases, and outputs $0$ otherwise. Hence the step changes the output distribution of $\mathcal{D}$ by at most $\textsf{Adv}(\mathcal{B})/(1 - Qp_{\textsf{sing}})$. Besides running $\mathcal{D}$, $\mathcal{B}$ inverts $Q$ matrices and computes $Qnk$ matrix--vector products over $\mathcal{R}_q$, and summing over $\ell$ and adding the two conditionings gives the first bound.

For the second bound, refine the hybrids to one user at a time, which gives $Qnk$ steps. The step for user $j$ and column $\ell$ embeds an instance $(\vec{A}', \vec{A}'\vec{s} + \vec{e})$ with $n$ samples and $\vec{s} \leftarrow U_\tau$ directly as $\vec{A}'_j$ and as column $\ell$ of $\vec{Y}_j$; the other users' matrices $\vec{A}'_{j'}$ are sampled by the reduction, and no matrix of the instance needs to be invertible.
\end{proof}
\endgroup

\section{Integer Nodes and Scalar Constraint Matrices}\label{sec:Scalar}

\begingroup\emergencystretch=2em
\topic{Integer nodes are asymptotically optimal.} For $d = 1$ there is a single embedding, so rescaling can only divide by common factors of the $p_{C'}(i)$, and an adversary can choose positions without such factors. Call a set of $k$ integers {\em admissible} if it misses a residue class modulo every prime; the $k$ smallest primes larger than $k$ form one, of diameter $H_k \le p_{2k} < 2k(\ln 2k + \ln\ln 2k)$ for $k \ge 3$~\cite{RS62}, and $H_1 = 0$, $H_2 = 2$.

\begin{corollary}[Integer nodes]\label{cor:integer optimal}
Let $d = 1$, $x_i = i$, $q \ge 4\gamma_{t,N}^2$ prime, and $N > H_{t-1} + 1$. Every cancellation-based reduction loses at least
$$(N - 1 - H_{t-1})^{t-1} \ \ge\ \Big(1 - \frac{H_{t-1}}{N - 1}\Big)^{t-1}\gamma_{t,N}$$
on some position set; for $N \gg t^2\log t$ this is $(1 - o(1))\gamma_{t,N}$.
\end{corollary}

\begin{proof}
Let $C'$ be a translate of an admissible $(t-1)$-set into $\llbracket 1, 1 + H_{t-1}\rrbracket$. For every prime $\ell \le N$, some $i \in \llbracket N \rrbracket$ lies in a class that $C'$ misses, so $\ell \nmid p_{C'}(i)$; for $\ell > N$, no $i \notin C'$ is congruent to an element of $C'$. Hence $\gcd_{i \notin C'}p_{C'}(i) = 1$, and by Theorem~\ref{thm:LB} the loss is at least $|p_{C'}(N)| = \prod_{j \in C'}(N - j) \ge (N - 1 - H_{t-1})^{t-1}$, while $\gamma_{t,N} \le (N-1)^{t-1}$.
\end{proof}

For small parameters we computed the exact optimum $\max_{C'}\Gamma_{\textsf{LB}}(C')$ by enumeration: for $(N, t) = (8, 3)$, $(8, 4)$, $(16, 3)$, $(16, 4)$, $(16, 5)$ and $(24, 5)$ it is $35$, $84$, $195$, $1755$, $12285$ and $123165$, against $\gamma_{t,N} = 42$, $210$, $210$, $2730$, $32760$ and $212520$; the worst position sets, such as $\{1, 3, 7, 9\}$, have no common factor. So the optimality of Corollary~\ref{cor:integer optimal} is asymptotic and not exact: at these parameters the best cancellation-based reduction loses strictly less than $\gamma_{t,N}$, by a factor $1.1$ to $2.7$.

\topic{Every scalar constraint matrix loses linearly in $N - t$.} Theorem~\ref{thm:LB} concerns Vandermonde matrices. For $d = 1$, we now bound the loss of {\em every} constraint matrix $\Lambda \in \mathbb{Z}_q^{t \times N}$. Here $\Gamma := \gamma_{t-1}(\Lambda)$ is the least integer such that every set of $t - 1$ columns has a cancellation with integer entries in $[-\Gamma, \Gamma]$; by the minor condition, such a cancellation is nonzero at every other position. A direct count already gives $2N \le (2\Gamma + 1)^t - 1$: fix $t$ columns and stack the $t$ short cancellations that each vanish on all but one of them; this is an invertible row transformation, so its $N$ columns lie on distinct lines, and they and their negatives are $2N$ distinct nonzero points of $[-\Gamma, \Gamma]^t$. Restricting to two rows and counting repeated absolute values gives much more.

\begin{theorem}[Scalar constraint matrices]\label{thm:scalar}
Let $d = 1$, $q$ an odd prime, $2 \le t \le N$, and let $\Lambda \in \mathbb{Z}_q^{t \times N}$ be a constraint matrix with $\Gamma := \gamma_{t-1}(\Lambda)$. Then $\Gamma \ge \lceil (N - t + 1)/3\rceil$. If moreover $q > 6\Gamma^3$, then $\Gamma \ge N - t - 4$.
\end{theorem}

\begin{proof}
Fix a set $P$ of $t - 2$ positions. The words of the row space that vanish on $P$ form a space of dimension $2$, and none of them except $0$ vanishes at two further positions, as it would vanish on $t$ columns. Deleting $P$ gives a generator matrix with columns $\vec{v}_1, \ldots, \vec{v}_{m'} \in \mathbb{F}_q^2$, $m' := N - t + 2$, on pairwise distinct lines. For every $j$, a cancellation of height at most $\Gamma$ for $P \cup \{j\}$, restricted to the remaining positions, is given by a nonzero linear form $L_j$ with kernel $\mathbb{F}_q\vec{v}_j$ and integers $M_{ji} \equiv L_j(\vec{v}_i) \pmod q$ with $M_{jj} = 0$ and $1 \le |M_{ji}| \le \Gamma$ for $i \ne j$. Group the $m' - 1$ off-diagonal entries of row $j$ by absolute value; if the groups have sizes $n_1, \ldots, n_\Gamma$, row $j$ has at least $\sum_a\binom{n_a}{2} \ge \frac{1}{2}\big((m' - 1)^2/\Gamma - (m' - 1)\big)$ pairs $\{i, i'\}$ with $|M_{ji}| = |M_{ji'}|$. For such a pair, $L_j(\vec{v}_i - \vec{v}_{i'}) = 0$ or $L_j(\vec{v}_i + \vec{v}_{i'}) = 0$, so $\vec{v}_i - \vec{v}_{i'}$ or $\vec{v}_i + \vec{v}_{i'}$ lies on the line $\mathbb{F}_q\vec{v}_j$. Both vectors are nonzero and each lies on only one line, so every pair is counted in at most two rows, and $\frac{m'}{2}\big((m'-1)^2/\Gamma - (m' - 1)\big) \le 2\binom{m'}{2}$, i.e., $m' - 1 \le 3\Gamma$. For the second claim, the restricted matrix is a constraint matrix with two rows and $m'$ columns whose cancellations have height at most $\Gamma$, so $m' \le f(\Gamma) \le \Gamma + 6$ by Theorem~\ref{thm:t2} below.
\end{proof}

So over $\mathbb{Z}_q$, no constraint matrix keeps the loss independent of $N$; monomial nodes, with loss $2^{t-1}$ for every $N \le 2d$, need the ring dimension. For $t \ge 3$ the bound is linear, while consecutive integer nodes lose $(N-1)!/(N-t)!$, and no rescaling improves this (Corollary~\ref{cor:integer optimal}).

\topic{Two rows: the exact answer.} Let $f(\Gamma)$ be the largest number of pairwise non-proportional primitive vectors in $\mathbb{Z}^2$ whose pairwise determinants have absolute value at most $\Gamma$. Equivalently, $f(\Gamma)$ is the largest number of columns of a two-row integer matrix whose $2 \times 2$ minors are nonzero and at most $\Gamma$ in absolute value, as dividing a column by the gcd of its entries only decreases the minors, and the largest number of pairwise non-homotopic simple closed curves on the torus that pairwise intersect at most $\Gamma$ times.

\begin{theorem}[Optimal loss for $t = 2$]\label{thm:t2}
Let $d = 1$, $t = 2$, and $q$ prime.
\begin{enumerate}
    \item If $\Lambda \in \mathbb{Z}_q^{2 \times N}$ is a constraint matrix whose cancellations all have height at most $\Gamma$, and $q > 6\Gamma^3$, then $N \le f(\Gamma)$.
    \item Conversely, if $q > \Gamma$ and $\vec{p}_1, \ldots, \vec{p}_N$ realize $f(\Gamma) \ge N$, the matrix with columns $\vec{p}_i \bmod q$ is a constraint matrix whose cancellations have height at most $\Gamma$.
    \item {\em (Balla et al.~\cite[Thm.~1]{BFKKS26})} $\Gamma + 2 \le f(\Gamma) \le \Gamma + 6$ for all $\Gamma \ge 1$, and for $\Gamma > 384$, $f(\Gamma) = \Gamma + 4$, $\Gamma + 3$ or $\Gamma + 2$ according as $\Gamma \equiv 2 \pmod 6$, $\Gamma$ is odd, or $\Gamma \equiv 0, 4 \pmod 6$.
\end{enumerate}
Hence, for $N \ge 3$ and $q > 6(N - 2)^3$, the smallest height of a two-row constraint matrix of width $N$ is $\Gamma^*(N) := \min\{\Gamma: f(\Gamma) \ge N\}$, and $N - 6 \le \Gamma^*(N) \le N - 2$.
\end{theorem}

\begin{proof}
(1)~Let $\vec{v}_i$ be the columns of $\Lambda$. A $\{j\}$-cancellation is $\lambda_j\vec{v}_j^{\perp\top}\Lambda$, with entries $\lambda_j\det(\vec{v}_j, \vec{v}_i)$ and $\lambda_j \not\equiv 0$. Let $\vec{M} \in \mathbb{Z}^{N \times N}$ have as row $j$ a $\{j\}$-cancellation of height at most $\Gamma$. Then $M_{jj} = 0$, and $M_{ji} \ne 0$ for $i \ne j$. $\vec{M}$ has rank at most $2$ modulo $q$, so its $3 \times 3$ minors, which are divisible by $q$ and at most $6\Gamma^3 < q$ in absolute value, vanish, and $M_{12}M_{21} \ne 0 = M_{11}$ shows that $\vec{M}$ has rank exactly $2$ over $\mathbb{Q}$. Let $(\vec{u}, \vec{w})$ be a basis of the lattice of integer vectors in its column space. Column $i$ equals $x_i\vec{u} + y_i\vec{w}$ with $(x_i, y_i) \in \mathbb{Z}^2$, and with $\vec{a}_j := (u_j, w_j)$, $M_{ji} = \langle\vec{a}_j, (x_i, y_i)\rangle$. As $M_{jj} = 0$, writing $\vec{a}_j = g_j\vec{p}_j$ with $\vec{p}_j$ primitive gives $(x_j, y_j) = h_j\vec{p}_j^{\perp}$ with nonzero integers $g_j, h_j$, so $M_{ji} = \pm g_jh_i\det(\vec{p}_j, \vec{p}_i)$; hence the $\vec{p}_i$ are pairwise non-proportional and $|\det(\vec{p}_j, \vec{p}_i)| \le |M_{ji}| \le \Gamma$. (2)~The minors $\det(\vec{p}_j, \vec{p}_i)$ are nonzero integers of absolute value at most $\Gamma < q$, hence units, and the $\{j\}$-cancellation with $\vec{c} = \vec{p}_j^{\perp}$ has entries $\det(\vec{p}_j, \vec{p}_i)$. (3)~The vectors $(1, 0)$ and $(i, 1)$, $0 \le i \le \Gamma$, give $f(\Gamma) \ge \Gamma + 2$; the rest is~\cite[Thm.~1 and Table~1]{BFKKS26}. Finally, $N \le f(\Gamma^*) \le \Gamma^* + 6$, and $f(N - 2) \ge N$.
\end{proof}

Integer nodes have height $N - 1$ for $t = 2$, so they are optimal up to an additive $5$; the optimum is sometimes smaller, e.g.\ $\Gamma^*(12) = 8$ against $11$, with the vectors $(1,0)$, $(0,1)$, $(1,1)$, $(1,2)$, $(1,3)$, $(2,3)$, $(3,4)$, $(3,5)$, $(4,5)$, $(4,7)$, $(5,7)$ and $(5,8)$. We computed $f$ independently by a maximum-clique search, after mapping one vector to $(1, 0)$ and shearing another to $(x_0, y_0)$ with $0 \le x_0 < y_0$; for every $\Gamma \le 26$ it agrees with~\cite{BFKKS26}, including the exceptional values $f(19) = 23$, $f(23) = 27$, $f(24) = 30$ and $f(25) = 30$. Table~\ref{tab:t2} lists $\Gamma \le 16$. The condition $q > 6\Gamma^3$ appears far from necessary: an exhaustive search over all two-row constraint matrices modulo $q$, after normalizing two columns and their forms, gave largest width exactly $f(\Gamma)$ for $\Gamma \le 3$ and all primes $11 \le q \le 61$, and for $\Gamma \in \{4, 5\}$ and all primes $29 \le q \le 101$, while for smaller $q$ it can be larger, e.g.\ $9 > f(5)$ for $q = 19$ and $23$, and $q + 1$, the largest possible width, for $q \le 2\Gamma + 1$; all widths satisfy Theorem~\ref{thm:scalar}.

\begin{table}[t]
\centering
\caption{Exact values for $t = 2$ (Theorem~\ref{thm:t2}): the largest width $f(\Gamma)$ of a two-row constraint matrix of height $\Gamma$ modulo a large prime, from our exhaustive search, which agrees with~\cite{BFKKS26}, against $\Gamma + 1$ for integer nodes.}\label{tab:t2}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lcccccccccccccccc}
\toprule
$\Gamma$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\
\midrule
$f(\Gamma)$ & 3 & 4 & 6 & 6 & 8 & 8 & 10 & 12 & 12 & 12 & 14 & 14 & 16 & 18 & 18 & 18 \\
integer nodes & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 \\
\bottomrule
\end{tabular}
\end{table}
\endgroup

\section{Limits of Simple Reductions at Every Threshold}\label{app:simple}

\begingroup\emergencystretch=2em
\topic{Limits of simple reductions.} Limits on simple black-box reductions depend on the game, the key structure, the class of assumptions and the model of computation~\cite{Cor00,BJLS16}. For $t = N = 1$, every ring is a singleton, and the game restricted to honest keys contains the multi-user game with adaptive corruptions for the signature scheme $\textsf{sign}(\textsf{sk}, \textsf{msg}) := \textsf{Sign}(\textsf{msg}, (\textsf{pk}), \{\textsf{sk}\})$. Under the hypotheses of~\cite[Thm.~7]{BJLS16}, in particular unique and efficiently checkable (or re-randomizable) secret keys, every $r$-simple reduction from a non-interactive complexity assumption, i.e., a classical algorithm that runs the adversary as a black box at most $r$ times sequentially~\cite[Defs.~4 and~12]{BJLS16}, then loses a factor of about $Q_K/r$. The pairing instantiation of~\cite{TRScompanion} has such keys: $\textsf{pk} = (g_1^s, g_2^s)$ determines $s$, which is checked by $g_1^s = P_1$. So does the lattice scheme $\textsf{TRS}[\Lambda]$ with computational keys, by Lemma~\ref{lem:unique trapdoor} below. For $t \ge 2$ there is no singleton specialization, but an adversary that makes no signing query reduces the threshold game to the relation game of~\cite{BJLS16}, so that a meta-reduction never has to simulate signatures. We state the hypotheses for an abstract threshold ring signature with $M$ registered users; we cite~\cite{BJLS16} by the numbering of its full version.

{\em The game.} Fix a ring size $N$ with $2 \le t \le N \le M$. A ring is any $N$ distinct registered keys in a public order; corruptions are adaptive, return the registered secret key, and number at most $c$, also counting users outside the ring; a valid signature on a fresh message and ring wins if at most $t - 1$ of its positions are corrupted. Let
$$n^\star := \min\{c + 1,\ M - N + t\}, \quad\text{and assume } n^\star \ge t.$$

{\em Hypotheses.} Secret keys form the relation $R_\Pi(x, y) := \textsf{SKCheck}_\Pi(y, x)$ between public keys $y$ and secret keys $x$, from a finite family with bounded encodings and at least $n^\star$ statements per relation, such that: (K1)~$R_\Pi$ is decided in time $T_{\textsf{chk}}$, and an algorithm running in time $T_{\textsf{rr}}$ maps every witness of $y$ to a uniform witness of $y$~\cite[Def.~10]{BJLS16}, e.g.\ the identity for unique keys; (K2)~with probability at least $1 - \delta$, setup is {\em good}: public keys are distinct, all key pairs are accepted, and the relation with the first $n^\star$ key pairs lies in the support of the initial draw of the game UF-SSA~\cite[Def.~11, Fig.~3]{BJLS16}; (K3)~on good setup, given the public registry and any $t$ accepted secret keys at $t$ positions of a ring, a bounded classical computation within the adversary's oracle budget outputs a valid signature on a fixed message with probability one. A reduction is a classical machine $D$ that, on an instance of a non-interactive complexity assumption $\textsf{NIC}$~\cite[Def.~4]{BJLS16}, runs the adversary at most $r$ times sequentially, each run with fresh private state and to its end, presents the registries and answers all queries itself, the random oracle included, and does work at most $T_D$ besides the adversary, plus at most $\tau_{\textsf{int}}$ for interfacing per run. Let $\textsf{Adv}_{\textsf{NIC}}(P)$ be the probability that $P$ solves $\textsf{NIC}$ minus that of the trivial solver~\cite[Def.~5]{BJLS16}.

\begin{theorem}[Simple reductions at every threshold]\label{thm:BJLS threshold}
Assume (K1)--(K3), and suppose that $\textsf{Adv}_{\textsf{NIC}}(D^{\mathcal{A}}) \ge \epsilon_D$ for every threshold adversary $\mathcal{A}$, of unbounded running time, that wins with probability at least $1 - \delta$. Then there is a classical machine $\mathcal{B}$ running in time at most $rn^\star T_\Gamma + rn^\star(n^\star-1)T_{\textsf{chk}} + rT_{\textsf{rr}}$, with $T_\Gamma := T_D + r\tau_{\textsf{int}}$, such that
$$\epsilon_D \le \frac{r}{n^\star} + \textsf{Adv}_{\textsf{NIC}}(\mathcal{B}).$$
In particular, $n^\star = M$ for $N = t$ and $c \ge M - 1$.
\end{theorem}

\begin{proof}
In UF-SSA, a first stage $\mathcal{A}_1$ receives the relation and $n^\star$ distinct statements and chooses an index $j$; a second stage $\mathcal{A}_2$ receives the state of $\mathcal{A}_1$ and the other $n^\star - 1$ witnesses and must output a witness for statement $j$~\cite[Def.~11]{BJLS16}. Let $\mathcal{A} = (\mathcal{A}_1, \mathcal{A}_2)$ succeed with probability one; as the initial draw has finite support, it succeeds on every tuple of the support and with every tape. The threshold adversary $W[\mathcal{A}]$ reserves $N - t$ users outside $\llbracket n^\star \rrbracket$, possible as $n^\star \le M - N + t$; runs $\mathcal{A}_1$ on the relation and the first $n^\star$ public keys; corrupts the users of $\llbracket n^\star \rrbracket \setminus \{j\}$ in increasing order, i.e., $n^\star - 1 \le c$ users; runs $\mathcal{A}_2$ on the replies, which on good setup gives an accepted secret key of user $j$; and, by (K3), signs a fixed message for the ring of user $j$, the first $t - 1$ corrupted users, which exist as $n^\star \ge t$, and the $N - t$ reserved users. This ring has exactly $t - 1$ corrupted positions and no signing query was made, so the output is fresh and $W[\mathcal{A}]$ wins with probability at least $1 - \delta$. Let $\Gamma$ run $D$ and, in the $\ell$-th run of the adversary, map $D$'s registry to the input of $\mathcal{A}_1$, play the corruption dialogue with $D$ to form the input of $\mathcal{A}_2$, and complete the signature itself, routing its oracle queries to $D$; malformed inputs and replies get the same fixed default treatment in $W$ and in $\Gamma$. With all tapes fixed, $\Gamma^{\mathcal{A}}$ and $D^{W[\mathcal{A}]}$ then take the same steps on every history, also on registries without witnesses. So $\Gamma$ is one machine, independent of $\mathcal{A}$, with $\textsf{Adv}_{\textsf{NIC}}(\Gamma^{\mathcal{A}}) \ge \epsilon_D$ and running time at most $T_\Gamma + rT_{\mathcal{A}}$ for every such $\mathcal{A}$ of running time $T_{\mathcal{A}}$, i.e., an $r$-simple $(T_\Gamma, n^\star, \epsilon_D, 1)$-reduction from $\textsf{NIC}$ to UF-SSA for $R_\Pi$~\cite[Def.~12, Fig.~4]{BJLS16}, and~\cite[Thm.~5]{BJLS16} gives $\mathcal{B}$.
\end{proof}

If $D$ has advantage at least $p/L - \nu$ against adversaries that win with probability $p$, the theorem gives $L \ge (1 - \delta)/(r/n^\star + \textsf{Adv}_{\textsf{NIC}}(\mathcal{B}) + \nu)$, hence $L = \Omega(n^\star/r)$ when $1 - \delta$ is bounded below and $\textsf{Adv}_{\textsf{NIC}}(\mathcal{B}) + \nu = O(r/n^\star)$, e.g.\ for polynomial $r$, $n^\star$ and running times under the assumption; the bound is vacuous for $r \ge n^\star$. For rings of size $t$ and $M - 1$ corruptions, $L$ is about $M/r$, as for $t = 1$, and the hidden subset method loses $M$ in this case (Proposition~\ref{prop:optimal subset} with $s = 1$ and $c = M - 1$); for rings that contain all users, $n^\star = t$ only. If the signing in (K3) fails with probability at most $\delta_1$ on good histories, the same proof works with $1 - \delta$ replaced by $(1 - \delta)(1 - \delta_1)$.

{\em Scope.} The theorem concerns classical reductions that run the adversary sequentially, without rewinding a partial run, simulate all oracles classically, and guarantee their advantage for all adversaries, also inefficient ones; quantum reductions, in particular QROM reductions, concurrent runs and rewinding are not covered. The pairing instantiation of~\cite{TRScompanion} satisfies (K1)--(K3): $\textsf{pk} = (g_1^s, g_2^s)$ determines $s$, which one exponentiation checks, so the identity re-randomizes; keys are distinct except with negligible probability; and the $t$ signers raise their instances to their exponents, which is deterministic, bounded and always succeeds. Its claim of a loss at every threshold therefore rests on Theorem~\ref{thm:BJLS threshold}.

\topic{Unique gadget trapdoors.} With $\textsf{SKCheck}$ as in Sect.~\ref{sec:Active}, Lemma~\ref{lem:unique trapdoor} shows that a gadget key has at most one accepted trapdoor except with probability $2^{-nd}$, and its hypothesis holds for the two-prime moduli of Sect.~\ref{sec:Parameters} whose prime factors exceed $4\tau^2d$. Condition~(K1), however, asks the re-randomization to map {\em every} witness of {\em every} statement to a uniform one, so we state the corollary for the relation restricted to the keys on which uniqueness holds.

\begin{corollary}[The loss is necessary for {$\textsf{TRS}[\Lambda]$}]\label{cor:scheme lower bound}
Let $\textsf{TRS}[\Lambda]$ use computational keys whose parameters satisfy the hypothesis of Lemma~\ref{lem:unique trapdoor}, let signing abort after $L$ rejections per position, and let $R_\Pi^{\textsf{u}}$ be the relation $R_\Pi$ with its statements restricted to the keys $\hat{\vec{A}}$ for which $\Lambda^\perp(\hat{\vec{A}})$ has no nonzero vector of $\infty$-norm at most $2\tau$. Then (K1)--(K3) hold for $R_\Pi^{\textsf{u}}$ with $\delta_{\textsf{u}} := \delta_{\textsf{setup}} + n^\star 2^{-nd}$ in place of $\delta$ and $\delta_1 \le N2^{-L}$, so Theorem~\ref{thm:BJLS threshold} applies: against adversaries of unbounded running time, every classical $r$-simple reduction from a non-interactive assumption to $t$-unforgeability with adaptive corruptions has $\epsilon_D \le r/n^\star + \textsf{Adv}_{\textsf{NIC}}(\mathcal{B})$. For rings of size $t$ with $c = M - 1$ corruptions, $n^\star = M$ and the loss is $\Omega(M/r)$, which the hidden subset of Proposition~\ref{prop:optimal subset} attains up to the factor $r$.
\end{corollary}

\begin{proof}
(K1): $\textsf{SKCheck}$ is a matrix product and a singular-value bound, and by Lemma~\ref{lem:unique trapdoor} every statement of $R_\Pi^{\textsf{u}}$ has exactly one witness, so the identity maps every witness to the uniform one. The restriction is needed: on a key for which $\Lambda^\perp(\hat{\vec{A}})$ has a short vector, two accepted trapdoors can coexist and the identity does not re-randomize, and conditioning $\textsf{KeyGen}$ would leave such keys among the statements of $R_\Pi$. (K2): honest keys are good and pairwise distinct except with probability $\delta_{\textsf{setup}}$, they lie in the statement set of $R_\Pi^{\textsf{u}}$ except with probability $n^\star 2^{-nd}$ by Lemma~\ref{lem:unique trapdoor}, and $\textsf{KeyGen}$ conditioned on that set is the draw of the game. (K3): $t$ accepted trapdoors sign the fixed message in one round, since $\Sim$ needs no secret at the other $N - t$ positions and the preimage sampler of Sect.~\ref{sec:Preliminaries} is valid for every accepted trapdoor, as its width is chosen for the bound $s_1^{\max}$; capping the rejection loops at $L$ makes the time bounded and costs $\delta_1$.
\end{proof}

The promise is not known to be efficiently decidable, as deciding it is a short-vector problem for $\Lambda^\perp(\hat{\vec{A}})$; so $R_\Pi^{\textsf{u}}$ is decided in time $T_{\textsf{chk}}$ only under the promise, and the impossibility holds for the scheme whose keys carry it, not for $\textsf{SKCheck}$ as implemented. For the parameters of Sect.~\ref{sec:Parameters}, the Gaussian heuristic leaves no room for a second trapdoor, and forcing the provable hypothesis of Lemma~\ref{lem:unique trapdoor} raises the per-member signature size by at most $25\%$ for $t \le 16$ (Appendix~\ref{app:Implementation}).

\endgroup

\section{Optimal Rescaling: Computations}\label{app:units}

\begingroup\emergencystretch=2em
\topic{Method.} By Theorem~\ref{thm:minkowski}, the best cancellation for a position set $C'$ is $\nu\,p_{C'}(x_i)$ for a shortest nonzero $\nu \in \mathfrak{g}_{C'}^{-1}$ in the norm $\max_k|\sigma_k(\nu)|G_k(C')$. For $d = 64$ and all $128$ monomial nodes, we write $\nu = w/(1 - \zeta)^e$ with $w \in \mathcal{R}$, embed $w$ by the weighted canonical embedding, computed in high precision because the weights span more than $2^{100}$, and reduce with LLL and BKZ with block sizes $10$, $20$ and $24$ in fpylll; among the reduced vectors, sums and differences of the ten shortest, and $\nu = 1$, we keep the one with the smallest weighted maximum, evaluated exactly. These are upper bounds on the optimum; $\Gamma_{\textsf{LB}}(C')$ is a lower bound when $q \ge 4P^2$. We search position sets that maximize $\Gamma_{\textsf{LB}}$ by simulated annealing (three runs per $t$), and take the clustered set $C' = \{0, \ldots, t - 2\}$ and three random sets per $t$. Table~\ref{tab:rescaling} shows the results.

\begin{table}[t]
\centering
\caption{Loss of cancellation-based reductions for monomial nodes, $d = 64$, $N = 128$, in bits ($\log_2$). ``Unscaled'' and ``best $\nu$'' on the clustered set $\{0, \ldots, t-2\}$; ``$\Gamma_{\textsf{LB}}$'' is the largest value our search found, with the best $\nu$ found on that set; the last column is the bound of Corollary~\ref{cor:optimal monomial} for {\em all} position sets. Except the last column, these are search results, not certified worst cases.}\label{tab:rescaling}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{ccccccc}
\toprule
 & & \multicolumn{2}{c}{clustered set} & \multicolumn{2}{c}{largest $\Gamma_{\textsf{LB}}$ found} & all sets \\
$t$ & $t - 1$ & unscaled & best $\nu$ & $\Gamma_{\textsf{LB}}$ & best $\nu$ & Cor.~\ref{cor:optimal monomial} \\
\midrule
$4$ & $3$ & $3.0$ & $2.6$ & $2.4$ & $2.4$ & $5.2$ \\
$8$ & $7$ & $7.0$ & $4.7$ & $4.3$ & $5.6$ & $7.8$ \\
$12$ & $11$ & $11.0$ & $5.4$ & $5.7$ & $8.0$ & $10.3$ \\
$16$ & $15$ & $14.9$ & $6.4$ & $7.1$ & $8.9$ & $12.7$ \\
$24$ & $23$ & $22.6$ & $6.6$ & $9.2$ & $11.5$ & $17.3$ \\
$32$ & $31$ & $29.9$ & $7.0$ & $10.6$ & $12.8$ & $21.9$ \\
\bottomrule
\end{tabular}
\end{table}

\topic{Observations.} First, on all $30$ position sets the best $\nu$ found lies between $\Gamma_{\textsf{LB}}$ and $\sqrt{2d/\pi}\,\Gamma_{\textsf{LB}}$, as Theorem~\ref{thm:minkowski} predicts, and it is at most $2.3$ bits above $\Gamma_{\textsf{LB}}$, against $2.7$ bits for the factor $\sqrt{2d/\pi}$; so $\Gamma_{\textsf{LB}}$ predicts the optimal loss within a few bits. Second, the clustered sets, which make the unscaled loss close to $2^{t-1}$, are the easiest after rescaling: $2^{7.0}$ instead of $2^{29.9}$ for $t = 32$. Restricting $\nu$ to a cyclotomic unit times a power of $1 - \zeta$, a mixed-integer search found the same value $43.3 \approx 2^{5.4}$ on the clustered set for $t = 12$, but $29.7 \approx 2^{4.9}$ for $t = 8$, where the whole ideal gives $2^{4.7}$. Third, the hardest sets are spread out, and on them the best loss we found is $2^{0.6(t-1)}$ to $2^{0.8(t-1)}$ for $8 \le t \le 16$ and grows more slowly afterwards ($2^{12.8}$ for $t = 32$), well below $2^{t-1}$ and below the bound of Corollary~\ref{cor:optimal monomial}, which certifies $2^{(t-1)/2 + O(\sqrt{t})}$ up to $\sqrt{2d/\pi}$ and beats $2^{t-1}$ from $t = 12$ on. The largest $\Gamma_{\textsf{LB}}$ found is close to the ceiling of Proposition~\ref{prop:ceiling} for small $t$ and drops below it as $t$ grows with $d$ fixed, which suggests that the worst position sets need $\log d$ of order $t$. Each reduction took a few seconds in dimension $64$; for $d = 256$, finding the best $\nu$ after the forgery is a reduction in dimension $256$, which is practical, but without a guarantee of reaching the optimum.
\endgroup

\section{Compact Keys: A Key-less Forgery and a Systematic Study}\label{sec:Compact keys}

\begingroup\emergencystretch=2em
Lattice signatures often use keys with a public identity block, such as the Hermite normal form $\vec{A} = [\vec{I}_n | \vec{A}']$~\cite{MP12} or NTRU keys $\vec{A} = [1 | h]$ as in Falcon~\cite{FoHoKi17}, because they halve the key size and let the signature omit one part of the preimage. Theorem~\ref{thm:QROM} needs keys without such a block, and we show that this is necessary. With approximate trapdoors, the block becomes useful again: its coordinates can join the error instead of the signature (Sect.~\ref{sec:Approx}), and the forger below then has nothing to work with. Gandalf~\cite{GJK24}, a ring signature of the form of Construction~\ref{cons:TRS} with $t = 1$ and keys $[1 | h_i]$, is not affected for the same reason: its signature holds only the $u_i$, and the verifier recomputes a single $v := H(\textsf{msg}, R) - \sum_i h_iu_i$ for the whole ring and bounds the norm of $(u_1, \ldots, u_N, v)$, so there is one identity component, not $N$, over which to spread the hash value.

\begin{proposition}[Key-less forgery with identity-block keys]\label{prop:Identity block attack}
Consider $\textsf{TRS}[\Lambda]$ over $\mathbb{Z}_q$ with any constraint matrix $\Lambda \in \mathbb{Z}_q^{t \times N}$ and keys $\vec{A}_i = [\vec{I}_n | \vec{A}'_i]$. Let $L_\Lambda := \{\vec{a} \in \mathbb{Z}^N: \Lambda\vec{a} \equiv \vec{0} \pmod q\}$. If, for uniform $\vec{y} \in \mathbb{Z}_q^t$, one can find $\vec{a} \in \mathbb{Z}^N$ with $\Lambda\vec{a} \equiv \vec{y}$ such that, over $n$ independent targets, the $N$ resulting vectors $\vec{a}^{(i)} \in \mathbb{Z}^n$ (one per position) all have norm at most $\beta$, then signatures can be forged on every message and every ring of such keys, without any secret key.
\end{proposition}

\begin{proof}
The forger computes $\vec{z} = H(\textsf{msg}, R, \textsf{salt})$, views it as $n$ targets in $\mathbb{Z}_q^t$, one per coordinate, solves each, and sets $\vec{x}_i := (\vec{a}^{(i)}, \vec{0})$, so that $\vec{A}_i\vec{x}_i = \vec{a}^{(i)}$ and $\Lambda(\vec{A}_i\vec{x}_i)_i = \vec{z}$.
\end{proof}

In each coordinate, the solutions form a coset of $L_\Lambda$, a lattice of dimension $N$ and determinant $q^t$; the forger reduces a basis of $L_\Lambda$ once and decodes each coordinate with Babai's nearest-plane algorithm. For NTRU keys, $n$ is the ring degree. The attack depends only on $q$, $n$, $\beta$ and the shape of $L_\Lambda$; the same attack applies to keys that share {\em any} common block, as the identity is then replaced by preimages under that block.

{\em Systematic study.} We ran the attack for the Falcon-512 and Falcon-1024 parameters ($q = 12289$, $n = 512$ and $1024$, $\lfloor\beta^2\rfloor = 34\,034\,726$ and $70\,265\,242$), for $t \in \{1, 2, 3, 4\}$ and three constraint matrices (details in Appendix~\ref{app:Compact}): Lagrange coefficients for random nodes and anchors in $\mathbb{Z}_q$, drawn afresh for every trial; Lagrange coefficients for the nodes $1, \ldots, N$ and anchors $N + 1, \ldots, N + t$; and the Vandermonde matrix on the nodes $1, \ldots, N$. Ring sizes went up to $16$, $24$ and $64$, respectively, with $20$ independent hash targets per setting. The forger reduces $L_\Lambda$ with BKZ (block size $\min\{N, 20\}$, using fpylll~\cite{fpylll}) and decodes with Babai's algorithm; a trial succeeds if all $N$ forged vectors meet the bound, and every forged vector was checked against the constraints.

{\em Results.} Table~\ref{tab:attack} lists the smallest tested $N$ at which at least half of the trials succeeded, and Fig.~\ref{fig:attack} shows the largest squared norm against $N$ for Falcon-512. At the threshold, between $65\%$ and $100\%$ of the trials succeeded, and at every larger tested $N$ all of them did. An LLL-reduced basis gave the same thresholds on the ring sizes that both runs tested. A better decoder would not change the picture. On samples of coordinates, exact closest vectors, found by enumeration, had squared norms at most $9\%$ (Lagrange matrices) and $0.2\%$ (Vandermonde, $12 \le N \le 16$) below those of Babai's algorithm, and for every threshold of Table~\ref{tab:attack}, the median at the next smaller tested ring size stays above the bound even after division by this gap (closest case: $1.009$ times the bound).

\begin{table}[t]
\centering
\caption{Smallest tested ring size $N$ at which the key-less forgery of Proposition~\ref{prop:Identity block attack} succeeds in at least half of $20$ trials (BKZ and Babai's nearest-plane algorithm, Falcon parameters). Tested ring sizes: $\{2, \ldots, 6, 8, 12, 16\}$ (Lagrange, random nodes), $\{3, \ldots, 8, 12, 16, 24\}$ (Lagrange, nodes $1, \ldots, N$) and $\{8, 10, \ldots, 16, 24, 32, 48, 64\}$ (Vandermonde), with $N > t$.}\label{tab:attack}
\begin{tabular}{llcccc}
\toprule
Parameters & Constraint matrix & $t = 1$ & $t = 2$ & $t = 3$ & $t = 4$ \\
\midrule
Falcon-512 & Lagrange, random nodes & $2$ & $3$ & $5$ & $6$ \\
 & Lagrange, nodes $1, \ldots, N$ & $5$ & $6$ & $6$ & $7$ \\
 & Vandermonde & $14$ & $15$ & $16$ & $16$ \\
\midrule
Falcon-1024 & Lagrange, random nodes & $2$ & $3$ & $5$ & $6$ \\
 & Lagrange, nodes $1, \ldots, N$ & $5$ & $6$ & $6$ & $7$ \\
 & Vandermonde & $14$ & $15$ & $15$ & $16$ \\
\bottomrule
\end{tabular}
\end{table}

\endgroup

\section{Smaller Signatures from Approximate Trapdoors}\label{sec:Approx}

\begingroup\emergencystretch=2em
Chen, Genise and Mukherjee~\cite{CGM19} drop the lowest gadget digits from the key, so that signers invert only up to a short error. In our scheme the errors of the $t$ signers would show up in the residue $\vec{z} - \Lambda(\vec{A}_i\vec{x}_i)_i$ and reveal the signer set. We therefore give {\em every} position an error of the same law, and we derive the approximate sampler from an exact one, so that the proofs of Sects.~\ref{sec:Scheme} and~\ref{sec:QROM} carry over. Two further steps make the error cheap. The verification bounds the Euclidean norm of each entry of the residue, which is what the reduction needs. And keys in Hermite normal form, which Sect.~\ref{sec:Compact keys} rules out, become usable: their identity block joins the error, and the signature loses $n$ of its $m$ columns per position. For $t = 1$ and NTRU keys, a single identity component for the whole ring is the design of Gandalf~\cite{GJK24}; here it comes with approximate gadget trapdoors, any $t$, and a Euclidean bound on each entry of the residue.

\topic{Approximate gadget keys.} Fix $0 \le k_0 < k$, let $\vec{g}_0 = (1, b, \ldots, b^{k_0-1})$, $\vec{f} = (b^{k_0}, \ldots, b^{k-1})$, $\vec{G}_0 = \vec{I}_n \otimes \vec{g}_0$ and $\vec{F} = \vec{I}_n \otimes \vec{f}$. Key generation outputs $\vec{A} = [\hat{\vec{A}} \,|\, \vec{F} - \hat{\vec{A}}\vec{T}] \in \mathcal{R}_q^{n \times m}$, with $\hat{\vec{A}}$ and $\vec{T} \in \mathcal{R}^{\bar{m} \times n(k-k_0)}$ as in Sect.~\ref{sec:Preliminaries}, so that $m = \bar{m} + n(k - k_0)$; for $k_0 = 0$ these are the keys of Sect.~\ref{sec:Preliminaries}. The {\em extended key} $\vec{A}^+ := [\vec{A} \,|\, \vec{G}_0] \in \mathcal{R}_q^{n \times (m + nk_0)}$ satisfies
$$\vec{A}^+\vec{T}^+ = [\vec{F} \,|\, \vec{G}_0], \qquad \vec{T}^+ := \begin{pmatrix}\vec{T} & \vec{0} \\ \vec{I} & \vec{0} \\ \vec{0} & \vec{I}\end{pmatrix},$$
and $[\vec{F} \,|\, \vec{G}_0]$ is $\vec{G}$ with its columns reordered. So $\vec{A}^+$ is a gadget key with the exact trapdoor $[\vec{T} \,|\, \vec{0}]$, of largest singular value $s_1(\vec{T})$, whose last $nk_0$ columns are public and the same for all users. Let $s$ be as in Sect.~\ref{sec:Preliminaries}, now with $\vec{T}$ of width $n(k - k_0)$, let $s_0 \ge \sqrt{1 + b^{-2}}\,s_{\vec{G}}$ and $\Sigma := \textsf{diag}(s^2\vec{I}_{md}, s_0^2\vec{I}_{nk_0d})$. Then
$$\Sigma - s_{\vec{G}}^2\vec{T}^+\vec{T}^{+*} = \textsf{diag}\Big(s^2\vec{I} - s_{\vec{G}}^2\tbinom{\vec{T}}{\vec{I}}\tbinom{\vec{T}}{\vec{I}}^*,\ (s_0^2 - s_{\vec{G}}^2)\vec{I}\Big) \succeq \eta^2\vec{I},$$
so $\texttt{SamplePre}$ for $\vec{A}^+$ with this perturbation covariance~\cite{MP12,Pei10,GM18} outputs $(\vec{x}, \vec{y})$ with $\vec{A}\vec{x} + \vec{G}_0\vec{y} = u$ whose probabilities are within a factor $1 \pm \epsilon_{\textsf{pre}}$ of those of $D_{\Lambda^\perp_u(\vec{A}^+), \sqrt{\Sigma}}$, by Lemma~\ref{lem:sampler ratio}, whose conditions hold blockwise. In it, the high digits of a gadget preimage go through $\binom{\vec{T}}{\vec{I}}$ into $\vec{x}$, and the low digits, with a small perturbation of their own, form $\vec{y}$; so $(\vec{x}, \vec{y})$ is a lattice Gaussian, and the analysis reduces to exact sampling for $\vec{A}^+$. The signature keeps $\vec{x}$, and $\vec{e} := \vec{G}_0\vec{y}$ is the error, of width $s_0\|\vec{g}_0\|$ with $s_0 \approx s_{\vec{G}}$, as with the sampler of~\cite{CGM19}. The extended key is a device for the proof, not a new trapdoor.

{\em Absorbed identity.} Let the seeded block be in Hermite normal form, $\hat{\vec{A}} = [\vec{I}_n \,|\, \bar{\vec{A}}]$ with uniform $\bar{\vec{A}} \in \mathcal{R}_q^{n \times (\bar{m} - n)}$. The key is then $[\vec{I}_n \,|\, \vec{A}_\circ]$ with $\vec{A}_\circ := [\bar{\vec{A}} \,|\, \vec{F} - \hat{\vec{A}}\vec{T}]$; its extended key $\vec{A}^+$ is that of this full key, and the sampler returns $(\vec{x}_{\mathrm{id}}, \vec{x}_\circ, \vec{y})$ with $\vec{x}_{\mathrm{id}} + \vec{A}_\circ\vec{x}_\circ + \vec{G}_0\vec{y} = u$. We publish only $\vec{A}_\circ$, and the signature keeps only $\vec{x}_\circ$: the identity coordinates join the error.

To treat both cases at once, let $\vec{x}$ be the part of a preimage that the signature keeps and $\vec{y}$ the part that it drops, so that $u = \vec{A}\vec{x} + \vec{E}\vec{y}$ for the published key $\vec{A}$, with $m'$ columns, and an {\em error matrix} $\vec{E}$:
\begin{itemize}
    \item without absorbed identity, $m' = m$, $\vec{E} = \vec{G}_0$, and the error $\vec{e} := \vec{E}\vec{y}$ has coefficients of parameter $s_e := s_0\|\vec{g}_0\|$;
    \item with it, $\vec{x} = \vec{x}_\circ$, $\vec{y} = (\vec{x}_{\mathrm{id}}, \vec{y})$, $\vec{A} = \vec{A}_\circ$, $m' = m - n$, $\vec{E} = [\vec{I}_n \,|\, \vec{G}_0]$ and $s_e := (s^2 + s_0^2\|\vec{g}_0\|^2)^{1/2}$.
\end{itemize}
The dropped part has parameter $\sqrt{\Sigma_{\vec{E}}}$, with $\Sigma_{\vec{E}} := s_0^2\vec{I}$, respectively $\textsf{diag}(s^2\vec{I}, s_0^2\vec{I})$. The end of this section explains why the identity block is harmless here. Let $\beta := \kappa\sigma\sqrt{m'd}$, with $\kappa$ as in Sect.~\ref{sec:Preliminaries} for dimension $m'd$, and
\begin{itemize}
    \item $\TProve_0(\vec{T}, u)$: repeat $(\vec{x}, \vec{y}) \leftarrow \texttt{SamplePre}$ until $\|\vec{x}\| \le \beta$; output $(\vec{x}, \vec{y})$;
    \item $\Sim_0(\vec{A})$: repeat $\vec{x} \leftarrow D_{\mathbb{Z}^{m'd}, s}$ until $\|\vec{x}\| \le \beta$, draw $\vec{y} \leftarrow D_{\mathbb{Z}^{n_{\vec{E}}d}, \sqrt{\Sigma_{\vec{E}}}}$, where $n_{\vec{E}}$ is the number of columns of $\vec{E}$, and output $(\vec{A}\vec{x} + \vec{E}\vec{y}, \vec{x}, \vec{y})$.
\end{itemize}
A key is {\em good} if the conditions of Sect.~\ref{sec:Preliminaries} hold for these algorithms, with the min-entropy condition replaced by the average one below. Lemma~\ref{lem:smooth check} does not apply to $\vec{A}$ itself, as $\vec{F}$ only reaches $b^{k_0}\mathcal{R}_q^n$, but it applies to $\vec{A}^+$. Scaling the last $nk_0d$ coordinates by $s/s_0$ turns $\Sigma$ into $s^2\vec{I}$ and $\vec{T}^+$ into a matrix of norm at most $\max\{\sqrt{s_1(\vec{T})^2 + 1},\, s/s_0\}$; so with $\Gamma$ replaced by $\sqrt{b^2+1}\max\{\sqrt{s_1(\vec{T})^2+1},\, s/s_0\}$, we have $s/\Gamma \ge \eta$ again, and Proposition~\ref{prop:sampling}, applied to $\vec{A}^+$, gives simulatability and an image of $\Sim_0$ within $\epsilon_{\textsf{reg}}$ of uniform. For the min-entropy, we average over the image: as $\vec{y}$ is independent of $\vec{x}$, the average min-entropy of $\vec{x}$ given $u = \vec{A}\vec{x} + \vec{E}\vec{y}$ is at least that given $(\vec{A}\vec{x}, \vec{y})$, hence at least $H_\infty(\vec{x}) - nd\log_2 q \ge m'd\log_2 s - nd\log_2 q + \log_2(1 - \omega)$, with $\omega$ as in Appendix~\ref{app:Sampling}, since every value of $\vec{x}$ has probability at most $s^{-m'd}/(1 - \omega)$; this exceeds $m'd$ for all rows of Table~\ref{tab:approx}.

\begin{cons}[{Approximate trapdoors $\textsf{TRS}_0[\Lambda]$}]\label{cons:approx}
Let $\Lambda$ be the Vandermonde matrices on monomial nodes, with $N_{\max} \le 2d$, let $0 < \epsilon_E < 1$ and $L \ge 1$, and for $t \le N \le N_{\max}$ and $0 < \epsilon' < 1$ let
$$E_N(\epsilon') := \kappa_{\epsilon'}\,s_e\sqrt{N}\sqrt{nd/(2\pi)}, \qquad E_N := E_N(\epsilon_E),$$
where $\kappa_{\epsilon'} > 1$ is the smallest number with $t\,(\kappa_{\epsilon'}^2e^{1-\kappa_{\epsilon'}^2})^{nd/2} \le \epsilon'$. Keys are approximate gadget keys, with or without absorbed identity. Signing is as in Construction~\ref{cons:TRS}, with $\Sim_0$ in place of $\Sim$ and $\TProve_0$ in place of $\TProve$; the signers return only $\vec{x}_i$, and the leader computes the {\em residue} $\vec{r} = (\vec{r}_1, \ldots, \vec{r}_t) := \vec{z} - \Lambda(\vec{A}_i\vec{x}_i)_i$, with coefficients reduced into $(-q/2, q/2]$. If $\|\vec{r}_k\| > E_N$ for some $k$, the signers start again with a fresh salt, at most $L$ attempts in all, and the leader outputs $\sigma = (\textsf{salt}, \vec{x}_1, \ldots, \vec{x}_N)$ from the first attempt whose residue passes. $\textsf{Verify}$ accepts iff the keys are pairwise distinct, $\|\vec{x}_i\| \le \beta$ for all $i$, and the residue of $\sigma$ satisfies $\|\vec{r}_k\| \le E_N$ for all $k \in \llbracket t \rrbracket$.
\end{cons}

An honest residue is $\vec{r} = \Lambda(\vec{E}\vec{y}_i)_i$, which does not depend on the keys. Multiplication by a monomial permutes coefficients up to sign, so the $nd$ coefficients of an entry $\vec{r}_k$ are independent, and each is a signed sum of one coefficient of each $\vec{E}\vec{y}_i$, hence subgaussian with parameter $s_e\sqrt{N}$~\cite[Lemma~2.8]{MP12}. For a vector $\vec{v}$ of $D$ independent coordinates that are $\delta$-subgaussian with parameter $s'$, $\Pr[\|\vec{v}\| > \kappa s'\sqrt{D/(2\pi)}] \le e^{\delta D}(\kappa^2e^{1-\kappa^2})^{D/2}$: average $e^{\sqrt{2\theta}gv}$ over a standard normal $g$ to get $E[e^{\theta v^2}] \le e^\delta(1 - \theta s'^2/\pi)^{-1/2}$, and apply Markov's inequality with $\theta := \pi(1 - \kappa^{-2})/s'^2$. Here $e^{\delta nd} < 1 + 2^{-250}$, so a union bound over the $t$ entries gives $\|\vec{r}_k\| > E_N(\epsilon')$ for some $k$ with probability at most $\epsilon'$, up to this factor.

The two tails play different roles. $\epsilon_E$ is a completeness parameter: a failed check only costs another attempt, and the proof pays for it only through $L$. The proof also needs the residues of the {\em reduction's} records to be small, and there the tail must be as small as the sampling errors. We take $\epsilon_E = 2^{-32}$, $L = 7$ and $\epsilon' = 2^{-280}$. As the norm of $nd$ coefficients concentrates, $E_N(\epsilon')/E_N = \kappa_{\epsilon'}/\kappa_{\epsilon_E}$ is only between $1.14$ and $1.25$ in the rows of Table~\ref{tab:approx}.

\begin{theorem}[Approximate trapdoors]\label{thm:approx}
Let $\epsilon$ be the simulation error of $\TProve_0$ and $\Sim_0$, $e_j$ as in Sect.~\ref{sec:Preliminaries}, and $p_N := \epsilon_E + e_N$.
\begin{enumerate}
    \item For good keys, signing fails with probability at most $p_N^L$; otherwise its output verifies.
    \item Lemma~\ref{lem:close to ideal} holds for each attempt, and Theorem~\ref{thm:anonymity} holds for $\textsf{TRS}_0[\Lambda]$ with its bound multiplied by $2/(1 - p_N)$ and $p_N^L$ added.
    \item Theorem~\ref{thm:QROM} holds for $\textsf{TRS}_0[\Lambda]$ with $\textsf{MSIS}_{n, Q_Km, q, \beta'}$ replaced by $\textsf{MSIS}$ for $[\vec{I}_n \,|\, \vec{M}]$ with uniform $\vec{M} \in \mathcal{R}_q^{n \times Q_Km'}$ and norm bound
    $$\beta'_0 := 2^{t-1}\max_N\sqrt{\big(E_N + E_N(\epsilon')\big)^2 + 4\beta^2(N - t + 1)},$$
    with $D_0 := 2Q_H + LQ_S + 1$ in Lemma~\ref{lem:records} and the terms $Q_Sp_{N_{\max}}^L + \Xi(\epsilon')$ added. The advantage against this $\textsf{MSIS}$ is at most $\textsf{Adv}^{\textsf{MSIS}}_{n, n + Q_Km', q, \beta'_0} + \epsilon_{\textsf{inv}}$, where $\epsilon_{\textsf{inv}} \le \sum_{\mathfrak{p}}1/(\textsf{N}(\mathfrak{p}) - 1)$, over the maximal ideals $\mathfrak{p} \supseteq q\mathcal{R}$, bounds the probability that a uniform $n \times n$ matrix over $\mathcal{R}_q$ is singular.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)~An attempt uses a fresh salt, hence a fresh uniform $\vec{z}$, so its forced instances are uniform and independent of its simulated positions, and by simulatability its $N$ triples are within $e_N$ of independent outputs of $\Sim_0$, whose residue exceeds $E_N$ with probability at most $\epsilon_E$. Attempts are independent, so all $L$ fail with probability at most $p_N^L$. (2)~The proofs of Lemma~\ref{lem:close to ideal} and Theorem~\ref{thm:anonymity} use only Lemma~\ref{lem:Unique completion} and simulatability, and go through for one attempt with pairs $(u_i, \vec{x}_i)$ replaced by triples $(u_i, \vec{x}_i, \vec{y}_i)$. Unless signing fails, the output is one attempt conditioned on its residue passing, an event of the released signature and the hash value of probability at least $1 - p_N$ under either quorum; conditioning two distributions on a common event of probability at least $1 - p$ multiplies their statistical distance by at most $2/(1 - p)$.

(3)~We follow the proof of Theorem~\ref{thm:QROM}, with records that hold triples. In $\textsf{G}_2$, the signing oracle, after choosing a fresh salt, returns the vectors of the record there if its residue passes, and otherwise tries another fresh salt, at most $L$ times, as honest signers do. It reads at most $L$ records per query, whence the new $D_0$, and its failure costs at most $Q_Sp_{N_{\max}}^L$. $\mathcal{T}'$ uses $\Sim_0$ at all positions of supported rings, with $\vec{z} = \Lambda(\hat{u}_i)_i$ and $\hat{u}_i = \vec{A}_i\hat{\vec{x}}_i + \vec{E}\hat{\vec{y}}_i$; at the positions where a record of $\mathcal{T}'$ has no $\Sim_0$ output, it also holds an independent $\hat{\vec{y}}_i$, drawn as in $\Sim_0$, which nothing reads before the extraction. The hops up to $\textsf{G}_3$ hold with the same bounds, as they use only Lemma~\ref{lem:Unique completion}, simulatability and the near-uniform images. Let $\hat{\vec{r}} := \Lambda(\vec{E}\hat{\vec{y}}_i)_i$ be the residue of a record. In $\textsf{G}'_3$, every record of $\mathcal{T}'$ is drawn conditioned on $\|\hat{\vec{r}}_k\| \le E_N(\epsilon')$ for all $k$; as $\hat{\vec{r}}$ does not depend on the keys, this changes each record by at most $\epsilon'$ in statistical distance, and by Lemma~\ref{lem:records} the winning probability by at most $\Xi(\epsilon')$.

For the extraction, let $C'$ and $\vec{\mu}$ be as in Theorem~\ref{thm:QROM}, with $\vec{c}$ the coefficient vector of $p_{C'}$, and let $\vec{r}^*$ be the residue of the forgery, so that $\|\vec{r}^*_k\| \le E_{N^*}$ for all $k$. From $\vec{z} = \Lambda\hat{\vec{u}}$ and $\Lambda(\vec{A}_i\vec{x}^*_i)_i = \vec{z} - \vec{r}^*$, multiplication by $\vec{c}^{\top}$, which cancels the positions in $C'$, gives
$$\sum_{i \notin C'}\mu_i\vec{A}_i\vec{v}_i \equiv \vec{\delta} := \sum_{i \notin C'}\mu_i\vec{E}\hat{\vec{y}}_i - \vec{c}^{\top}\vec{r}^* \pmod q, \qquad \vec{v}_i := \vec{x}^*_i - \hat{\vec{x}}_i,$$
so $\vec{w} := (-\vec{\delta}, (\mu_i\vec{v}_i)_{i \notin C'})$ is a solution for $[\vec{I}_n \,|\, \vec{M}]$ when the blocks of $\vec{M}$ are the uncorrupted honest keys. The entries $c_k$ of $\vec{c}$ are elementary symmetric functions of $t - 1$ monomials, so $\opn{c_k} \le \binom{t-1}{k-1}$ and, for every $\vec{r}$, $\|\vec{c}^{\top}\vec{r}\| \le \sum_k\opn{c_k}\|\vec{r}_k\| \le 2^{t-1}\max_k\|\vec{r}_k\|$. In particular $\|\vec{c}^{\top}\vec{r}^*\| \le 2^{t-1}E_{N^*}$. For the first sum, $\vec{\mu} = \vec{c}^{\top}\Lambda$ vanishes on $C'$, so
$$\sum_{i \notin C'}\mu_i\vec{E}\hat{\vec{y}}_i = \sum_{i}\mu_i\vec{E}\hat{\vec{y}}_i = \vec{c}^{\top}\Lambda(\vec{E}\hat{\vec{y}}_i)_i = \vec{c}^{\top}\hat{\vec{r}},$$
the cancellation of the record's own residue, of norm at most $2^{t-1}E_{N^*}(\epsilon')$. With $\|\mu_i\vec{v}_i\| \le 2^{t-1}\cdot 2\beta$, we get $\|\vec{w}\| \le \beta'_0$. If some $\mu_i\vec{v}_i \ne \vec{0}$, then $\vec{w} \ne \vec{0}$; as $\hat{\vec{x}}_i$ enters the adversary's view only through $\hat{u}_i$, this fails with probability at most $2^{-m'd}$ by the average min-entropy bound above, which the conditioning on $\hat{\vec{y}}$ does not affect. Finally, for a uniform $[\vec{M}_0 \,|\, \vec{M}_1]$ with invertible $\vec{M}_0$, the matrix $[\vec{I} \,|\, \vec{M}_0^{-1}\vec{M}_1]$ has a uniform right block and the same solutions; $\vec{M}_0$ is invertible iff it is modulo every $\mathfrak{p}$, and an $n \times n$ matrix over a field with $Q$ elements is singular with probability $1 - \prod_{i=1}^{n}(1 - Q^{-i}) \le 1/(Q - 1)$.
\end{proof}

{\em Why the bound is small.} By the identity $\sum_i\mu_i\vec{E}\hat{\vec{y}}_i = \vec{c}^{\top}\hat{\vec{r}}$, the error that the reduction must absorb is the cancellation of the difference of two residues, each bounded by the verification or by the proof. Without it, the bound would grow linearly in $N$, as a sum of $N - t + 1$ errors bounded one by one. That the bounds are Euclidean matters as much. From $\|\vec{r}\|_\infty$ alone, the reduction could only infer $\|\vec{c}^{\top}\vec{r}\| \le 2^{t-1}\sqrt{nd}\,\|\vec{r}\|_\infty$, which is larger by a factor of about $\sqrt{2\ln(2tnd/\epsilon')}/\kappa_{\epsilon'}$: between $6.8$ and $7.8$ for $\epsilon_E$ and between $14$ and $17$ for $\epsilon'$ in the rows of Table~\ref{tab:approx}. With such a check, the error term would dominate $\beta'_0$ by up to $2.4$ bits in the best rows with $k_0 = 2$; with the Euclidean check, it is comparable to $2\beta\sqrt{N - t + 1}$ whenever $s_e$ is comparable to $s$.

{\em Why an absorbed identity block is harmless.} The forger of Proposition~\ref{prop:Identity block attack} uses the identity coordinates of all $N$ positions: $Nnd$ free coordinates against $tnd$ constraints. Absorbed into the error, these coordinates enter the verification only through the $t$ entries of the residue, which leaves nothing to choose without the keys; in the reduction, they become the identity block of the $\textsf{MSIS}$ instance $[\vec{I}_n \,|\, \vec{M}]$, which approximate trapdoors have anyway. With $\vec{T} = \binom{\vec{T}_1}{\vec{T}_2}$ and $\vec{T}_1 \in \mathcal{R}^{n \times n(k - k_0)}$, the published key $\vec{A}_\circ = [\bar{\vec{A}} \,|\, \vec{F} - \vec{T}_1 - \bar{\vec{A}}\vec{T}_2]$ is pseudorandom under $\textsf{MLWE}$ directly, as $\bar{\vec{A}}\vec{T}_2 + \vec{T}_1$ consists of $\textsf{MLWE}$ samples with secret rank $\bar{m} - n$. In both cases the keys are pseudorandom under the $\textsf{MLWE}$ assumption of Sect.~\ref{sec:Preliminaries}, and Lemma~\ref{lem:unique trapdoor} holds with $\vec{G}$ replaced by $\vec{F}$, with the same proof; for $\hat{\vec{A}} = [\vec{I}_n \,|\, \bar{\vec{A}}]$, a nonzero kernel vector has a nonzero entry outside the identity block.

\topic{Malicious co-signers.} The seed-based protocol of Sect.~\ref{sec:Active} combines with approximate trapdoors.

\begin{theorem}[Approximate trapdoors against malicious co-signers]\label{thm:approx plus}
Let $\textsf{TRS}_0^+[\Lambda]$ be $\textsf{TRS}^+[\Lambda]$ (Construction~\ref{cons:TRSplus}) with the keys, samplers and verification of Construction~\ref{cons:approx}, with or without absorbed identity: the simulated positions are triples of $\Sim_0$ computed on the tapes $H_1(\textsf{msg}, R, T, \textsf{seed}, j)$, a co-signer runs $\TProve_0$ on the tape $H_2(\textsf{ck}_i, \cdot)$ and returns $\vec{x}_i$, and the leader starts again with a fresh seed, at most $L$ attempts in all, while an entry of the residue exceeds $E_N$ in norm. Then Theorems~\ref{thm:active} and~\ref{thm:seeded keys} and Corollary~\ref{cor:regular keys} hold for $\textsf{TRS}_0^+[\Lambda]$ with $\textsf{MSIS}$ and its norm bound replaced as in Theorem~\ref{thm:approx}(3), and with the term $Q_{\textsf{rec}}\epsilon'$ added in part~1 of Theorem~\ref{thm:active} and $\Xi(\epsilon')$ in part~2 and in Theorem~\ref{thm:seeded keys}. Completeness holds as in Theorem~\ref{thm:approx}(1), and anonymity as in Theorem~\ref{thm:plus anonymity}, with the changes of Theorem~\ref{thm:approx}(2).
\end{theorem}

\begin{proof}
The proofs of Theorems~\ref{thm:active} and~\ref{thm:seeded keys} use records that hold the vectors of every position; here they hold triples, the co-signing oracle returns the $\vec{x}$-part of the co-signer's position, and the hops hold with the same bounds, by simulatability and the near-uniform images. Co-signers never see the residue, and an attempt that fails the check is, for an honest co-signer, a co-signing query like any other, so the retries of a leader, honest or not, add nothing to the proofs. The records cannot be conditioned on passing the residue check, as a malicious leader sees the residue of every record it queries. They need not be: as in Theorem~\ref{thm:approx}(3), we switch, before the extraction, to records whose residue is at most $E_N(\epsilon')$, giving each record an auxiliary $\hat{\vec{y}}_i$ at every position where it has none. This costs $\epsilon'$ per record, that is, $Q_{\textsf{rec}}\epsilon'$ with classical queries and $\Xi(\epsilon')$ with quantum ones. The extraction is then that of Theorem~\ref{thm:approx}(3). For Theorem~\ref{thm:seeded keys}, every key, also one chosen by the adversary, must map the simulated vectors to nearly uniform images. For an approximate key without absorbed identity, the image $\vec{A}\vec{x} + \vec{G}_0\vec{y}$ is the image $\vec{A}\vec{x}$ shifted by the independent $\vec{G}_0\vec{y}$, hence at least as close to uniform, and $\vec{A}\vec{x}$ is near-uniform when the seeded block $\hat{\vec{A}}$ is regular. So the condition on the seeded block is unchanged, and Corollary~\ref{cor:regular keys} and Theorem~\ref{thm:regularity} apply to it as they stand. With absorbed identity, the seeded block is $[\vec{I}_n \,|\, \bar{\vec{A}}]$ with $\bar{\vec{A}} := H_K(\textsf{sd})$, the image of the simulated vectors is that of $(\vec{x}_{\mathrm{id}}, \vec{x}_\circ)$ under the full key, and Theorem~\ref{thm:regularity} covers this block as it stands; it is surjective, and the public keys are pseudorandom under $\textsf{MLWE}$ with secret rank $\bar{m} - n \ge n$.
\end{proof}

\topic{Compact gadgets.} Yu, Jia and Wang~\cite{YJW23} replace the gadget by a square one, with an error that is a deterministic function of the target and uniform for a uniform target, and report hash-and-sign signatures at most $55\%$, and public keys at most $35\%$, of those with the approximate gadget of~\cite{CGM19}. In our scheme the forced instances are uniform, so their sampler might apply to the signers; the simulated positions would then need errors of the same law, and the extraction a bound on $\vec{c}^{\top}\vec{r}^*$ for that law. We leave this open; it is the most promising way to shrink the sizes further.

\topic{Parameters.} We search parameters for the rows of Table~\ref{tab:params} as in Sect.~\ref{sec:Parameters}, with absorbed identity, the Euclidean residue check, $\epsilon_E = 2^{-32}$, $L = 7$, $\epsilon' = 2^{-280}$, per-sample errors of $2^{-206}$ as in Sect.~\ref{sec:Parameters}, which leave room for the factor $2/(1 - p_N)$ and the $LQ_S$ reads of signing queries in Theorem~\ref{thm:approx}, $s_0 = 1.01\sqrt{s_{\vec{G}}^2 + \eta^2}$ (at least $\sqrt{1 + b^{-2}}\,s_{\vec{G}}$ for $b \ge 9$) and $k_0 \in \{0, 1, 2, 3\}$. We search the $241$ odd bases up to $600$ without prime factors $\pm 1$ modulo $16$, plus a few larger ones, and use $\beta'_0$ with $N = N_{\max}$ in place of $\beta'$. For $\textsf{TRS}_0^+$, we search the same bases for the smallest signature, with $k_0 = 2$, whose seeded block $[\vec{I}_n \,|\, \bar{\vec{A}}]$ Theorem~\ref{thm:regularity} proves regular, with $E_q(s)/\epsilon \le 2^{-280}$ for $\epsilon = 2^{-206}$; where the $\textsf{TRS}_0$ row qualifies, it is the answer. Table~\ref{tab:approx} shows the results.

Against the QROM rows of Table~\ref{tab:params}, signatures of $\textsf{TRS}_0$ shrink by $42\%$ to $54\%$ per member, to $7.1$ to $22.3$~KiB for $t \le 16$, and by $31\%$ at $(50, 100)$; public keys shrink by $30\%$ to $75\%$. Both steps contribute. With the keys of Sect.~\ref{sec:Preliminaries}, the Euclidean check alone makes signatures $8\%$ to $14\%$ smaller than a check of $\|\vec{r}\|_\infty$ at the same tails. Absorbing the identity block saves another $17\%$ to $25\%$ for $t \le 16$ and $11\%$ at $(50, 100)$, as it removes $n$ of the $n(2 + k - k_0)$ columns of a position at the price of a larger error. Dropping $k_0 = 2$ digits is best, except at $(1, 16)$, where $k_0 = 3$ is best although the error term then dominates $\beta'_0$ by $3$ bits. The bases that Theorem~\ref{thm:regularity} covers only with $c = \sqrt{1+\sqrt{2}}$ change the sizes by at most $0.3\%$. For $\textsf{TRS}_0^+$, protection against malicious co-signers costs nothing for $t \le 4$: the keys of $\textsf{TRS}_0$, with $\bar{m} = 2n$, are already regular, with $E_q(s)/\epsilon$ between $2^{-1773}$ and $2^{-807}$. At $(8, 64)$, $(8, 256)$ and $(16, 256)$, the best regular keys cost $0.1\%$, $3.9\%$ and $11.6\%$ more signature size. So $\textsf{TRS}_0^+$ signatures take $7.1$ to $24.9$~KiB per member for $t \le 16$, $38\%$ to $54\%$ less than the QROM$^+$ rows of Table~\ref{tab:params}. At $(50, 100)$, with the parameters of $\textsf{TRS}_0$, the seeded block would need $\bar{m} = 63$, which pushes the $\textsf{MSIS}$ bound past $q$; we did not search further there. Appendix~\ref{app:Implementation} reports tests of the approximate variant in our implementation.

\begin{table}[t]
\centering
\caption{Parameters for $128$-bit security (core-SVP) with approximate trapdoors, absorbed identity and the Euclidean residue check, for the tight QROM proofs of Theorem~\ref{thm:approx} ($\textsf{TRS}_0$, computational keys) and Theorem~\ref{thm:approx plus} ($\textsf{TRS}_0^+$, regular computational keys, malicious co-signers), over moduli without prime factors $\pm 1$ modulo $16$, with $\epsilon_E = 2^{-32}$, $L = 7$ and $\epsilon' = 2^{-280}$; $k_0$ is the number of dropped gadget digits, $\bar{m}$ the width of the seeded block $[\vec{I}_n \,|\, \bar{\vec{A}}]$ and $m' = m - n$ the number of columns per position. Sizes in KiB, as in Table~\ref{tab:params}; the last column gives the saving per member against the QROM row of Table~\ref{tab:params} for $\textsf{TRS}_0$ and against the QROM$^+$ row for $\textsf{TRS}_0^+$. A row marked $\textsf{TRS}_0^{(+)}$ serves both: its keys are regular by Theorem~\ref{thm:regularity}, and the QROM and QROM$^+$ rows coincide there.}\label{tab:approx}
\setlength{\tabcolsep}{1.5pt}\small
\begin{tabular}{llccccccccccc}
\toprule
$(t, N)$ & scheme & $k_0$ & $d$ & $n$ & $q$ & $\bar{m}/m'$ & $\sigma$ & bits & member & sig. & pk & saving \\
\midrule
$(1, 16)$ & $\textsf{TRS}_0^{(+)}$ & $3$ & $256$ & $5$ & $33^{5}$ & $10/15$ & $8411$ & $146/135$ & $7.1$ & $113$ & $39$ & $54\%$ \\
$(2, 16)$ & $\textsf{TRS}_0^{(+)}$ & $2$ & $256$ & $5$ & $73^{4}$ & $10/15$ & $18599$ & $149/138$ & $7.6$ & $122$ & $39$ & $54\%$ \\
$(4, 64)$ & $\textsf{TRS}_0^{(+)}$ & $2$ & $512$ & $3$ & $165^{4}$ & $6/9$ & $46076$ & $151/141$ & $9.9$ & $632$ & $33$ & $50\%$ \\
$(8, 64)$ & $\textsf{TRS}_0$ & $2$ & $256$ & $7$ & $567^{4}$ & $14/21$ & $171102$ & $138/132$ & $12.8$ & $816$ & $112$ & $50\%$ \\
 & $\textsf{TRS}_0^+$ & $2$ & $256$ & $7$ & $571^{4}$ & $14/21$ & $172309$ & $138/131$ & $12.8$ & $817$ & $112$ & $50\%$ \\
$(8, 256)$ & $\textsf{TRS}_0$ & $2$ & $256$ & $7$ & $115^{5}$ & $14/28$ & $38632$ & $152/143$ & $15.1$ & $3871$ & $157$ & $44\%$ \\
 & $\textsf{TRS}_0^+$ & $2$ & $256$ & $7$ & $117^{5}$ & $15/29$ & $39928$ & $152/143$ & $15.7$ & $4022$ & $158$ & $43\%$ \\
$(16, 256)$ & $\textsf{TRS}_0$ & $2$ & $512$ & $4$ & $143^{6}$ & $8/20$ & $55785$ & $134/128$ & $22.3$ & $5701$ & $172$ & $42\%$ \\
 & $\textsf{TRS}_0^+$ & $2$ & $256$ & $9$ & $583^{5}$ & $22/40$ & $232852$ & $143/137$ & $24.9$ & $6362$ & $349$ & $38\%$ \\
$(50, 100)$ & $\textsf{TRS}_0$ & $2$ & $256$ & $15$ & $453^{9}$ & $30/120$ & $288708$ & $135/133$ & $75.7$ & $7570$ & $3909$ & $31\%$ \\
\bottomrule
\end{tabular}
\end{table}

\endgroup

\section{Size Comparison}\label{app:comparison}

\begingroup\emergencystretch=2em
\topic{Comparison.} Table~\ref{tab:comparison} compares sizes with lattice-based ring and threshold ring signatures. The figures for other schemes are those reported by their authors or, for $(N, T) = (100, 50)$, those collected in~\cite[Table~1]{JESSSL26}, which are analytic estimates. {\tt LoTRS} also reports $53.53$~KiB for its encoded signatures, and a preview talk for the NIST threshold call reports about $35$~KB for the same setting~\cite{LoTRS26talk}. Its $(N, T) = (100, 50)$ instance is a table of $T$ rows and $N$ columns with $NT = 5000$ keys whose admissible signer sets are its $N$ columns, a different access structure from a ring of $100$ keys with threshold $50$.

\begin{table}[t]
\centering
\caption{Signature sizes. NTRU-based ring signatures ($t = 1$) and logarithmic-size threshold schemes against our scheme (Table~\ref{tab:params}). For {\tt LoTRS}, a structured scheme, the ring is a $T \times N$ table of keys, and the signers form one of its $N$ columns. Sizes of other schemes as reported by their authors or in~\cite[Table~1]{JESSSL26}; ours computed as in Table~\ref{tab:params}, with $1$~MiB $= 1024$~KiB; $\textsf{TRS}^+$ uses regular keys over a two-prime modulus and is provably secure against malicious co-signers.}\label{tab:comparison}
\setlength{\tabcolsep}{4pt}\small
\begin{tabular}{lll}
\toprule
Scheme & setting & signature size \\
\midrule
Raptor~\cite{LAZ19} (ROM) & $t = 1$ & about $1.3$~KB per member \\
Gandalf~\cite{GJK24} (ROM) & $t = 1$ & $606N + 24$ bytes \\
Ours (QROM, tight) & $t = 1$, $N = 16$ & $15.3$~KiB per member \\
Ours (approx., QROM, tight) & $t = 1$, $N = 16$ & $7.1$~KiB per member \\
Haque--Scafuro~\cite{HaSc20} (QROM) & any $t$ & $3Nn + Nmn$, generic \\
RFTRS~\cite{WZZDL25} & $N = 100$, $T = 50$ & $168$~KB \\
LastRings~\cite{JAT25} & $N = 100$, $T = 50$ & $122$~KB \\
{\tt LoTRS}~\cite{JESSSL26} & $N = 100$, $T = 50$ & $52.66$~KiB \\
Ours (ROM / QROM / approx.) & $N = 100$, $t = 50$ & $2.35$ / $10.72$ / $7.39$~MiB \\
Ours (QROM, tight) & $N = 64$, $t = 8$ & $1.60$~MiB \\
Ours (approx., QROM, tight) & $N = 64$, $t = 8$ & $0.80$~MiB \\
Ours ($\textsf{TRS}_0^+$, approx., QROM) & $N = 64$, $t = 8$ & $0.80$~MiB \\
Ours ($\textsf{TRS}^+$, QROM) & $N = 64$, $t = 8$ & $1.60$~MiB \\
\bottomrule
\end{tabular}
\end{table}

In size, the comparison is unfavorable. Per ring member, our signatures are $12$ to $26$ times larger than NTRU-based ring signatures, and $6$ to $12$ times with the approximate trapdoors of Sect.~\ref{sec:Approx}. There are three reasons: gadget trapdoors have about $m = 2n + nk$ coordinates, or $n + n(k - k_0)$ with approximate trapdoors, instead of two ring elements; the trapdoor and the norm loss need a large modulus, which forces a larger module rank for $\textsf{MLWE}$; and Sect.~\ref{sec:Compact keys} excludes NTRU keys for the interpolation paradigm. Against logarithmic-size schemes, linear signatures lose already for small rings. What the scheme offers is the proof: a tight QROM reduction to Module-SIS against adversarially chosen keys, statistical anonymity, one-round signing for every $t$, secure against malicious co-signers in the form $\textsf{TRS}^+$, and verification by $N$ matrix--vector products. Approximate trapdoors reduce the sizes (Sect.~\ref{sec:Approx}), and NTT-friendly moduli would reduce them further, but neither changes the linear dependence on $N$; a succinct proof of the relation $\Lambda(\vec{A}_i\vec{x}_i)_i = \vec{z}$ would.
\endgroup

\section{Implementation and Search Details}\label{app:Implementation}

\begingroup\emergencystretch=2em
\topic{Reference implementation.} We implemented key generation, $\texttt{SamplePre}$, $\Sim$, signing and verification in Python with numpy, for $d = 256$, $n = 6$, $q = 23^7 \approx 2^{31.7}$ and $m = 54$. The implementation uses the per-sample errors $2^{-272}$ of an earlier version of our parameters, which are more conservative than those of Sect.~\ref{sec:Parameters} and leave the timings essentially unchanged. At that level, these parameters give the same signature size as the best $(8, 64)$ parameters for the tight QROM proof with $b \le 257$ ($d = 512$, $n = 3$, $q = 23^7$), with larger keys, $0.4\%$ more than the best ones, which have $b = 509$. Hashing uses SHA3 and SHAKE-256; the sampler, signing with monomial nodes and the encoding of preimages, as in Falcon, are described at the end of this appendix. The module \texttt{active.py} implements the attack of Proposition~\ref{prop:steering} and $\textsf{TRS}^+$ (Sect.~\ref{sec:Active}). The code, the parameter search and the measurements are in the accompanying files.

\begin{table}[t]
\centering
\caption{Measurements of the reference implementation ($d = 256$, $n = 6$, $q = 23^7$, $\sigma = 10545$; one thread of an Intel Xeon at 2.3~GHz, Python 3.13, numpy 2.5). Times are wall-clock seconds for whole signatures, including the simulated positions.}\label{tab:bench}
\begin{tabular}{lccc}
\toprule
 & $(t, N) = (1, 16)$ & $(4, 16)$ & $(8, 64)$ \\
\midrule
Signing (s) & $0.60$ & $1.03$ & $2.67$ \\
Verification (s) & $0.50$ & $0.56$ & $1.99$ \\
Signature, encoded (bytes) & $430\,658$ & $430\,642$ & $1\,722\,620$ \\
Signature, entropy estimate (bytes) & $426\,125$ & $426\,125$ & $1\,704\,403$ \\
\bottomrule
\end{tabular}
\end{table}

Key generation takes $0.24$~s per key, plus $0.01$~s for the Cholesky factors, and one $\texttt{SamplePre}$ call $0.09$~s; a public key has $255\,379$ bytes. All tests passed: $\vec{A}\binom{\vec{T}}{\vec{I}} = \vec{G}$, every preimage satisfies $\vec{A}\vec{x} = u$ and $\|\vec{x}\| \le 0.90\beta$, and every signature verifies, while signatures with a changed message, a changed coefficient or a reordered ring are rejected. The measured $s_1(\vec{T})$ ranged from $129.1$ to $142.1$ over $64$ keys, below the bound $142.9$ used in the parameters, with no rejection. As a check of simulatability, the entries of $\TProve$ outputs have standard deviation $0.999\sigma$ and those of $\Sim$ outputs $1.001\sigma$. The energy per real dimension inside the column space of $\binom{\vec{T}}{\vec{I}}$ and in its orthogonal complement, averaged over all embeddings, is $1.004\sigma^2$ and $1.018\sigma^2$ for $\TProve$ and $0.999\sigma^2$ and $1.000\sigma^2$ for $\Sim$, so the perturbation removes the trapdoor's shape, as it should. The encoded size is within $1.1\%$ of the entropy estimate, i.e., $26\,916$ bytes ($26.3$~KiB) per member. A C implementation with an NTT-friendly modulus and FFT-based sampling, as in Falcon, would be orders of magnitude faster; we did not write one.

\topic{Approximate trapdoors.} We added approximate keys with absorbed identity, $\TProve_0$, $\Sim_0$, the Euclidean residue check and the retries of Construction~\ref{cons:approx} to the reference implementation, with the same $d = 256$, $n = 6$ and $q = 23^7$, and with $\epsilon_E = 2^{-32}$, $L = 7$ and the earlier per-sample errors of $2^{-280}$. With $k_0 = 1$ and $k_0 = 2$, a position has $m' = 42$ and $m' = 36$ columns instead of $54$, a $(4, 16)$-signature has an entropy estimate of $330\,286$ and $281\,582$ bytes instead of $426\,125$, and a public key has $218\,901$ and $182\,423$ bytes instead of $255\,379$; then $E_{16} = 1\,795\,976$ and $1\,723\,235$. All tests passed: $[\hat{\vec{A}} \,|\, \vec{F} - \hat{\vec{A}}\vec{T}]\binom{\vec{T}}{\vec{I}} = \vec{F}$ for $16$ keys, every output of $\TProve_0$ satisfies $\vec{x}_{\mathrm{id}} + \vec{A}\vec{x} + \vec{G}_0\vec{y} = u$ and $\|\vec{x}\| \le 0.89\beta$, six signatures for each $k_0$ verify, all at the first attempt, with residue entries of norm at most $0.92E_{16}$ and $0.91E_{16}$, and signatures on a changed message are rejected. Over $20$ preimages, the entries of $\vec{x}$ have standard deviation $1.000\sigma$ and $1.003\sigma$, and the coefficients of $\vec{e} = \vec{x}_{\mathrm{id}} + \vec{G}_0\vec{y}$ have $0.998$ and $1.005$ times the predicted $s_e/\sqrt{2\pi}$, for $k_0 = 1$ and $k_0 = 2$. Over $40$ residues of independent outputs of $\Sim_0$ on the $16$ keys, the largest norm of an entry lay between $0.88E_{16}$ and $0.93E_{16}$, with median $0.91E_{16}$ for both: the Euclidean norm of $nd$ coefficients concentrates near its mean, here $1/\kappa_{\epsilon_E} \approx 0.89$ times $E_{16}$ for each entry, which is why the tail $2^{-32}$ costs so little.

\topic{Embeddings.} For $f \in \mathcal{R}$, the implementation computes $\sigma_{2j+1}(f) = \sum_i f_i\zeta^{i(2j+1)}$ for $0 \le j < d/2$ by one FFT of $(f_i\zeta^i)_i$, and uses the isometric scaling $\sqrt{2/d}$, under which a vector of independent $\mathcal{N}(0, \sigma^2)$ coefficients becomes $d/2$ independent complex Gaussians with real and imaginary parts of variance $\sigma^2$. The inverse map completes the other $d/2$ embeddings by conjugation.

\topic{Preimage sampling.} Let $\vec{T}_j := \sigma_{2j+1}\binom{\vec{T}}{\vec{I}} \in \mathbb{C}^{m \times nk}$. In key generation, we compute $s_1(\vec{T}) = \max_j\|\sigma_{2j+1}(\vec{T})\|_2$, reject keys with $s_1(\vec{T}) > s_1^{\max}$, and store the Cholesky factors $\vec{L}_j$ of
$$\vec{\Sigma}_j := \frac{s^2 - \eta^2}{2\pi}\vec{I}_m - \frac{s_{\vec{G}}^2}{2\pi}\vec{T}_j\vec{T}_j^{*}, \qquad 0 \le j < d/2,$$
which are positive definite as $s^2 > s_{\vec{G}}^2(s_1(\vec{T})^2 + 1) + \eta^2$. Under the isometry above, the covariance matrix of the $j$-th embedding of the perturbation, as a vector of real and imaginary parts in $\mathbb{R}^{2m}$, is $\vec{\Sigma}_j$ viewed as a real-linear operator on $\mathbb{C}^m$; its complex second moment is $2\vec{\Sigma}_j$, matching $\mathbb{E}[\vec{w}_j\vec{w}_j^{*}] = 2\vec{I}$ in step~(1). $\texttt{SamplePre}(\vec{T}, u)$ then (1) samples $\vec{w}_j$ with independent standard normal real and imaginary parts and sets $\vec{y}$ to the inverse embedding of $(\vec{L}_j\vec{w}_j)_j$; (2) rounds $\vec{p} \leftarrow D_{\mathbb{Z}^{md}, \eta, \vec{y}}$ coefficient-wise; (3) samples a gadget preimage $\vec{z}$ of $u - \vec{A}\vec{p}$; and (4) returns $\vec{x} := \vec{p} + \binom{\vec{T}}{\vec{I}}\vec{z}$. By the convolution theorem~\cite{Pei10}, $\vec{p}$ has covariance $\frac{s^2}{2\pi}\vec{I} - \frac{s_{\vec{G}}^2}{2\pi}\binom{\vec{T}}{\vec{I}}\binom{\vec{T}}{\vec{I}}^{*}$ up to the smoothing error, and $\binom{\vec{T}}{\vec{I}}\vec{z}$ adds the complement~\cite{MP12}. Gadget preimages are sampled coefficient-wise with Klein's algorithm~\cite{GPV08} on the basis of $\Lambda^\perp(\vec{g})$ with columns $b\vec{e}_j - \vec{e}_{j+1}$ ($j < k - 1$) and $b\vec{e}_{k-1}$, whose Gram--Schmidt vectors have norm at most $\sqrt{b^2 + 1}$, starting from the base-$b$ digits of the target. One-dimensional discrete Gaussians are sampled by rejection from a window of $\pm 13$ standard deviations, in double precision. This makes the implementation a functional reference: the window alone has a tail of about $2^{-125}$ per coordinate, far above the errors of Sect.~\ref{sec:Parameters}, and Appendix~\ref{app:Sampling} explains what a secure implementation needs.

\topic{Signing with monomial nodes.} For $T = \{i_1, \ldots, i_t\}$, the forced instances are $u_i = \sum_k \ell_{i,k}z'_k$ with $\vec{z}' := \vec{z} - \Lambda_{\overline{T}}u_{\overline{T}}$ and $\ell_i(Y) = \sum_k \ell_{i,k}Y^{k-1} := \prod_{j \in T \setminus \{i\}}(Y - x_j)/(x_i - x_j)$. The numerator has small integer coefficients, and $(x_i - x_j)^{-1} = X^{-a_j}(X^\delta - 1)^{-1}$ with $(X^\delta - 1)^{-1} \equiv -2^{-1}\sum_{l<L}X^{l\delta}$, where $L\delta \equiv d \pmod{2d}$; the $L$ exponents $l\delta$ are distinct modulo $d$, so the sum has ternary coefficients. Products with public keys are computed exactly with $16$-bit limbs and floating-point matrix products whose entries stay below $2^{53}$.

\topic{Encoding.} Each coefficient $v$ of a preimage is encoded as a sign bit, the $\ell$ low bits of $|v|$, and $|v| \gg \ell$ in unary with a terminating zero, with the $\ell$ that minimizes the length of the signature; for $\sigma = 10545$, the result is within $1.1\%$ of $md\log_2(\sigma\sqrt{2\pi e})$ bits per preimage. Our implementation only measures this length. Strong unforgeability (Sect.~\ref{sec:QROM}) needs a canonical encoding, e.g.\ the least minimizing $\ell$, a single encoding of zero, and rejection of extra bits.

\topic{Parameter search.} For each candidate $(d, n, b, k, \tau)$, we compute $s_1^{\max} = 1.1\sigma_{\vec{T}}(\sqrt{\bar{m}d} + \sqrt{nkd})$ with $\bar{m} = 2n$, and $s$, $\sigma$, $\eta$, $\kappa$ and $\beta$ as in Sect.~\ref{sec:Parameters}. We then compute the smallest BKZ block size that breaks $\textsf{MSIS}$ with norm $2^t\beta\sqrt{N}$ (or $\beta\sqrt{N}$ for the classical proof) in the best sublattice dimension, and the smallest block size for the primal attack on $\textsf{MLWE}$ with secret dimension $nd$, at most $nd$ samples and error standard deviation $\sigma_{\vec{T}} = \sqrt{\tau(\tau+1)/3}$, where $\delta_{b'} = ((\pi b')^{1/b'}b'/(2\pi e))^{1/(2(b'-1))}$. A candidate is accepted if both costs exceed the target, and the search returns the smallest signature. For regular keys, $b$ runs over the bases without prime factors $\pm 1$ modulo $16$, and $\bar{m}$ grows from $2n$ until $E_q(s)/\epsilon$ of Theorem~\ref{thm:regularity} and $p_{\textsf{surj}}$ are at most $2^{-280}$, with $s_1^{\max}$, $s$ and the costs recomputed for each width; the sum defining $E_q(s)$ runs over the $\prod_{p \mid q}(v_p(q) + 1)^2$ ideals $J \supseteq q\mathcal{R}$, grouped by $\ell_J$. Candidates are visited in increasing order of their size at $\bar{m} = 2n$, a lower bound for all widths, and the search stops once it reaches the best size found.

\topic{Unique trapdoors.} Heuristically, the parameters of Table~\ref{tab:params} leave no room for a second trapdoor whatever the modulus: the Gaussian heuristic puts $\lambda_1(\Lambda^\perp(\hat{\vec{A}}))$ between $10^{2}$ and $10^{11}$ times the largest distance $2\tau\sqrt{\bar{m}d}$ between two accepted trapdoors. Forcing the hypothesis of Lemma~\ref{lem:unique trapdoor} instead costs little, as a larger base $b$ buys a shorter gadget, which offsets most of the wider sampler. Restricting the parameter search to primes $b \equiv 5 \pmod 8$ with $b > 4\tau^2d$ raises the per-member signature of the QROM rows of Table~\ref{tab:params} with $t \le 16$ by at most $25\%$, for instance from $15.3$ to $19.1$~KiB at $(t, N) = (1, 16)$, and at $(16, 256)$ by $0.8\%$, with $b = 4133$. Only $(50, 100)$ falls outside, as it would need $\log_2 q > 80$. With statistical keys, by contrast, $\vec{T}$ is Gaussian and the set of accepted trapdoors has diameter about $80$ times $\lambda_1(\Lambda^\perp(\hat{\vec{A}}))$ at these parameters, so a key has many accepted trapdoors.

\topic{Charging the key switch.} For Table~\ref{tab:keyswitch} we rerun the search of Sect.~\ref{sec:Parameters} for computational keys with $n \le 18$ ($n \le 20$ for $t = 50$), keeping only bases with $p_{\textsf{sing}} \le 2^{-170}$, so that $2Q_Kp_{\textsf{sing}} \le 2^{-137}$, and with $\tau \le 6$ for the tight bound. In its rows, $\binom{nd + 2\tau + 1}{2\tau + 1}$ lies between $2^{60.0}$ and $2^{93.7}$, against $2nQ_Kd$ between $2^{43.3}$ and $2^{44.9}$ samples. 

\begin{table}[t]
\centering
\caption{Signature size per ring member in KiB, and its increase over Table~\ref{tab:params}, when $\textsf{MLWE}$ also pays for the key switch of Lemma~\ref{lem:key switch} with $Q_K = 2^{32}$ users. ``Factor $nk$'': $128 + \log_2(nk)$ bits with $nd$ samples, which a multi-instance assumption would give; ``hybrid'': $128 + \log_2(Q_Knk)$ bits with $nd$ samples, the second bound; ``tight'': $128 + \log_2(nk)$ bits with $2nQ_Kd$ samples and the margin against linearization, the first bound, with the $n$, $q$ and $\tau$ it needs ($d = 256$).}\label{tab:keyswitch}
\setlength{\tabcolsep}{4pt}\small
\begin{tabular}{lccccccc}
\toprule
$(t, N)$ & Table~\ref{tab:params} & factor $nk$ & hybrid & tight & $n$ & $q$ & $\tau$ \\
\midrule
$(1, 16)$ & $15.3$ & $15.3$ \ ($+0\%$) & $19.9$ \ ($+31\%$) & $17.4$ \ ($+14\%$) & $5$ & $125^4$ & $3$ \\
$(2, 16)$ & $16.7$ & $16.7$ \ ($+0\%$) & $20.2$ \ ($+21\%$) & $17.4$ \ ($+4\%$) & $5$ & $125^4$ & $3$ \\
$(4, 64)$ & $19.9$ & $21.6$ \ ($+9\%$) & $25.4$ \ ($+27\%$) & $22.2$ \ ($+11\%$) & $6$ & $251^4$ & $3$ \\
$(8, 64)$ & $25.7$ & $25.7$ \ ($+0\%$) & $31.0$ \ ($+21\%$) & $28.0$ \ ($+9\%$) & $7$ & $723^4$ & $3$ \\
$(8, 256)$ & $27.0$ & $27.0$ \ ($+0\%$) & $31.0$ \ ($+15\%$) & $29.5$ \ ($+9\%$) & $7$ & $1021^4$ & $5$ \\
$(16, 256)$ & $38.1$ & $39.0$ \ ($+2\%$) & $47.2$ \ ($+24\%$) & $42.0$ \ ($+10\%$) & $9$ & $5791^4$ & $4$ \\
$(50, 100)$ & $109.7$ & $117.3$ \ ($+7\%$) & $132.6$ \ ($+21\%$) & $133.5$ \ ($+22\%$) & $15$ & $65^{13}$ & $3$ \\
\bottomrule
\end{tabular}
\end{table}

\endgroup

\section{Sufficient Sampling Conditions}\label{app:Sampling}

\begingroup\emergencystretch=2em
The proofs use three properties of $\TProve$ and $\Sim$ for a registered key $\vec{A}$: simulatability with error $\epsilon$, the min-entropy of $\Sim$ given its image, and the bound $\|\vec{x}\| \le \beta$. We make the first two explicit and separate the error of the truncation from that of the trapdoor sampler. Let $m_0 := md$, $\mathcal{Y} := \mathcal{R}_q^n$, $\rho_v(\vec{x}) := \exp(-\pi\|\vec{x}\|^2/v^2)$, extended to sets by summation, and $L_u := \{\vec{x} \in \mathbb{Z}^{m_0}: \vec{A}\vec{x} = u\}$. Assume that for $v = s$ and $v = \alpha s$ with $\alpha > 1$,
\begin{equation}
(1 - \rho)\,\frac{v^{m_0}}{|\mathcal{Y}|} \le \rho_v(L_u) \le (1 + \rho)\,\frac{v^{m_0}}{|\mathcal{Y}|} \qquad\text{for all } u \in \mathcal{Y}, \label{eq:smooth}
\end{equation}
with $0 \le \rho < 1$, and that the probabilities of $\texttt{SamplePre}$ are within a factor $1 \pm \epsilon_{\textsf{pre}}$ of those of $D_{L_u, s}$ for every $u$. Let $\TProve$ and $\Sim$ truncate at $\beta = \alpha s\sqrt{m_0/(2\pi)} = \alpha\sigma\sqrt{m_0}$, with $\Sim$ sampling the exact Gaussian $D_{\mathbb{Z}^{m_0}, s}$, and put $\omega := \frac{1+\rho}{1-\rho}\big(\alpha e^{(1 - \alpha^2)/2}\big)^{m_0}$.

\begin{proposition}\label{prop:sampling}
If $\omega + \epsilon_{\textsf{pre}} < 1$, $\TProve$ needs at most $(1 - \omega - \epsilon_{\textsf{pre}})^{-1}$ trials in expectation, simulatability holds with $\epsilon \le \min\{1, \rho + \omega + \epsilon_{\textsf{pre}}/(1 - \omega)\}$, ratio simulatability holds with $1 + \delta := \frac{(1 + \rho)(1 + \epsilon_{\textsf{pre}})}{(1 - \rho)(1 - \omega)(1 - \epsilon_{\textsf{pre}})}$, and given its image, each vector of $\Sim(\vec{A})$ has probability at most $|\mathcal{Y}|/((1 - \rho)(1 - \omega)s^{m_0})$.
\end{proposition}

\begin{proof}
Outside the ball of radius $\beta$, $\rho_s(\vec{x})/\rho_{\alpha s}(\vec{x}) \le e^{(1 - \alpha^2)m_0/2}$, so by~\eqref{eq:smooth} the mass of $D_{L_u, s}$ outside the ball is at most $\omega$, which bounds the number of trials. Conditioning $D_{L_u,s}$ and the sampler's output on the ball costs at most $\epsilon_{\textsf{pre}}/(1 - \omega)$ in statistical distance. Before truncation, the image of $D_{\mathbb{Z}^{m_0}, s}$ takes each value with probability $\rho_s(L_u)/\rho_s(\mathbb{Z}^{m_0}) \le (1 + \rho)/|\mathcal{Y}|$, as $\rho_s(\mathbb{Z}^{m_0}) \ge s^{m_0}$ by Poisson summation, so it is within $\rho$ of uniform, and truncation adds at most $\omega$. For the ratios, let $B$ be the ball. The pair $(u, \TProve(\vec{T}, u))$ with uniform $u$ takes $\vec{x} \in L_u \cap B$ with probability $|\mathcal{Y}|^{-1}$ times the conditioned output of $\texttt{SamplePre}$, which lies within the factors $(1 \pm \epsilon_{\textsf{pre}})/(1 \mp \epsilon_{\textsf{pre}})$ of $\rho_s(\vec{x})/\rho_s(L_u \cap B)$, and $\Sim$ takes it with probability $\rho_s(\vec{x})/\rho_s(\mathbb{Z}^{m_0} \cap B)$. By~\eqref{eq:smooth} and the bound on the mass outside $B$, $\rho_s(L_u \cap B)$ lies between $(1 - \rho)(1 - \omega)$ and $1 + \rho$ times $s^{m_0}/|\mathcal{Y}|$, and summing over $u$, $\rho_s(\mathbb{Z}^{m_0} \cap B)$ between the same factors times $s^{m_0}$; the image of $\Sim$, with probabilities $\rho_s(L_u \cap B)/\rho_s(\mathbb{Z}^{m_0} \cap B)$, obeys the same bounds against the uniform law. Given its image $u$, $\Sim$ outputs exactly the truncated $D_{L_u,s}$, whose probabilities are at most $1/\rho_s(L_u \cap \textrm{ball}) \le |\mathcal{Y}|/((1 - \rho)(1 - \omega)s^{m_0})$.
\end{proof}

For our parameters, $\alpha = \kappa$ of Sect.~\ref{sec:Parameters}, chosen so that $(\alpha e^{(1-\alpha^2)/2})^{m_0} \le 2^{-206}$, so $\omega \le 2^{-206}(1+\rho)/(1-\rho)$. In particular, the min-entropy $md - 2$ used in Theorem~\ref{thm:QROM} holds if $(1 - \rho)(1 - \omega)s^{m_0} \ge 2^{m_0 - 2}|\mathcal{Y}|$, which is true with a wide margin for all our parameters. With a cap of $L'$ attempts, a trapdoor call exhausts the cap with probability at most $(\omega + \epsilon_{\textsf{pre}})^{L'}$ and a forward call with probability at most $\omega^{L'}$; for the records of Theorem~\ref{thm:QROM}, this is part of $\eta_{\textsf{rec}}$. Condition~\eqref{eq:smooth} must be checked for the keys that are actually generated; for our trapdoors it follows from the size of $\vec{T}$.

\begin{lemma}[A check for gadget keys]\label{lem:smooth check}
Let $\vec{A}\vec{W} = \vec{G}$ with $\vec{W} = \binom{\vec{T}}{\vec{I}}$ and $\Gamma := \sqrt{b^2 + 1}\,\sqrt{s_1(\vec{T})^2 + 1}$. If $\big(\sum_{j \in \mathbb{Z}}e^{-\pi(s/\Gamma)^2j^2}\big)^{m_0} \le 1 + \rho$, then~\eqref{eq:smooth} holds for $v = s$ and every $v \ge s$.
\end{lemma}

\begin{proof}
In coefficient embedding, $L_0$ has a basis consisting of the images under $\vec{W}$ of the gadget kernel basis, made of the vectors $b\vec{e}_j - \vec{e}_{j+1}$ and $b\vec{e}_k$ in each block, of norm at most $\sqrt{b^2 + 1}$, followed by one vector $(\vec{e}_i, \vec{0}) + \vec{W}\vec{y}_i \in L_0$ for each coordinate $i$ of the first block, which exists as $\vec{G}$ is surjective. The Gram--Schmidt lengths of the first group are at most $\|\vec{W}\|\sqrt{b^2+1} = \Gamma$, and those of the second group, projected off the span of $\vec{W}$, at most $1$. The dual of $L_0$ has the reversed dual basis with reciprocal Gram--Schmidt lengths, and summing $\rho_{1/s}$ over it in triangular coordinates, with a shifted one-dimensional Gaussian sum maximal at the origin, bounds $\rho_{1/s}(L_0^* \setminus \{\vec{0}\})$ by $\rho$. Poisson summation over each coset $L_u$, which has covolume $|\mathcal{Y}|$ as $\vec{A}$ is surjective, gives~\eqref{eq:smooth}.
\end{proof}

Since $s \ge s_{\vec{G}}\sqrt{s_1(\vec{T})^2 + 1}$ with $s_{\vec{G}} = \sqrt{b^2+1}\,\eta$, we have $s/\Gamma \ge \eta = \eta_{\epsilon_s}(\mathbb{Z}^{m_0})$, so the condition holds with $\rho \le \epsilon_s$ for every key whose trapdoor satisfies the bound on $s_1(\vec{T})$, which our key generation enforces. A check without an infinite sum is $(1 + 2r/(1 - r^3))^{m_0} \le 1 + \rho$ with $r := e^{-\pi(s/\Gamma)^2}$, since $j^2 \ge 1 + 3(j - 1)$ for $j \ge 1$. It remains to bound the accuracy $\epsilon_{\textsf{pre}}$ of $\texttt{SamplePre}$ as a ratio of probabilities. Convolution theorems are usually stated in statistical distance~\cite{Pei10,MP12}, but their proofs compare probabilities point by point, and~\cite{MW17,GMPW20} state such results in max-log distance. We give a self-contained proof for the sampler that we use, with explicit conditions. Write $\rho_{\sqrt{\Sigma}}(\vec{v}) := \exp(-\pi\vec{v}^{\top}\Sigma^{-1}\vec{v})$, and view $\vec{W} = \binom{\vec{T}}{\vec{I}}$ in coefficient embedding, as an $m_0 \times w$ integer matrix with $w := nkd$; its largest singular value is $\sqrt{s_1(\vec{T})^2 + 1}$ at most.

\begin{lemma}[Ratio accuracy of $\texttt{SamplePre}$]\label{lem:sampler ratio}
Let $\vec{A}\vec{W} = \vec{G}$, $0 < \epsilon_s \le 1/2$, $\eta := \eta_{\epsilon_s}(\mathbb{Z}^{m_0})$, $s_{\vec{G}} = \sqrt{b^2+1}\,\eta$, and let $\Sigma$ be a positive definite target covariance with
$$\Sigma_p := \Sigma - s_{\vec{G}}^2\vec{W}\vec{W}^{\top} \succeq \eta^2\vec{I} \qquad\text{and}\qquad \Sigma_3 := \big(s_{\vec{G}}^{-2}\vec{I} + \vec{W}^{\top}\Sigma_p^{-1}\vec{W}\big)^{-1} \succeq \eta^2\vec{I}.$$
Let $\texttt{SamplePre}(\vec{T}, u)$ (1)~draw $\vec{y}$ from the continuous Gaussian of parameter $\sqrt{\Sigma_p - \eta^2\vec{I}}$; (2)~draw $\vec{p} \leftarrow D_{\mathbb{Z}^{m_0}, \eta, \vec{y}}$ coordinate-wise; (3)~draw $\vec{z}$ with $\vec{G}\vec{z} = u - \vec{A}\vec{p}$ by Klein's algorithm~\cite{GPV08} with parameter $s_{\vec{G}}$ on the basis of $\Lambda^\perp(\vec{g})$ of Appendix~\ref{app:Implementation}, coefficient-wise; and (4)~output $\vec{x} := \vec{p} + \vec{W}\vec{z}$, with exact continuous and one-dimensional samplers. Then for every $u$ and every $\vec{x} \in L_u$,
$$\frac{1}{1 + \epsilon_{\textsf{pre}}} \le \frac{\Pr[\texttt{SamplePre}(\vec{T}, u) = \vec{x}]}{D_{L_u, \sqrt{\Sigma}}(\vec{x})} \le 1 + \epsilon_{\textsf{pre}}, \qquad \epsilon_{\textsf{pre}} := \Big(\frac{1 + \epsilon_s}{1 - \epsilon_s}\Big)^3 - 1.$$
For $\Sigma = s^2\vec{I}$, both conditions hold if $s \ge \sqrt{1 + b^{-2}}\,s_{\vec{G}}\sqrt{s_1(\vec{T})^2 + 1}$.
\end{lemma}

\begin{proof}
Let $\epsilon_1$ satisfy $(1 + \epsilon_1)^{m_0} = 1 + \epsilon_s$, so that $\rho_{1/\eta}(\mathbb{Z}^j \setminus \{\vec{0}\}) \le \epsilon_s$ for $j \le m_0$, and recall that $\rho_{\sqrt{\Sigma'}}(\Lambda + \vec{c})$ lies between $(1 - \epsilon_s)/(1 + \epsilon_s)$ and $1$ times $\rho_{\sqrt{\Sigma'}}(\Lambda)$ for every $\vec{c}$ when the dual sum $\rho_{\sqrt{\Sigma'}^{-1}}(\Lambda^* \setminus \{\vec{0}\})$ is at most $\epsilon_s$~\cite{MR04}. Each factor below lies in $[1, (1 + \epsilon_s)/(1 - \epsilon_s)]$ and depends on the point, while $C_1, C_2$ do not. (1)--(2): given $\vec{y}$, $\vec{p}$ has probability $\rho_\eta(\vec{p} - \vec{y})/\rho_\eta(\mathbb{Z}^{m_0} - \vec{y})$, where the denominator is a product of one-dimensional sums, within the above range of $\rho_\eta(\mathbb{Z}^{m_0})$; integrating over $\vec{y}$, the two Gaussians convolve to $\Pr[\vec{p}] = \rho_{\sqrt{\Sigma_p}}(\vec{p})\,a(\vec{p})/C_1$. (3): Klein's algorithm outputs $\vec{z}$ with probability $\rho_{s_{\vec{G}}}(\vec{z})/\prod_i\rho_{s_i}(\mathbb{Z} + c_i)$, with widths $s_i = s_{\vec{G}}/\|\tilde{\vec{b}}_i\| \ge \eta$ and shifts $c_i$ that depend on the target; as $w \le m_0$, the product is within the above range of $\prod_i\rho_{s_i}(\mathbb{Z})$, so $\Pr[\vec{z} \mid \vec{p}] = \rho_{s_{\vec{G}}}(\vec{z})\,b(\vec{z}, \vec{p})/C_2$. (4): for $\vec{x} \in L_u$, every $\vec{z} \in \mathbb{Z}^w$ satisfies $\vec{G}\vec{z} = u - \vec{A}(\vec{x} - \vec{W}\vec{z})$, as $\vec{A}\vec{W} = \vec{G}$, so the pairs that output $\vec{x}$ are exactly $(\vec{x} - \vec{W}\vec{z}, \vec{z})$ for $\vec{z} \in \mathbb{Z}^w$. Completing the square, with $\Sigma = \Sigma_p + s_{\vec{G}}^2\vec{W}\vec{W}^{\top}$ and the Woodbury identity,
$$\rho_{\sqrt{\Sigma_p}}(\vec{x} - \vec{W}\vec{z})\,\rho_{s_{\vec{G}}}(\vec{z}) = \rho_{\sqrt{\Sigma}}(\vec{x})\,\rho_{\sqrt{\Sigma_3}}(\vec{z} - \vec{c}(\vec{x})), \qquad \vec{c}(\vec{x}) := \Sigma_3\vec{W}^{\top}\Sigma_p^{-1}\vec{x}.$$
Hence $\Pr[\vec{x}] = \rho_{\sqrt{\Sigma}}(\vec{x})\,\nu(\vec{x})/(C_1C_2)$ with $\nu(\vec{x}) := \sum_{\vec{z}}\rho_{\sqrt{\Sigma_3}}(\vec{z} - \vec{c}(\vec{x}))\,a\,b$. As $\Sigma_3 \succeq \eta^2\vec{I}$, the dual sum for $\sqrt{\Sigma_3}$ and $\mathbb{Z}^w$ is at most $\rho_{1/\eta}(\mathbb{Z}^w \setminus \{\vec{0}\}) \le \epsilon_s$, so $\nu(\vec{x})$ lies between $(1 - \epsilon_s)/(1 + \epsilon_s)$ and $((1 + \epsilon_s)/(1 - \epsilon_s))^2$ times $\rho_{\sqrt{\Sigma_3}}(\mathbb{Z}^w)$. Normalizing over $L_u$ divides by the average of $\nu$ under $D_{L_u, \sqrt{\Sigma}}$, which lies in the same range, so the ratio lies within the factors $((1 \mp \epsilon_s)/(1 \pm \epsilon_s))^3$. For $\Sigma = s^2\vec{I}$, $\vec{W}^{\top}\Sigma_p^{-1}\vec{W}$ has the eigenvalues $\varsigma^2/(s^2 - s_{\vec{G}}^2\varsigma^2)$ for the singular values $\varsigma \le \varsigma_1 := \sqrt{s_1(\vec{T})^2 + 1}$ of $\vec{W}$, so $\Sigma_3 \succeq \eta^2\vec{I}$ iff $s_{\vec{G}}^2(s^2 - s_{\vec{G}}^2\varsigma_1^2) \ge \eta^2s^2$, i.e.\ iff $s^2 \ge (1 + b^{-2})s_{\vec{G}}^2\varsigma_1^2$, using $s_{\vec{G}}^2 = (b^2 + 1)\eta^2$; then $s^2 - s_{\vec{G}}^2\varsigma_1^2 \ge s_{\vec{G}}^2\varsigma_1^2/b^2 \ge \eta^2$, which gives $\Sigma_p \succeq \eta^2\vec{I}$.
\end{proof}

The condition on $\Sigma_3$ is necessary for this argument, not only sufficient: along the top singular vector of $\vec{W}$, $\Sigma_3$ equals $s_{\vec{G}}^2(s^2 - s_{\vec{G}}^2\varsigma_1^2)/s^2$, which is below $\eta^2$ if $s$ exceeds $s_{\vec{G}}\varsigma_1$ only by an additive $\eta$. For the block-diagonal targets of Sect.~\ref{sec:Approx}, $\Sigma_p$ and $\vec{W}^{\top}\Sigma_p^{-1}\vec{W}$ are block-diagonal too, and the conditions hold if $s$ is as above and $s_0 \ge \sqrt{1 + b^{-2}}\,s_{\vec{G}}$. With $\epsilon_s = 2^{-206}$, $\epsilon_{\textsf{pre}} \le 2^{-203.4}$.

{\em Precision.} The lemma assumes exact arithmetic. A floating-point implementation computes each one-dimensional probability up to a relative error $r$, which multiplies the ratio by up to $((1 + r)/(1 - r))^{O(m_0)}$; for $\delta \approx 2^{-200}$ with $m_0 \le 2^{15}$ this needs $r$ of about $2^{-220}$, so multi-precision arithmetic for the discrete steps, and the continuous step~(1) needs a separate argument or a fully discrete perturbation sampler~\cite{GM18}. An implementation whose errors are bounded only in statistical distance falls back to the quadratic bound of Lemma~\ref{lem:records}, with per-sample errors of about $2^{-267}$ (Sect.~\ref{sec:Parameters}).
\endgroup

\section{Proofs for Section~\ref{sec:Active}}\label{app:Proofs}

\begingroup\emergencystretch=2em
\begin{proof}[of Proposition~\ref{prop:steering}]
Let $T$ be the set of positions of $h$ and of the corrupted users in $R$, and let $j_0 \notin T$. The adversary first prepares a signature on $\textsf{msg}^*$ as an honest leader for $T$ would: it picks $\textsf{salt}^*$, samples $(u^*_j, \vec{x}^*_j) \leftarrow \Sim(\vec{A}_j)$ for $j \notin T$, and computes the instances $u^*_T$ forced by $\vec{z}^* = H(\textsf{msg}^*, R, \textsf{salt}^*)$. It then picks $\textsf{salt}$, lets $\vec{z} = H(\textsf{msg}, R, \textsf{salt})$, sets $u_h := u^*_h$, chooses $u_j$ arbitrarily for $j \notin T' \cup \{h\}$, where $T' := (T \setminus \{h\}) \cup \{j_0\}$ has $t$ elements, and completes $u_{T'} := \Lambda_{T'}^{-1}(\vec{z} - \Lambda_{\overline{T'}}u_{\overline{T'}})$ by Lemma~\ref{lem:Unique completion}. Then $\Lambda\vec{u} = \vec{z}$, so $h$ accepts $(\textsf{salt}, \vec{u})$ and returns $\vec{x}_h \leftarrow \TProve(\vec{T}_h, u^*_h)$. With $\vec{x}^*_h := \vec{x}_h$ and $\vec{x}^*_c \leftarrow \TProve(\vec{T}_c, u^*_c)$ at the corrupted positions $c$, the signature $(\textsf{salt}^*, \vec{x}^*_1, \ldots, \vec{x}^*_N)$ is valid. As $h$ answered only on $(\textsf{msg}, R)$, $\mathcal{Q}(\textsf{msg}^*, R)$ is empty, and $R$ has $t - 1$ corrupted positions, so the adversary wins. Two answers to the same query are independent outputs of $\TProve(\vec{T}_h, u^*_h)$, where $u^*_h$ is uniform as $\vec{z}^*$ is; their difference lies in the kernel and has norm at most $2\beta$. By simulatability, the probability that they coincide exceeds by at most $3\epsilon$ that of two vectors drawn independently from $\Sim(\vec{A}_h)$ conditioned on the same image, which is at most $2^{-md+2}$ by min-entropy.
\end{proof}

\begin{proof}[of Theorem~\ref{thm:plus anonymity}]
All signers derive the same salt, target, simulated positions and forced instances, so completeness follows as for Theorem~\ref{thm:completeness}. For anonymity, let $\mathcal{S}$ be the set of inputs of $H_0$, $H_1$ and $H_2$ that contain the challenge seed, give the adversary oracles that are reprogrammed with fresh values on $\mathcal{S}$, and compute the challenge with the original ones. The challenge is then a signature of Construction~\ref{cons:TRS} by $T_b$ with a uniform $\ell$-bit salt, independent of the adversary's oracles, so the advantage is at most $\min(t, N - t)\epsilon$ by Theorem~\ref{thm:anonymity}, and the adversary's view is independent of the seed. Every query lies in $\mathcal{S}$ with probability $2^{-4\lambda}$, so the reprogramming changes the advantage by at most $Q2^{-4\lambda}$ with classical queries, and, by the one-way to hiding lemma for semi-classical oracles~\cite{AHU19}, by at most $2\sqrt{(Q + 1) \cdot 4Q2^{-4\lambda}} \le 4(Q + 1)2^{-2\lambda}$ with quantum ones. The seed has $4\lambda$ bits so that this term is below $2^{-\lambda}$ for $Q \le 2^{\lambda/2}$; with $2\lambda$ bits it would be about $2^{-62}$ at $2^{64}$ queries.
\end{proof}

\begin{proof}[of Theorem~\ref{thm:active}]
We assume that all honest keys are good and distinct, which fails with probability at most $\delta_{\textsf{setup}}$. Call an input $X = (\textsf{msg}, R, \textsf{salt})$ of $H$ valid as in the proof of Theorem~\ref{thm:QROM}, and let $T(X) := T$ if $\textsf{salt} = H_0(T, \textsf{seed})$ for a pair in $\mathcal{D}_0$ with $T \subseteq \llbracket |R| \rrbracket$, unique when $H_0$ is injective on $\mathcal{D}_0$, and $T(X) := \bot$ otherwise. A co-signing query on $(\textsf{msg}, R, (T, \textsf{seed}))$ that is not rejected reads $H$ at $X = (\textsf{msg}, R, H_0(T, \textsf{seed}))$, for which $T(X) = T$, and $H_1$ at $(\textsf{msg}, R, T, \textsf{seed}, j)$ for $j \notin T$.

{\em Records.} Here a key is {\em honest} if an honest user generated it, whether or not the user is corrupted; a record's vectors at corrupted positions are never revealed, as corrupted users answer no co-signing query. For a valid $X$ with $T := T(X) \ne \bot$, a record of the table $\mathcal{T}$ consists of $\vec{x}_j \leftarrow D^\beta$ for $j \notin T$, a uniform $\vec{z}$, and $\vec{x}_i \leftarrow \TProve(\vec{T}_i, u_i)$ at the positions $i \in T$ with honest keys, where $u_T$ are the instances forced by $\vec{z}$ and $u_j = \vec{A}_j\vec{x}_j$. A record of $\mathcal{T}'$ consists of $(\hat{u}_i, \hat{\vec{x}}_i) \leftarrow \Sim(\vec{A}_i)$ at all positions outside $T$ and at the positions in $T$ with honest keys, of uniform $\hat{u}_i$ at the other positions of $T$, and of $\vec{z} := \Lambda\hat{\vec{u}}$; by Lemma~\ref{lem:Unique completion}, the instances that the signers force are then the $\hat{u}_i$, so $\vec{A}_i\hat{\vec{x}}_i = u_i$ at the honest positions of $T$. Given the vectors outside $T$, which have the same law in both tables, $u_T \mapsto \vec{z}$ is a bijection, so a record of $\mathcal{T}$ can be sampled with uniform $u_T$, and replacing the pairs at the honest positions of $T$ by outputs of $\Sim$ costs at most $e_t$: the records are within $e_t$, whatever the keys. For $T(X) = \bot$, the records are those that the proof of Theorem~\ref{thm:QROM} uses for unsupported rings, now for all rings: a uniform $\vec{z}$, against $\vec{z} := \Lambda\hat{\vec{u}}$ with outputs of $\Sim$ at the positions with honest keys and uniform $\hat{u}_i$ elsewhere; they are within $e_t$, queries and the winning condition read only $\vec{z}$ there, and the hidden vectors are restored conditionally on $\vec{z}$ after the switch. For a ring of registered keys, a record of $\mathcal{T}'$ thus consists of outputs of $\Sim$ at all positions, whatever $T(X)$.

{\em Part~1.} $\textsf{G}_0$ is the game. In $\textsf{G}_1$, the uncorrupted co-signers take their tapes from independent random functions of $(\textsf{msg}, R, T, \textsf{seed})$; a classical adversary notices this only by querying $H_2$ at one of their keys $\textsf{ck}_i$, which costs at most $Q_KQ_22^{-4\lambda}$. In $\textsf{G}_2$, $H_0$ is sampled lazily, including the values needed for $H_1$ and co-signing queries, and the game aborts if two pairs receive the same salt, or if a new salt is that of an input of $H$ read before; at most $Q_0 + Q_1 + Q_S$ salts and $Q_{\textsf{rec}}$ inputs occur, so this costs at most $Q_{\textsf{tot}}^22^{-\ell}$. Without abort, $T(X)$ is fixed when $X$ is first read, and distinct pairs give distinct inputs. $\textsf{G}_3$ draws a record of $\mathcal{T}$ when a valid input $X$ is first read, and answers $H(X)$ with its $\vec{z}$; $H_1$ at $(\textsf{msg}, R, T, \textsf{seed}, j)$, for a valid $R$, $T \subseteq \llbracket |R| \rrbracket$ and $j \notin T$, with the vector $\vec{x}_j$ of the record at $(\textsf{msg}, R, H_0(T, \textsf{seed}))$, and elsewhere with fresh samples of $D^\beta$; and a query to the uncorrupted co-signer at position $i \in T$ with $\vec{x}_i$. This is $\textsf{G}_2$ exactly, as the tapes of $\textsf{G}_1$ are fresh for distinct pairs and distinct pairs lead to distinct records. $\textsf{G}_4$ draws the records from $\mathcal{T}'$, which costs at most $Q_{\textsf{rec}}e_t$ by a hybrid over the at most $Q_{\textsf{rec}}$ records drawn; it uses no secret key of an uncorrupted user.

{\em Extraction.} Let $\mathcal{A}$ win in $\textsf{G}_4$ with $\sigma^* = (\textsf{salt}^*, \vec{x}^*_1, \ldots, \vec{x}^*_{N^*})$ on $X^* = (\textsf{msg}^*, R^*, \textsf{salt}^*)$, and let $B$ be the set of positions of $R^*$ whose keys are chosen by $\mathcal{A}$, corrupted, or of users in $\mathcal{Q}(\textsf{msg}^*, R^*)$, so that $|B| \le t - 1$. Let $C' \supseteq B$ be canonical of size $t - 1$, and let $\vec{w}$ and $W$ be as in the proof of Theorem~\ref{thm:QROM}, with the vectors of the record at $X^*$ at the positions outside $C'$, which all hold uncorrupted honest keys. If $T^* := T(X^*) \ne \bot$, the adversary has seen the vectors of this record outside $T^*$, through $H_1$, and at the positions of users in $\mathcal{Q}(\textsf{msg}^*, R^*)$, through co-signing queries for the only pair that leads to $X^*$, and no others. As $|T^* \setminus B| \ge t - |B| > |C' \setminus B|$, some $i_0 \in T^* \setminus C'$ holds an uncorrupted honest key whose vector $\hat{\vec{x}}_{i_0}$ was never revealed; given its image, it has min-entropy at least $md - 2$ and is independent of $\mathcal{A}$'s view, so $\vec{v}_{i_0} = \vec{x}^*_{i_0} - \hat{\vec{x}}_{i_0}$ vanishes with probability at most $2^{-md+2}$, and otherwise $\vec{w} \ne \vec{0}$ as $\mu_{i_0} \ne 0$. If $T(X^*) = \bot$, no vector at $X^*$ was revealed, and the argument of Theorem~\ref{thm:QROM} applies. Hence $\Pr[\mathcal{A} \textrm{ wins in } \textsf{G}_4] \le \Pr[W] + 2^{-md+2}$.

{\em The reduction.} $\mathcal{B}$ embeds the blocks of its instance as the keys of the uncorrupted users, generates the other key pairs, runs $\textsf{G}_4$ with records computed by bounded circuits within $\eta_{\textsf{rec}}$ of their laws, and outputs $\vec{w}$; as in the proof of Theorem~\ref{thm:QROM}, $\textsf{Adv}^{\textsf{MSIS}}(\mathcal{B}) \ge \Pr[W] - \epsilon_{\textsf{key}}(Q_K) - Q_{\textsf{rec}}\eta_{\textsf{rec}}$. Collecting the terms proves the first bound.

{\em Part~2.} $\textsf{G}_1$ is as in part~1; by the one-way to hiding lemma~\cite{AHU19}, applied to the inputs of $H_2$ that begin with an uncorrupted key, which a query hits with probability at most $Q_K2^{-4\lambda}$, it costs at most $4(Q_2 + 1)\sqrt{Q_K}\,2^{-2\lambda}$. $\textsf{G}_2$ conditions on $H_0$ being injective on $\mathcal{D}_0$, which fails with probability at most $|\mathcal{D}_0|^22^{-\ell-1}$, and defines $H_1$ at $(\textsf{msg}, R, T, \textsf{seed}, j)$, for a registered ring $R$, $T \subseteq \llbracket |R| \rrbracket$ and $j \notin T$, as $F(\textsf{msg}, R, H_0(T, \textsf{seed}), j)$ for a random function $F$ with values distributed as $D^\beta$, and elsewhere as an independent random function; since $(\textsf{msg}, R, T, \textsf{seed}, j) \mapsto (\textsf{msg}, R, H_0(T, \textsf{seed}), j)$ is injective on these inputs, $H_1$ is still a random function independent of $H_0$. $\textsf{G}_2$ is then the experiment with the table $\mathcal{T}$ on the valid inputs with registered rings, in which $H$ reads $\vec{z}$, $H_1$ reads $\vec{x}_j$ for $j \notin T(X)$, co-signing queries read $\vec{x}_i$ for $i \in T(X)$, and the final step reads the record at $X^*$; at other inputs, $H$ and $H_1$ are independent random functions. $\textsf{G}_3$ uses $\mathcal{T}'$ instead. The table is read through $Q_H + Q_1$ quantum queries, in which the input $X$ is a fixed function of the query input and the value read may depend on it, through $Q_S$ classical queries and through one final query; Lemma~\ref{lem:records} and its proof hold verbatim for such queries, so the switch costs at most $\Xi(e_t)$. Extraction in $\textsf{G}_3$ is as in part~1, where injectivity of $H_0$ makes the pair that leads to $X^*$ unique. The records of $\mathcal{T}'$ on registered rings do not depend on $T(X)$, so $\textsf{G}_3$ is defined without the conditioning on injectivity, and dropping it changes $\Pr[W]$ by at most $|\mathcal{D}_0|^22^{-\ell-1}$. Finally, $H_0$, $F$ and the other random functions are replaced by functions of bounded independence~\cite{Zha12}, and the records are computed as in $\textsf{G}_4$ of Theorem~\ref{thm:QROM}, which costs $\Xi(\eta_{\textsf{rec}})$; the resulting game needs no secret key of an uncorrupted user, no inverse of $H_0$ and no signer set, and $\mathcal{B}$ runs it as in part~1.
\end{proof}

\begin{proof}[of Theorem~\ref{thm:seeded keys}]
{\em Conditioning.} First let $H_K$ take values that are uniform conditioned on regularity. In the game, $H_K$ is read by the adversary's queries, by key generation, by co-signing queries and by the verification of the forgery, each of the last two reading the blocks of one ring; its values form a table of independent records, each within $p_{\textsf{reg}}$ of a uniform one. Lemma~\ref{lem:records} and its proof hold verbatim for a query that reads up to $N_{\max}$ records if it is counted as $N_{\max}$ queries, so this changes the winning probability by at most $\Xi_K(p_{\textsf{reg}})$. Now every key is regular: for $(\vec{x}_1, \vec{x}_2) \leftarrow D_{\mathbb{Z}^{md}, s}$, the image $\hat{\vec{A}}\vec{x}_1 + \vec{B}\vec{x}_2$ is within $\epsilon_{\textsf{reg}}$ of uniform whatever $\vec{B}$, as $\vec{x}_1$ and $\vec{x}_2$ are independent, and the cutoff at $\beta$ adds $2^{-\Omega(md)}$.

{\em Records.} Use in the proof of Theorem~\ref{thm:active} the records of $\mathcal{T}'$ with outputs of $\Sim$ at all positions, for every valid ring. A record consists of $\vec{z}$ and of the vectors that a query or the final step can read: those outside $T(X)$, read by $H_1$, and those at honest positions, read by co-signing queries and by the extraction; the vector at a position of $T(X)$ with an adversarial key is not part of it. There, the image of $\Sim$ is within $\epsilon_{\textsf{reg}} + 2^{-\Omega(md)}$ of the uniform forced instance of $\mathcal{T}$, and at the honest positions of $T(X)$ the distance is $\epsilon_i$ as before, so records are within $e_t$ computed with $\epsilon'$; for $T(X) = \bot$, any $t$ positions make $\vec{z}$ close to uniform. As these records do not depend on $T(X)$, the rest of part~2 goes through for all valid rings: the extraction, as $C'$ contains the adversarial positions, and the removal of the conditioning on injectivity.

{\em Unconditioning.} The records of $\mathcal{T}'$ are defined for every key, so we may let $H_K$ be uniform again. Now the answers of $H$, $\Lambda(\vec{A}_i\hat{\vec{x}}_i)_i$, also read the blocks of the ring, and Lemma~\ref{lem:records} bounds the change of $\Pr[W]$ by $\Xi_K(p_{\textsf{reg}})$ once more. The resulting game uses regularity nowhere, and the bounded-independence simulation and the reduction proceed as in part~2, with $H_K$ programmed at the honest seeds, before the adversary starts, with the first $\bar{m}$ columns of the blocks of the instance.
\end{proof}
\endgroup

\section{Details of the Compact-Key Attack}\label{app:Compact}

\begingroup\emergencystretch=2em
\begin{figure}[t]
\centering
\includegraphics[width=0.94\textwidth]{attack_thresholds.png}
\caption{Key-less forgeries succeed once the ring is moderately large, for every constraint matrix that we tested. Largest per-position squared norm of the forged vectors, divided by Falcon-512's bound $\beta^2$, against the ring size $N$; below the dashed line, the forgery is accepted. Points are medians over $20$ hash targets and bars interquartile ranges. (a) Lagrange coefficients on random nodes; (b) Lagrange coefficients on the nodes $1, \ldots, N$; (c) Vandermonde on the nodes $1, \ldots, N$, where the curves for $t = 1, \ldots, 4$ nearly coincide. Forgeries use BKZ-reduced bases and Babai's nearest-plane algorithm.}\label{fig:attack}
\end{figure}

{\em Why the matrix matters, and why it does not save compact keys.} For random Lagrange coefficients, $L_\Lambda$ behaves like a random lattice with successive minima near $q^{t/N}$, and Babai's algorithm finds solutions of about that size per entry. Small integer coefficients make $L_\Lambda$ unbalanced: it contains the short integer kernel of $\Lambda$, and the decoding error concentrates on $t$ directions. For $t = 1$ and the all-ones row, the best solutions of $\sum_i a_i \equiv y$ spread the centered representative of $y$ evenly, so the per-position squared norm is about $nq^2/(12N^2)$ and the forgery succeeds once $N > q\sqrt{n/(12\beta^2)}$, i.e., for $N \ge 14$ with both parameter sets, as measured. In all three families the error decreases with $N$; we therefore recommend keys without an identity block for every $t$ and $N$. For a single signer ($t = N = 1$), $L_\Lambda = q\mathbb{Z}$ and identity-block keys are fine, as in Falcon. The attack is specific to the interpolation paradigm with one identity block per position; Raptor~\cite{LAZ19}, which follows the construction of Rivest, Shamir and Tauman, is not affected, and neither is Gandalf~\cite{GJK24}, which has one identity component for the whole ring (Sect.~\ref{sec:Compact keys}).
\endgroup

\section{Proof of Theorem~\ref{thm:subexp}}\label{app:subexp}

\begingroup\emergencystretch=2em
We use the notation of the proof of Proposition~\ref{prop:finite}: $\omega = e^{i\pi/D}$, embeddings $k \in \mathcal{K}$ with $|\mathcal{K}| = D/2$, and for fixed $k$, $z_j = \omega^{ka_j}$ for $j \in B$. The first bound is Lemma~\ref{lem:cancellable}. For $0 < a < 1$ let $\delta := \log\frac{2}{1+a}$, $L := -\log(1 - a)$,
$$m_n := \frac{1}{b}\sum_{j \in B}z_j^n, \qquad E := \sum_{n \ge 1}\frac{a^n}{n}|m_n|^2 \in [0, L].$$

\begin{lemma}[One embedding]\label{lem:one embedding}
For every $z$ with $|z| = 1$ and every $0 < a < 1$,
\begin{align}
\log\prod_{j \in B}|z - z_j| &\le b\delta + b\sqrt{LE}, \label{eq:emb1}\\
\mathbb{E}_{j \ne l}\log|z_j - z_l| &\le \delta + \frac{L}{b-1} - \frac{b}{b-1}E, \label{eq:emb2}
\end{align}
and if $0 < s \le 1$ and $4sL \le 1$, then
\begin{equation}
\frac{1}{s}\log\mathbb{E}_{j \ne l}|z_j - z_l|^s \le \delta + \frac{L}{b - 1} + \frac{b}{b-1}\Big(\frac{\pi^2s}{6} - \frac{E}{2}\Big), \label{eq:emb3}
\end{equation}
where $j \ne l$ is a uniform ordered pair of distinct elements of $B$.
\end{lemma}

\begin{proof}
For $|y| = 1$, $(1 + a)^2|1 - y|^2 \le 4|1 - ay|^2$, as the difference is $(1 - a)^2|1 + y|^2$; and $Y(y) := \log|1 - ay| = -\mathrm{Re}\,S(y)$ with $S(y) := \sum_{n \ge 1}a^ny^n/n$. With $y = z_j/z$ and the Cauchy--Schwarz inequality,
$$\log\prod_j|z - z_j| \le b\delta - b\,\mathrm{Re}\sum_n\frac{a^n}{n}m_nz^{-n} \le b\delta + b\Big(\sum_n\frac{a^n}{n}\Big)^{1/2}\Big(\sum_n\frac{a^n}{n}|m_n|^2\Big)^{1/2},$$
which is~\eqref{eq:emb1}. For independent uniform $j, l \in B$, including $j = l$, $\mathbb{E}[(z_j/z_l)^n] = |m_n|^2$, so $\mathbb{E}\,Y(z_j/z_l) = -E$; removing the diagonal, where $Y(1) = -L$, gives $\mathbb{E}_{j \ne l}Y = (L - bE)/(b - 1)$, and~\eqref{eq:emb2} follows from $|z_j - z_l| = |1 - z_j/z_l|$. For~\eqref{eq:emb3}, expanding $|S|^2$ by the difference $v$ of the summation indices gives, with the diagonal,
$$\mathbb{E}\,Y^2 \le \mathbb{E}|S|^2 = \sum_{n \ge 1}\frac{a^{2n}}{n^2} + 2\sum_{v \ge 1}a^v|m_v|^2\sum_{n \ge 1}\frac{a^{2n}}{n(n+v)} \le \frac{\pi^2}{6} + 2LE,$$
and removing the diagonal multiplies this by at most $b/(b-1)$. As $sY \le \log 2$, $e^{sY} \le 1 + sY + s^2Y^2$; taking expectations and using $\log x \le x - 1$,
$$\frac{1}{s}\log\mathbb{E}_{j \ne l}e^{sY} \le \frac{L - bE}{b - 1} + \frac{sb}{b - 1}\Big(\frac{\pi^2}{6} + 2LE\Big),$$
where the coefficient of $E$ is at most $-\frac{b}{2(b-1)}$ when $4sL \le 1$. Adding $\delta$ gives~\eqref{eq:emb3}.
\end{proof}

For $k \in \mathcal{K}$ let $P_k := \max_{i \notin B}|\sigma_k(p_B(x_i))|$ and $E_k$ the value of $E$ in the embedding $k$, so that $\opn{\vec{\mu}} = \max_k P_k|\sigma_k(w)|$ and $\log P_k \le b\delta + b\sqrt{LE_k}$ by~\eqref{eq:emb1}. Taking the maximum over $i$ inside $P_k$ avoids a union bound over the surviving positions.

\topic{Random products.} Let $w$ be the product of $h$ differences $x_j - x_l$ for independent uniform ordered pairs of distinct $j, l \in B$. By~\eqref{eq:emb3}, as $b/(b-1) \ge 1$,
$$\frac{1}{s}\log\mathbb{E}\big[P_k^s|\sigma_k(w)|^s\big] \le (b + h)\delta + \frac{hL}{b - 1} + \frac{\pi^2bhs}{6(b-1)} + b\sqrt{LE_k} - \frac{hb}{2(b-1)}E_k,$$
and $b\sqrt{LE_k} - \frac{hb}{2(b-1)}E_k \le \frac{b(b-1)L}{2h}$. Bounding the maximum over $k$ by the sum,
\begin{equation}
\mathbb{E}\big[\opn{\vec{\mu}}^s\big]^{1/s} \le |\mathcal{K}|^{1/s}\exp\Big((b + h)\delta + \frac{hL}{b-1} + \frac{\pi^2bhs}{6(b-1)} + \frac{b(b-1)L}{2h}\Big). \label{eq:random products}
\end{equation}
Let $\kappa := \lfloor(b/\ell)^{1/3}\rfloor$; for $\kappa < 2$ the first bound of the theorem suffices. Otherwise let $J := \lceil\log_2\kappa\rceil$, $g := \lceil J^{1/3}\rceil$, $a := 1 - \kappa^{-3}$, $h := b\kappa g^2$ and $s := 1/(16\kappa^2g)$. Then $L = 3\log\kappa$, $\delta \le \kappa^{-3}$, $4sL \le 1$ and $\ell \le b/\kappa^3$, and the five terms of~\eqref{eq:random products}, with $\log|\mathcal{K}|/s \le 16\ell\kappa^2g$, are $O(bg^2/\kappa^2)$, $O(\kappa g^2J)$, $O(bg/\kappa)$, $O(bJ/(\kappa g^2))$ and $O(bg/\kappa)$. As $b \ge \kappa^3$ and $gJ = O(\kappa)$, all are $O(bg/\kappa) = O((b^2\ell\log(2 + b/\ell))^{1/3})$, the second bound.

\topic{Rounded multiplicities.} Many ordered pairs have the same exponent gap $g \in \mathbb{Z}_{2D}$, and $|\sigma_k(x_j - x_l)| = |1 - \omega^{kg}|$ depends only on the gap. Let $p_g$ be the fraction of ordered distinct pairs of $B$ with gap $g$, fix one such pair with difference $d_g$, round $hp_g$ independently to one of its two neighbouring integers $M_g$ with mean $hp_g$, and let $w := \prod_gd_g^{M_g}$, a product of at most $h + 2D - 1$ differences. For $y_g := \log|1 - \omega^{kg}|$, $\mathbb{E}\sum_gM_gy_g = h\,\mathbb{E}_{j \ne l}\log|z_j - z_l|$. Each $(M_g - hp_g)y_g$ is centred in an interval of length $|y_g|$, so its logarithmic moment generating function at $s$ is at most $s^2y_g^2/8$. As $k$ is odd, $kg$ runs over the nonzero gaps, and $|1 - \omega^g| \ge 2\min(g, 2D - g)/D$ gives $\sum_{g \ne 0}y_g^2 \le (2D - 1)\log^22 + 2\int_0^{D/2}\log^2\frac{D}{2x}\,dx < 3D$. Together with~\eqref{eq:emb1}, \eqref{eq:emb2} and $b\sqrt{LE_k} - \frac{hb}{b-1}E_k \le \frac{b(b-1)L}{4h}$,
$$\mathbb{E}\big[\opn{\vec{\mu}}^s\big]^{1/s} \le |\mathcal{K}|^{1/s}\exp\Big((b + h)\delta + \frac{hL}{b - 1} + \frac{b(b-1)L}{4h} + \frac{3sD}{8}\Big).$$
With $a := 1 - 1/b$, $h := \lceil b\sqrt{b}\rceil$ and $s := 1/\lceil\sqrt{D/\ell}\rceil$, we have $L = \log b$ and $\delta \le 1/b$; the first three terms are $O(\sqrt{b}\log b)$ and the last two $O(\sqrt{D\log D})$, the third bound.

\topic{Algorithm.} Both constructions are derandomized by conditional expectations. For random products, replace each nonzero chord power $|1 - \omega^g|^s$ by a rational upper approximation within a factor $e^{s/R_0}$, $R_0 := b + h$, let $P'_k \ge P_k^s$ be the maximum over $i \notin B$ of the corresponding products, and $f_k(e) \ge |\sigma_k(x_j - x_l)|^s$ the approximation for a pair $e = (j, l)$. After $e_1, \ldots, e_j$ have been chosen, choose $e_{j+1}$ to minimize $\sum_{k \in \mathcal{K}}P'_k\prod_{\nu \le j+1}f_k(e_\nu)\,(\mathbb{E}_ef_k(e))^{h-j-1}$. The average over $e_{j+1}$ is the current value, so the final value, which is at least $\opn{\vec{\mu}}^s$, is at most the initial one, which exceeds the bound behind~\eqref{eq:random products} by at most a factor $e^s$, i.e., by an additive $1$ in $\log\opn{\vec{\mu}}$. For $s = 1/M_0$ with an integer $M_0$, the approximations take polynomial time: for $x := |1 - \omega^g|^2 = 2 - 2\cos(\pi g/D) \in [4/D^2, 4]$, compute a dyadic $U$ with $0 \le U - x \le 1/(D^2R_0)$ by interval arithmetic, so that $\log(U/x)/(2M_0) \le 1/(8M_0R_0)$, and round $U^{1/(2M_0)}$ upward within $1/(4DM_0R_0)$ by bisection with exact comparisons of $2M_0$-th powers; as $x^{1/(2M_0)} \ge 2/D$, the total relative error is below $s/R_0$, and no transcendental values are compared. For rounded multiplicities, fix one gap at a time to the rounding whose conditional expectation is not larger, with $R_0 := b + h + 2D$, as every product in the expectation has at most $R_0$ factors. All products have polynomial length and coefficients of polynomial bit size, as each factor has coefficient $\ell_1$-norm $2$. The algorithm certifies the height of each candidate by multiplying outward chord bounds, within a factor $2$, and keeps the best of the two constructions and the unscaled cancellation.
\endgroup

\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}